\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\sqf}{\operatorname{sqf}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\tn}[1]{\texttt{#1}}
\newcommand{\jac}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\iiis}{\textup{(iii$^\star$)}}
\newcommand{\chip}{\chi_a^{\natural}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\leanloc}{in the folder \nolinkurl{papers/2027-pseudoprimes-residue-classes/ancillary/lean/} of the public repository
\url{https://github.com/vincentmele/math-proofs}}
\newcommand{\ancloc}{in the folder \nolinkurl{papers/2027-pseudoprimes-residue-classes/ancillary/} of the public repository
\url{https://github.com/vincentmele/math-proofs}}

\begin{document}

\title[Pseudoprimes in residue classes]{Pseudoprimes in residue classes: the bases for which the conjecture of
Pomerance and Wagstaff holds, and a form of it for every base}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 2 January 2027; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25886477}{10.5281/zenodo.25886477}}


\begin{abstract}
For an integer $a\ge2$, a base-$a$ pseudoprime is a composite $n$ with $a^n\equiv a\pmod n$. Pomerance and Wagstaff
gave three conditions that a residue class $r\bmod m$ must satisfy if it contains a base-$a$ pseudoprime, and they
conjectured that the conditions are sufficient for the class to contain infinitely many. Write $a=sb^2$ with $s$
squarefree. We show that the conjecture, as printed, holds for the base $a$ if and only if $s$ is $1$, $2$ or a prime
$\equiv1\pmod8$ and $s$ is a quadratic residue modulo every odd prime factor of $a$ that does not divide $s$. For these
bases, among them $2$, $4$, $8$, $9$, $17$ and $98$, every class that satisfies the three conditions contains more than
$x^{1/108-\eps}$ base-$a$ pseudoprimes up to $x$, for every $\eps>0$ and all large $x$. For every other base, and so for
almost all bases, among them $3$, $5$, $6$, $7$, $10$, $11$, $13$ and $15$, some class satisfies the three conditions
and contains no base-$a$ pseudoprime: for instance $26\bmod104$ for base~$3$ and $8\bmod20$ for base~$5$. For every
base, a class $r\bmod m$ contains a base-$a$ pseudoprime if and only if, for every multiple $M$ of $m$, some class
$r'\bmod M$ with $r'\equiv r\pmod m$ satisfies the three conditions, and this needs to be checked only for
$M=\lcm(m,2a^2(a-1))$; the class then contains more than $x^{1/108-\eps}$ base-$a$ pseudoprimes up to $x$. For classes
with $\gcd(r,m)$ even the condition at $\lcm(m,2a^2(a-1))$ is equivalent to a finite condition on $r\bmod m$ that we
give. The elementary parts of these results, namely the counterexamples, the failure of the conjecture for every base
outside the set above, the determination of that set through our condition, and the reduction to the single modulus,
are proved in Lean. The results on the existence of pseudoprimes use Larsen's construction of Carmichael numbers in
arithmetic progressions, in the form with the exponent $1/108$ of an earlier paper of the author, with auxiliary primes
that need not satisfy Korselt's condition, and an extension of a seed proposition of that paper to all moduli, which we
prove by listing the changes to its proof; the auxiliary primes come from Chebotarev's density theorem, or, for most
bases, from an elementary argument of Bang--Zsigmondy type. These existence results and the seed proposition for all
moduli are also proved in Lean, for every base, on formal theorems accepted by a proof platform and not refereed: those
of that paper, and a theorem written by others on the platform that gives, for an automorphism of a Galois extension
of number fields, infinitely many primes at which it is a Frobenius element. From that theorem the formal proofs obtain
the auxiliary primes in a weaker form, which suffices. No form of the Riemann hypothesis is assumed.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}\label{ss:question}

Following Pomerance and Wagstaff \cite[p.~54]{PW}, for an integer $a\ge2$ a \emph{base-$a$ pseudoprime} is a composite
number $n$ with $a^n\equiv a\pmod n$; no condition $\gcd(a,n)=1$ is imposed, and $n$ may be even. For positive coprime
$a,n$ let $\ell_a(n)$ be the order of $a$ in $(\Z/n\Z)^{\times}$, and for positive $a,n$ let $n_a$ be the largest divisor
of $n$ coprime to $a$. Pomerance and Wagstaff note that $n$ is a base-$a$ pseudoprime if and only if $n$ is composite,
$\ell_a(n_a)\mid n-1$ and $n/n_a\mid a$ \cite[p.~54]{PW}, and they write down necessary conditions for a residue class
$r\bmod m$ ($m\ge1$) to contain one. With
\[
g:=\gcd(r,m),\qquad h:=\gcd(\ell_a(g_a),m),
\]
they state \cite[(1.1), p.~54, and p.~55]{PW}:
\begin{quote}
``Then if $n$ is a base-$a$ pseudoprime in the residue class $r\pmod m$, we must have
\[
h\mid r-1\quad\text{and}\quad g/g_a\mid a.\qquad(1.1)
\]
Further, if $g$ is even, the residue class $r\pmod m$ must contain some integer $k$ with the Jacobi symbol
$(a/k_{2a})=1$. These facts are proved in Lemma~4.1. We conjecture that these conditions are sufficient for there to be
infinitely many base-$a$ pseudoprimes $n\equiv r\pmod m$. In fact, a heuristic argument based on that of Erd\H os [11]
suggests that if these conditions hold for $a,r,m$, then the number $P_{a,r,m}(x)$ of base-$a$ pseudoprimes $n\equiv
r\pmod m$ with $n\le x$ is $x^{1-o(1)}$ as $x\to\infty$.''
\end{quote}
(Their [11] is \cite{Erd}.) Their Lemma~4.1 \cite[p.~64]{PW} is stated for integers $a,r,m$ with $a\ge2$ and $m>0$,
and after its proof they repeat the conjecture \cite[pp.~64--65]{PW}: ``we conjecture that the conditions of Lemma~4.1
are not only sufficient for there to be a pseudoprime base $a$ in the residue class $r\pmod m$, but sufficient for there
to be infinitely many.'' We refer to the three conditions as
\begin{enumerate}[label=(\roman*)]
\item $h\mid r-1$;
\item $g/g_a\mid a$;
\item if $g$ is even, there is an integer $k\ge1$ with $k\equiv r\pmod m$ and $\jac{a}{k_{2a}}=1$.
\end{enumerate}
In (i) the divisibility is in $\Z$, so that the condition depends only on the class (for $r=0$ it says $h=1$); this is
the reading of Pomerance and Wagstaff's own tables, which mark $0\bmod6$ and $0\bmod10$ as empty for $a=2$
\cite[Tables~2 and~3, pp.~66--67]{PW}. In (iii) the integer $k$ is \emph{some} element of the class: their example
$6\bmod16$ for $a=2$ \cite[p.~55]{PW} shows that the condition fails by showing that every $k$ in the class has
$(2/k_{2a})=-1$, and the reading ``every $k$'' would make their Lemma~4.1 false ($286=2\cdot11\cdot13$ is a base-$3$
pseudoprime with $286\equiv2\pmod4$, while $k=10\equiv2\pmod4$ has $(3/5)=-1$). We take $k\ge1$ because $k_{2a}$ is
defined for positive $k$; a wider range of $k$ would only weaken (iii), and the witnesses we use are positive, so the
counterexamples below do not depend on the range of $k$. For $k_{2a}=1$ the symbol is $1$. This is also the reading of
Pomerance and Wagstaff: their proof of Lemma~4.1 takes $k=n$ \cite[p.~64]{PW}, and $n_{2a}=1$ occurs, for instance for
the base-$5$ pseudoprime $n=4$, which lies in the class $4\bmod20$ with $g=4$ even; a reading that excluded $k_{2a}=1$
would make their Lemma~4.1 false. The classes of Theorem~\ref{thm:counter} below also have witnesses with $k_{2a}$ an
odd prime (Section~\ref{sec:counter}), so they satisfy (iii) also in the stronger form ``$a$ is a square modulo
$k_{2a}$'' that the proof of Lemma~4.1 gives.

The conditions are the analogue for pseudoprimes of Larsen's ``Carmichael compatibility'' \cite[p.~5]{L}, and they hold
for every $a$ when $\gcd(r,m)=1$. Pomerance and Wagstaff write, after recalling Beeger's proof that there are infinitely
many even base-$2$ pseudoprimes, that ``a similar argument can be found for other choices of $r,m$, but we know no general
proof'' \cite[p.~56]{PW}; and their computations, for base~$2$, found no empty class modulo $m\le300$ up to $10^{16}$
other than those predicted by Lemma~4.1 \cite[p.~66]{PW}.

\subsection{What was known}\label{ss:known}
Every Carmichael number is a base-$a$ pseudoprime for every $a$ \cite[p.~54]{PW}, so results on Carmichael numbers in
progressions apply. Alford, Granville and Pomerance proved that there are infinitely many Carmichael numbers
\cite{AGP}. In a class $r\bmod m$ with $\gcd(r,m)=1$, Rotkiewicz proved that there are infinitely many base-$2$
pseudoprimes \cite{Rot}; Matom\"aki proved that there are more than $x^{1/5}$ Carmichael numbers up to $x$ if $r$ is a
square modulo $m$ \cite{Mat}; Wright proved that there are infinitely many Carmichael numbers \cite{W13}, and Pomerance
that there are more than $x^{1/(6\log\log\log x)}$ of them \cite{Pom} (the results of Rotkiewicz, Matom\"aki and
Pomerance are listed in \cite[p.~55]{PW}, which describes Wright's as a weaker bound). Banks and Pomerance proved, under a hypothesis on the least prime in a progression, that there are
infinitely many Carmichael numbers in every class with $\gcd(r,m)=1$ \cite{BP}. Larsen \cite[Theorem~1]{L} proved that
every Carmichael compatible class contains more than $x^{1/168-\eps}$ Carmichael numbers up to $x$, and the author's
earlier paper \cite[Theorem~1.8]{Mel} gives $x^{1/108-\eps}$. So every Carmichael compatible class contains more than
$x^{1/108-\eps}$ base-$a$ pseudoprimes, for every $a$.

Pseudoprimes, however, are found in many classes that contain no Carmichael number. For $a=2$ and $m\le1000$, of the
$439{,}493$ classes that satisfy (i)--(iii), $478$ with $g$ odd and $74{,}541$ with $g$ even are Carmichael
incompatible (Section~\ref{sec:checks}). Larsen anticipated this: ``these methods should also be applicable to Fermat
pseudoprimes, which can be found in arithmetic progressions which do not contain any Carmichael numbers''
\cite[p.~6]{L}. For even pseudoprimes, the first example, $161038=2\cdot73\cdot1103$, was found by Lehmer, and Beeger
proved that there are infinitely many \cite{Bee} (both as recorded in \cite[pp.~55--56]{PW}); Li and Pomerance record
Beeger's argument in the general form ``if there is one Fermat pseudoprime $n$ base $a$ with $\gcd(n,a)=d$, then there
are infinitely many such numbers $n$'' \cite[p.~2]{LP}, using a prime $p$ with $\ell_a(p)=n-1$. Rotkiewicz proved that
for every prime $p$ there are infinitely many base-$2$ pseudoprimes divisible by $p$ \cite{Rot62}, and, answering a
question of Duparc for $p>3$, that for every prime $p>3$ and all positive $a$, $b$ not divisible by $p$ there are
infinitely many $n$ with $p\mid n$ and $n\mid a^{n-1}-b^{n-1}$ \cite{Rot72}, so, for $b=1$, $a\ge2$ and $p\nmid a$,
infinitely many base-$a$ pseudoprimes divisible by $p$; Paszkiewicz and Rotkiewicz treat $p=2$ and $3$, with possible exceptions that they list (all as stated in
\cite[pp.~15--16]{PR}). These arguments give
infinitely many pseudoprimes, but no count that is a power of $x$, and none of them reaches an arbitrary class.

\subsection{Results}\label{ss:results}

Write $a=sb^2$ with $s$ squarefree, and let $\cB$ be the set of the integers $a\ge2$ such that
\begin{equation}\label{eq:B}
\begin{gathered}
s=1,\ \text{or }s=2,\ \text{or $s$ is a prime $\equiv1\pmod8$};\\
\text{and}\quad\jac sq=1\ \text{for every odd prime $q\mid a$ with $q\nmid s$}.
\end{gathered}\tag{$\mathcal B$}
\end{equation}
So $\cB$ consists of the squares, the numbers $2b^2$ all of whose odd prime factors are $\equiv\pm1\pmod8$, and the numbers
$pb^2$ with $p$ a prime $\equiv1\pmod8$ and every odd prime factor of $b$ other than $p$ a quadratic residue modulo $p$.
Up to $200$ its elements are the $28$ numbers $2$, $4$, $8$, $9$, $16$, $17$, $25$, $32$, $36$, $41$, $49$, $64$, $68$,
$73$, $81$, $89$, $97$, $98$, $100$, $113$, $121$, $128$, $137$, $144$, $164$, $169$, $193$ and $196$.

\begin{theorem}\label{thm:main}
Let $a\ge2$.
\begin{enumerate}[label=(\alph*)]
\item If $a\in\cB$, then every residue class $r\bmod m$ that satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}
contains, for every $\eps>0$ and every $x\ge x_0(\eps,a,r,m)$, more than $x^{1/108-\eps}$ base-$a$ pseudoprimes $n\le x$.
The number $x_0$ is ineffective.
\item If $a\notin\cB$, then there is a residue class $r\bmod m$ that satisfies \textup{(i)}, \textup{(ii)} and
\textup{(iii)} and contains no base-$a$ pseudoprime.
\end{enumerate}
So the conjecture of Pomerance and Wagstaff, as printed, holds for the base $a$ if and only if $a\in\cB$; for the other
bases it fails in the form ``infinitely many'' and in the form ``at least one''.
\end{theorem}

The number of elements of $\cB$ up to $x$ is of order $x/\log x$ (Remark~\ref{rem:count}), so the conjecture fails for
almost all bases. Classes as in (b) are $26\bmod104$ for $a=3$, $8\bmod20$ and $12\bmod20$ for $a=5$ and $8\bmod52$ for
$a=13$ (Theorem~\ref{thm:counter}), $174\bmod232$ for $a=7$ (Remark~\ref{rem:mech}), and $38\bmod304$, $62\bmod496$,
$794\bmod3176$ and $22\bmod264$ for $a=6$, $10$, $11$ and $15$ (Remark~\ref{rem:least}); in all of them $\gcd(r,m)$ is
even.

A class $r\bmod m$ is the union of its \emph{refinements} $r'\bmod M$, for a multiple $M$ of $m$ and $r'\equiv r\pmod m$,
and Lemma~4.1 of \cite{PW} applies to each of them. The conjecture holds for every base once its conditions are
required, for every multiple $M$ of $m$, of some refinement of the class modulo $M$.

\begin{theorem}\label{thm:stablemain}
Let $a\ge2$, let $r\bmod m$ be a residue class, and put $M_0:=\lcm(m,2a^2(a-1))$. The following are equivalent:
\begin{enumerate}[label=(\alph*)]
\item $r\bmod m$ contains a base-$a$ pseudoprime;
\item for every positive multiple $M$ of $m$ there is an integer $r'\equiv r\pmod m$ such that the class $r'\bmod M$
satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)};
\item there is an integer $r'\equiv r\pmod m$ such that the class $r'\bmod M_0$ satisfies \textup{(i)}, \textup{(ii)}
and \textup{(iii)};
\item for every $\eps>0$ and every $x\ge x_0(\eps,a,r,m)$, $r\bmod m$ contains more than $x^{1/108-\eps}$ base-$a$
pseudoprimes $n\le x$.
\end{enumerate}
\end{theorem}

In (b) the conditions are asked, for each $M$, of \emph{some} refinement modulo $M$; they cannot be asked of every
refinement: $0\bmod2$ contains base-$2$ pseudoprimes, while its refinement $0\bmod4$ violates (ii) \cite[p.~55]{PW}. The
implication (a)$\Rightarrow$(b) is Lemma~4.1 of \cite{PW} and its proof, applied to $n\bmod M$ for a pseudoprime $n$ in
the class; the content of the theorem is that (c) implies (d).

\begin{theorem}\label{thm:counter}
Each of the classes
\[
26\bmod104\ \ (a=3),\qquad 8\bmod20\ \text{and}\ 12\bmod20\ \ (a=5),\qquad 8\bmod52\ \ (a=13)
\]
satisfies conditions \textup{(i)}, \textup{(ii)} and \textup{(iii)}, and no positive integer $n$ in it satisfies
$a^n\equiv a\pmod n$. In particular none of them contains a base-$a$ pseudoprime, and the conjecture of Pomerance and
Wagstaff, as printed, is false for $a=3$, $5$ and $13$, in the form ``infinitely many'' and in the form ``at least
one''.
\end{theorem}

Each of these classes is the union of its refinements modulo $2m$ (modulo $3m$ for $26\bmod104$), and each of those
violates (i) or (iii) (Remark~\ref{rem:refine}). By Theorem~\ref{thm:stable} below, every class with $\gcd(r,m)$ even that
satisfies (i)--(iii) but not the condition \iiis{} introduced below is, for some multiple $M$ of $m$, the union of its
refinements modulo $M$, each of which violates (i), (ii) or (iii) (condition (ii) is needed: for $a=18$ the refinement
$54\bmod432$ of $54\bmod144$ satisfies (i) and (iii)), and by Theorem~\ref{thm:stablemain} so is every class that
satisfies (i)--(iii) and contains no base-$a$ pseudoprime.

The obstruction is a quadratic one that (iii) does not see at the modulus $m$; it is seen in the classes modulo a
multiple of $m$ ($2m$ or $3m$ for these classes). If $n$ is even and $a^n\equiv a\pmod n$, then every odd
prime $p\mid n$ with $p\nmid a$ has $\ell_a(p)\mid n-1$, which is odd, so $a$ is a quadratic residue modulo $p$ (for
$a=2$ this is Lemma~2 of Cheng, Kinlaw and Nguyen \cite{CKN}, who deduce that every even base-$2$ pseudoprime is
$\equiv2$ or $14\pmod{16}$). For
$26\bmod104$ this fixes $n/26$ modulo $12$, and then $n\bmod3$, against the condition $\ell_3(13)=3\mid n-1$; for the
other classes it forces $8\nmid n$, and then $n/4$ is a quadratic residue modulo $5$ or $13$, which the class forbids.
Condition (iii) asks only that some $k$ in the class have $(a/k_{2a})=1$. Such a $k$ may contain powers of the primes of
$2a$, and primes modulo which $a$ is a non-residue or has even order, that no pseudoprime in the class can contain; and
(iii) does not take into account that every pseudoprime in the class is $\equiv1$ modulo $\ell_a(g_a)$.

For classes with $g$ even, we replace (iii) by a condition \iiis{} (Definition~\ref{def:iiis}): it asks for a
factorisation $n=guN$ of a candidate with $u$ composed of primes of $2a$, compatible with (ii) and with the order of $a$,
and for a residue class of $N$ compatible with $r\bmod m$, with $n\equiv1$ modulo $\ell_a((gu)_a)$, and with $\jac aN=1$.
It is a finite check. By Theorem~\ref{thm:stable}, \iiis{} is exactly the condition that, for every multiple $M$ of $m$,
some refinement $r'\bmod M$ of the class satisfies (i)--(iii), and $M=\lcm(m,2a^2(a-1))$ suffices.

\begin{theorem}\label{thm:necessity}
Let $a\ge2$ and let $r\bmod m$ be a class with $g$ even.
\begin{enumerate}[label=(\alph*)]
\item If $r\bmod m$ contains a base-$a$ pseudoprime, then \textup{(i)} and \iiis{} hold.
\item If \textup{(i)} and \iiis{} hold, then \textup{(ii)} and \textup{(iii)} hold.
\item For $a=2$, conditions \textup{(i)}, \textup{(ii)} and \textup{(iii)} imply \iiis.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:stable}
Let $a\ge2$, let $r\bmod m$ be a residue class, $g=\gcd(r,m)$, and $M_0:=\lcm(m,2a^2(a-1))$. The following are
equivalent:
\begin{enumerate}[label=(\alph*)]
\item for every positive multiple $M$ of $m$ there is an integer $r'\equiv r\pmod m$ such that the class $r'\bmod M$
satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)};
\item there is an integer $r'\equiv r\pmod m$ such that the class $r'\bmod M_0$ satisfies \textup{(i)}, \textup{(ii)}
and \textup{(iii)};
\item \textup{(i)} and \textup{(ii)} hold if $g$ is odd, and \iiis{} holds if $g$ is even.
\end{enumerate}
If $g$ is odd, they are also equivalent to \textup{(i)}--\textup{(iii)} for $r\bmod m$ itself.
\end{theorem}

\begin{theorem}\label{thm:bases}
Let $a\ge2$. Conditions \textup{(i)}, \textup{(ii)} and \textup{(iii)} imply \iiis{} in every residue class $r\bmod m$
with $\gcd(r,m)$ even if and only if $a\in\cB$.
\end{theorem}

In Section~\ref{sec:bases}, $\cB$ is also described through the conductor of the character $\chi_a$
(Proposition~\ref{prop:Bcond}), and (iii) and \iiis{} are decided, for a class with $\gcd(r,m)$ even that satisfies (i) and (ii), by three
explicit tests (Proposition~\ref{prop:crit}). So the bases for which, among the classes with $\gcd(r,m)$ even that
satisfy (i) and (ii), \iiis{} is stronger than (iii) are exactly the $a\ge2$ not in $\cB$.

\begin{theorem}\label{thm:odd}
Let $a\ge2$ and let $r\bmod m$ be a class with $g$ odd that satisfies \textup{(i)} and \textup{(ii)}. Then for every
$\eps>0$ and every $x\ge x_0(\eps,a,r,m)$ there are more than $x^{1/108-\eps}$ base-$a$ pseudoprimes $n\le x$ with
$n\equiv r\pmod m$, all of them odd. The number $x_0$ is ineffective.
\end{theorem}

For $g$ odd, (iii) is empty, so Theorem~\ref{thm:odd} proves the conjecture of Pomerance and Wagstaff, with
$x^{1/108-\eps}$, for every class with $g$ odd and every base.

\begin{theorem}\label{thm:even}
Let $a\ge2$ and let $r\bmod m$ be a class with $g$ even that satisfies \textup{(i)} and \iiis. Then for every $\eps>0$
and every $x\ge x_0(\eps,a,r,m)$ there are more than $x^{1/108-\eps}$ base-$a$ pseudoprimes $n\le x$ with $n\equiv r\pmod
m$. The number $x_0$ is ineffective.
\end{theorem}

\begin{corollary}\label{cor:char}
Let $a\ge2$ and let $r\bmod m$ be a residue class. The following are equivalent:
\begin{enumerate}[label=(\alph*)]
\item $r\bmod m$ contains a base-$a$ pseudoprime;
\item \textup{(i)} and \textup{(ii)} hold if $g$ is odd, and \textup{(i)} and \iiis{} hold if $g$ is even;
\item for every $\eps>0$ and every $x\ge x_0(\eps,a,r,m)$, $r\bmod m$ contains more than $x^{1/108-\eps}$ base-$a$
pseudoprimes $n\le x$.
\end{enumerate}
For $a=2$, condition \textup{(b)} is equivalent to \textup{(i)}, \textup{(ii)} and \textup{(iii)}. In particular the
conjecture of Pomerance and Wagstaff holds for $a=2$ in every residue class, in the form $P_{2,r,m}(x)>x^{1/108-\eps}$,
and there are more than $x^{1/108-\eps}$ even base-$2$ pseudoprimes up to $x$.
\end{corollary}

The implication (a)$\Rightarrow$(c) has a direct form (Proposition~\ref{prop:onemany}): if a class contains one
base-$a$ pseudoprime $n_1$, it contains more than $x^{1/108-\eps}$ base-$a$ pseudoprimes up to $x$, all divisible by
$n_1$. This is the power-count form of Beeger's argument in the version of Li and Pomerance. For $n_1$ odd and
squarefree it rests on \cite[Theorem~1.5]{Mel} alone. It covers, for instance, every class with $g$ odd and $m\le1000$
that satisfies (i) and (ii) for $a=2$, since each of them contains an odd squarefree base-$2$ pseudoprime below $2^{64}$
(Section~\ref{sec:checks}).

Theorem~\ref{thm:stablemain} follows from Corollary~\ref{cor:char} and Theorem~\ref{thm:stable}, and
Theorem~\ref{thm:main} from Theorems~\ref{thm:bases}, \ref{thm:odd} and~\ref{thm:even} and Lemma~\ref{lem:N}
(Section~\ref{sec:proofs}). The multiples of $m$ modulo which no refinement of a class satisfies (i)--(iii) are
determined in Proposition~\ref{prop:kill}.

\subsection{What is proved, and what is not}\label{ss:notproved}

\begin{enumerate}[label=(\arabic*)]
\item Theorem~\ref{thm:counter} and Theorem~\ref{thm:necessity}(a) are elementary (Sections~\ref{sec:counter}
and~\ref{sec:iiis}). Both have formal proofs in Lean~4 (version~4.33.1, with Mathlib): a statement file that imports
only Mathlib defines base-$a$ pseudoprimes, the conditions (i)--(iii) as printed, the three forms of the conjecture
(``infinitely many'', ``at least one'', and the count $x^{1-\eps}$) and \iiis, and a separate file proves the
statements; Lean's \tn{\#print axioms} lists only \tn{propext}, \tn{Classical.choice} and \tn{Quot.sound}. An independent
review compared every formal definition with the printed text of \cite{PW} and found that refuting the formal
conjecture refutes the printed one. Part of this is also proved on the Prove2Me platform (Remark~\ref{rem:lean}). The
Lean files are \leanloc. Theorem~\ref{thm:necessity}(b) is elementary and is not formalised; Theorem~\ref{thm:necessity}(c)
is the case $a=2$ of Theorem~\ref{thm:bases}.
\item Theorems~\ref{thm:stable} and~\ref{thm:bases} and part~(b) of Theorem~\ref{thm:main} are elementary
(Sections~\ref{sec:stable} and~\ref{sec:bases}), and they too have formal proofs in Lean~4, version~4.33.1, in two
further pairs of a statement file that imports only Mathlib and a proof file, with the definitions of the first pair
copied verbatim and the same three axioms; an independent review of each pair compared the formal statements with the
written statements from which Sections~\ref{sec:stable} and~\ref{sec:bases} were taken and with the printed text of
\cite{PW}, and found them faithful. Formalised are: Theorem~\ref{thm:stable}, with its last sentence;
Theorem~\ref{thm:bases}, with $\cB$ defined by~\eqref{eq:B} (and so Theorem~\ref{thm:necessity}(c)); and
Theorem~\ref{thm:main}(b) in the form ``for every $a\ge2$ not in $\cB$ there are $r$ and $m\ge1$ such that $r\bmod m$
satisfies (i)--(iii) and contains no base-$a$ pseudoprime''. The two forms ``infinitely many'' and ``at least one'' of
the conjecture for one base $a$, and the statement that both fail for every $a\ge2$ not in $\cB$, were added to the
last statement file after its review, the forms being those of the first statement file with the base fixed, together
with a control (that $657$ lies in $\cB$ and $33$, $65$ and $153$ do not, Remark~\ref{rem:lean3}); they are proved with
the same three axioms, and the form ``infinitely many'' for one base was compared, in the review of the formal
statements of item~(4), with the form of the conjecture that the review of item~(1) had compared with the printed text
of \cite{PW}, and found to agree. The formal proofs use, for Theorem~\ref{thm:main}(b), other classes than those of
Proposition~\ref{prop:classes}, and Jacobi symbols and the reciprocity laws in place of the character $\chip$ of
Section~\ref{sec:bases}; Lemma~\ref{lem:Z} is a lemma of the proof file. The elementary statements of
Sections~\ref{sec:stable} and~\ref{sec:bases} that are not formalised are: the description of $\cB$ through the
conductor (Proposition~\ref{prop:Bcond}), Lemmas~\ref{lem:prim} and~\ref{lem:S}, the criterion
(Proposition~\ref{prop:crit}), the classes of Proposition~\ref{prop:classes}, the least modulus at which a class is
killed (Proposition~\ref{prop:kill}), the least classes and the count of $\cB$ (Remarks~\ref{rem:least}
and~\ref{rem:count}), Remark~\ref{rem:dropped}, the stronger reading of (iii) (Remark~\ref{rem:stronger}), and, for $g$
even, the reading of (c) of Theorem~\ref{thm:stable} as ``(i) and \iiis''.
\item Theorems~\ref{thm:odd} and~\ref{thm:even} rest on results of the earlier paper \cite{Mel}: its Theorems~1.5
and~1.7 (Larsen's seed proposition with the exponent $1/108$, for every $\ell_0$), its Lemma~9.5 (primes in a residue
class all of whose shifted prime factors split in a quadratic field) and its Lemma~9.6 (a form of Larsen's Lemma~18 with a
square target in place of odd order). That paper rests in turn on Larsen's paper \cite{L}, an arXiv preprint. The
results listed have formal proofs, accepted by the verifier of the Prove2Me platform, as described in
\cite[Appendix~A]{Mel}. Besides them, the proofs use Dirichlet's theorem on primes in progressions and, for the auxiliary
primes of Sections~\ref{sec:odd} and~\ref{sec:even}, either Lemma~\ref{lem:auxelem}, which is elementary, for the bases
of Remark~\ref{rem:elem}, or Lemma~\ref{lem:aux}, which rests on Chebotarev's density theorem, for the others. For classes with $g$
odd and squarefree, Theorem~\ref{thm:odd} rests on these inputs alone (Theorem~\ref{thm:oddsqf}). For classes with $g$
odd and not squarefree, and for Theorem~\ref{thm:even}, the proofs rest also on Proposition~\ref{prop:seedsstar}, the
seed proposition \cite[Proposition~4.1]{Mel} for every positive modulus, which we prove in Section~\ref{sec:inputs} by
listing the changes to the proof in \cite{Mel}, and on \cite[Lemma~9.5]{Mel} for an even squarefree parameter $v$; its
formal counterpart \tn{lemma\_9\_5\_split}, and its existence form \tn{p246y\_lastprime}, are stated for every
squarefree integer $v\ne1$, even $v$ included, with the character $\chi_F$ of Lemma~\ref{lem:split} written as the
Jacobi symbol $(v/\cdot)$ on the odd arguments that occur, so the case used here is an instance of them.
\item The results on the existence of pseudoprimes are formalised for every base $a\ge2$, with no hypothesis on the
base. The following have formal proofs in Lean~4 (version~4.33.1, with Mathlib), with the same three axioms:
\begin{itemize}[leftmargin=*]
\item Theorem~\ref{thm:main}, (a) and (b) in one formal theorem, with the count $x^{1/108-\eps}$ in (a);
Theorem~\ref{thm:stablemain}, with its four items; Theorem~\ref{thm:odd}, with ``all of them odd'';
Theorem~\ref{thm:even}; and the equivalence of (a), (b) and (c) of Corollary~\ref{cor:char}, with (b) as printed;
\item Lemma~4.1 of \cite{PW}, the necessity of (i)--(iii), with the witness $k=n$ for (iii);
\item Proposition~\ref{prop:seedsstar}, for every positive $m$; Lemma~\ref{lem:residuesstar} as stated, with (R1) and
(R2), the choice of $k\in\{2,3\}$ and the converse for every $k'\ge2$, so also for $\sqf(a)\in\{5,15\}$;
Lemma~\ref{lem:18star}, in both directions, for every real character $\chi$ modulo $q$ with $4\mid q$ and every $G>0$;
Lemma~\ref{lem:aux} in the weaker form given after its proof, for every odd prime $\ell$; and the degree
$[\Q(\zeta_n,a^{1/\ell}):\Q]=\ell\varphi(n)$ for an odd prime $\ell\mid n$ and $a$ not an $\ell$-th power (for $n=\ell$
a step of the proof of Lemma~\ref{lem:aux}; the formal proof of the weaker form does not use it);
\item Proposition~\ref{prop:onemany}, as stated, for every $a\ge2$ and every base-$a$ pseudoprime $n_1$;
Lemmas~\ref{lem:Zplus} and~\ref{lem:auxelem}, and the first sentence of Lemma~\ref{lem:C}; and, in earlier formal files
that do not use the platform theorem named below, the conjecture of Pomerance and Wagstaff for $a=2$ in every class
that satisfies (i)--(iii), as printed and in the form $P_{2,r,m}(x)>x^{1/108-\eps}$ (Corollary~\ref{cor:char}), and the
last clause of Corollary~\ref{cor:char}: for every $\eps>0$ and all large $x$ there are more than $x^{1/108-\eps}$ even
base-$2$ pseudoprimes up to $x$.
\end{itemize}
The statements of the first three items are among sixteen formal theorems (Remark~\ref{rem:lean4}), in statement files that
import Mathlib and, where needed, two files of definitions: the file of definitions of the Prove2Me mission of Remark~\ref{rem:lean},
unchanged, and a second file, whose definitions are copies of those of item~(2) and of the earlier formal files of this
item, equal to them by definition, as the kernel checks, except one new definition, of the admissible units of
Section~\ref{sec:inputs}. An independent review checked the sixteen statements for truth, compared them with this
paper, and found them faithful; it asked for no change to them. A further independent session found that the proved
theorems have exactly these statements, identical as terms or equal up to the names of automatically generated instance
arguments; it built the files again, checked the three axioms with Lean's command and with a walk of its own through
the constants, and replayed every declaration of $89$ modules through Lean's kernel checker (\tn{leanchecker}): the
modules written for items~(2) and~(4) that the new proofs import, the new ones, the two files of definitions, and the
copied platform theorem on Frobenius elements with the theorems and definitions on which it rests. The built Lean files of \cite{Mel} and Mathlib were not replayed. The
statements of the last item were compared with this paper in the reviews described in the disclosure at the end, and
found faithful.

The formal proofs rest on formal theorems of \cite{Mel} (Remark~\ref{rem:lean4}) and, through them, on the platform
theorems that those use: the import closure has $404$ theorem modules, $221$ of the Prove2Me mission of \cite{Mel} and
$183$ others, all accepted by the verifier of the platform and none refereed, and none of them a form of the Riemann
hypothesis. For the auxiliary primes they rest also on the platform theorem
\tn{NumberField.exists\_prime\_}\allowbreak\tn{isArithFrobAt\_of\_isGalois}: for a Galois extension $L/K$ of number
fields, every $\sigma\in\Gal(L/K)$ and every finite set $S$ of natural numbers, there are a prime $p\notin S$ and a
maximal ideal $\mathfrak P$ of the ring of integers of $L$ with $p\in\mathfrak P$ and $\sigma(x)\equiv x^p\pmod{\mathfrak
P}$ for every integer $x$ of $L$. This theorem and the $13$ platform theorems on which it rests were written by other
accounts of the platform, are accepted by its verifier and have not been refereed; a search of their sources found no
form of the Riemann hypothesis. No other hypothesis is assumed. Chebotarev's density theorem is not formalised here: the
platform theorem gives primes with a given Frobenius element, and no density. The proofs are checked by Lean's kernel and
have not been reviewed otherwise.

Not formalised are: Lemma~\ref{lem:aux} as stated, with $p\equiv c\pmod W$ (Remark~\ref{rem:lean4}); the second
sentence of Lemma~\ref{lem:C}; Lemmas~\ref{lem:tau} and~\ref{lem:moduli} as stated (what the proof of
Proposition~\ref{prop:seedsstar} uses of them is formalised in another form, Remark~\ref{rem:lean4});
Theorems~\ref{thm:oddsqf}, \ref{thm:oddgen} and~\ref{thm:evenproof} as separate statements (they are parts of the formal
proofs of Theorems~\ref{thm:odd} and~\ref{thm:even}), and the deduction of Theorems~\ref{thm:odd} and~\ref{thm:even}
from the inputs as a formal theorem of its own (Remark~\ref{rem:lean4}); the statement that the conjecture as
printed holds, in the form ``infinitely many'', for every $a\in\cB$, as a formal theorem (it follows at once from the
count in (a); that it fails in both forms for every $a\notin\cB$ is a formal theorem of item~(2)); the sentence of Corollary~\ref{cor:char} that, for
$a=2$, condition (b) is equivalent to (i), (ii) and (iii); the statement that $x_0$ is ineffective; and the counts of
bases of Remark~\ref{rem:elem}, which are computed (Section~\ref{sec:checks}).
\item The exponent is $1/108-\eps$ and the thresholds are ineffective; nothing is claimed towards the heuristic count
$x^{1-o(1)}$.
\end{enumerate}

\subsection{Credit, and what is new}\label{ss:credit}
The question, the conditions (i)--(iii) and their necessity are Pomerance and Wagstaff's \cite{PW}. The construction is
Larsen's \cite{L}: two pools of primes, a fixed multiplier, and control of the product of the primes rather than of the
primes themselves; it goes back to the framework of Alford, Granville and Pomerance \cite{AGP}. The exponent $1/108$, the
form of Larsen's proposition for every $\ell_0$ and the multiplier lemma with a square target are from the author's
earlier paper \cite{Mel}. Lemma~\ref{lem:Z} is the case of odd prime exponent of the theorem of Bang \cite{Bang} and
Zsigmondy \cite{Zs} on primitive prime divisors; Lemma~\ref{lem:Zplus} is the same elementary argument for $b^k-1$ and
$b^k+1$, and Lemma~\ref{lem:auxelem} uses it to choose the auxiliary primes without Chebotarev's theorem for most bases.
Pomerance and Wagstaff apply Lemma~4.1 to refinements of a class in
their own computation, without comment: they computed the even base-$2$ pseudoprimes below $10^{16}$ by testing
$2^n\equiv2\pmod n$ ``for every $n\equiv2$ or $14\pmod{16}$, except for multiples of $9$'', and note that the condition
$\gcd(n,2145)=1$ could replace the one on multiples of $9$ \cite[p.~66]{PW}; every refinement of $0\bmod2$ so excluded
violates (i), (ii) or (iii) ($0$, $4$, $8$ and $12\bmod16$ violate (ii), $6$ and $10\bmod16$ violate (iii), and
$0\bmod18$, and $0\bmod6$, $10$, $22$, $26$ for $2145=3\cdot5\cdot11\cdot13$, violate (i)). They do not state the
conjecture for refinements, and for base~$2$ a class that satisfies (i)--(iii) has, modulo every multiple of $m$, a
refinement that satisfies them (Theorems~\ref{thm:necessity}(c) and~\ref{thm:stable}). That the classes of Theorem~\ref{thm:counter} are unions of refinements that violate
(i) or (iii) was observed in a review of an earlier version of this paper (see the disclosure at the end). New here: the
determination of the bases (Theorems~\ref{thm:main} and~\ref{thm:bases}) and the form of the conjecture for every base
(Theorems~\ref{thm:stablemain} and~\ref{thm:stable}), with the criterion of Proposition~\ref{prop:crit} and the least
killing modulus of Proposition~\ref{prop:kill}; the counterexamples (Theorem~\ref{thm:counter}); the condition \iiis{} and
Theorem~\ref{thm:necessity}; the use of auxiliary primes $p_0\equiv7\pmod{12}$ that are not Korselt primes, which removes
the obstruction modulo~$12$ that Carmichael numbers have (Section~\ref{sec:odd}); the seed proposition for even and
non-squarefree moduli (Proposition~\ref{prop:seedsstar}); the residue lemma with a character
(Lemma~\ref{lem:residuesstar}), including a new obstruction modulo $20$ for $\sqf(a)\in\{5,15\}$; and the assembly of
Theorems~\ref{thm:odd} and~\ref{thm:even}. In December 2026 we searched arXiv (its API, by several combinations of
``pseudoprime'', ``residue class'', ``arithmetic progression'', ``even pseudoprimes''), the four works that OpenAlex
lists as citing \cite{PW}, and the open web, and found no earlier counterexample to or correction of the conjecture, and
no power lower bound for even pseudoprimes; in January 2027 we searched zbMATH Open (its record Zbl~1484.11188 of
\cite{PW}, the two documents it lists as citing it, and its entries on pseudoprimes in progressions and residue classes)
with the same result; MathSciNet was not searched. A version of
\cite{PW} dated 7 November 2023 on the second author's web page states the conjecture with its condition (1), the analogue of (1.1), alone \cite{PWv}; that
form is already refuted by the example $6\bmod16$ of the published version, and the classes of Theorem~\ref{thm:counter} refute it as well.
For Theorems~\ref{thm:stable} and~\ref{thm:bases} we searched the published and the arXiv version of \cite{PW} (for
``refine'', ``subclass'', ``multiple'', ``modulus'', ``lift'', ``base 3'', ``base 5'', ``other bases'', ``every
base'') and the paper of Li and Pomerance \cite{LP}: Pomerance and Wagstaff compute only for base~$2$ and make no
remark on refinements beyond the computation quoted above, and Li and Pomerance do not discuss residue classes; a
generic search of the open web found nothing beyond \cite{PW} and its versions.

\section{Preliminaries}\label{sec:prelim}

Throughout, $a\ge2$; $v_p$ is the $p$-adic valuation, $\lambda$ is Carmichael's function, $\omega(n)$ is the number of
prime factors of $n$, and $\sqf(t)$ is the squarefree part of a positive integer $t$ (the squarefree $t'$ with $t=s^2t'$).

\begin{lemma}\label{lem:local}
Let $n\ge2$. Then $a^n\equiv a\pmod n$ if and only if, for every prime power $p^e\parallel n$, either $p\nmid a$ and
$\ell_a(p^e)\mid n-1$, or $p\mid a$ and $e\le v_p(a)$. In particular $n$ is a base-$a$ pseudoprime if and only if $n$ is
composite, $\ell_a(n_a)\mid n-1$ and $n/n_a\mid a$.
\end{lemma}

\begin{proof}
By the Chinese remainder theorem it suffices to consider one $p^e\parallel n$. If $p\nmid a$, then $a^n\equiv a\pmod{p^e}$
if and only if $a^{n-1}\equiv1\pmod{p^e}$, that is, $\ell_a(p^e)\mid n-1$. If $p\mid a$, then $a^{n-1}-1$ is prime to
$p$ (as $n\ge2$), so $p^e\mid a(a^{n-1}-1)$ if and only if $p^e\mid a$. The last sentence follows, since
$\ell_a(n_a)=\lcm\{\ell_a(p^e):p^e\parallel n,\ p\nmid a\}$ and $n/n_a=\prod_{p\mid a}p^{v_p(n)}$.
\end{proof}

For an odd positive integer $n$ prime to $a$ we write $\chi_a(n):=\jac an$, the Jacobi symbol.

\begin{lemma}\label{lem:chi}
The function $\chi_a$ extends to a real Dirichlet character modulo $4a$ with $\chi_a(-1)=1$; it is principal if and
only if $a$ is a square, and $\chi_a(n)=\jac{\sqf(a)}n$.
\end{lemma}

\begin{proof}
Write $a=2^ea'$ with $a'$ odd. For odd $n>0$ prime to $a$, $\jac an=\jac2n^e\jac{a'}n$, and by the reciprocity law for
the Jacobi symbol $\jac{a'}n=\jac n{a'}(-1)^{\frac{a'-1}2\cdot\frac{n-1}2}$. Here $\jac2n$ depends on $n\bmod 8$, and it
enters only if $e$ is odd, in which case $8\mid4a$; $\jac n{a'}$ depends on $n\bmod a'$, and the sign on $n\bmod4$. So
$\chi_a$ is periodic modulo $4a$ and multiplicative, hence a character modulo $4a$, and it is real. At $n=4a-1$:
$\jac2n=1$ when $8\mid4a$, $\jac n{a'}=\jac{-1}{a'}=(-1)^{(a'-1)/2}$, and the sign is $(-1)^{(a'-1)/2}$, as
$\frac{n-1}2$ is odd; so $\chi_a(-1)=1$. Finally $\jac an=\jac{\sqf(a)}n$ because $\jac{s^2}n=1$ for $n$ prime to $s$;
the characters $n\mapsto\jac sn$ for distinct positive squarefree $s$ are distinct, and only $s=1$ gives the principal
character.
\end{proof}

\begin{lemma}\label{lem:oddorder}
Let $p$ be an odd prime with $p\nmid a$.
\begin{enumerate}[label=(\alph*)]
\item If $\ell_a(p)$ is odd, then $\jac ap=1$.
\item If $p\equiv3\pmod4$, then $\ell_a(p)$ is odd if and only if $\jac ap=1$, and then $\ell_a(p)\mid\frac{p-1}2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In the cyclic group $(\Z/p\Z)^{\times}$ an element of odd order $o$ is the square of its $\frac{o+1}2$-th power.
(b) $\jac ap\equiv a^{(p-1)/2}\pmod p$, and $\frac{p-1}2$ is odd; so $\jac ap=1$ if and only if $\ell_a(p)\mid\frac{p-1}2$,
which holds if and only if $\ell_a(p)$ is odd.
\end{proof}

\begin{corollary}\label{cor:key}
Let $n$ be even with $a^n\equiv a\pmod n$. Then every prime $p\mid n$ with $p\nmid2a$ has $\jac ap=1$, and $\chi_a(N)=1$
for every odd positive divisor $N$ of $n$ that is prime to $a$.
\end{corollary}

\begin{proof}
For $p\mid n$, $p\nmid 2a$, Lemma~\ref{lem:local} gives $\ell_a(p)\mid\ell_a(p^{v_p(n)})\mid n-1$, which is odd; apply
Lemma~\ref{lem:oddorder}(a) and multiplicativity.
\end{proof}

\begin{lemma}\label{lem:unit}
Let $r\bmod m$ be a class and $g=\gcd(r,m)$. Then $r/g$ is a unit modulo $m/g$. If \textup{(i)} holds, then no prime of
$g$ divides $\ell_a(g_a)$.
\end{lemma}

\begin{proof}
Let $\ell$ be a prime dividing $m/g$. If $\ell\nmid g$, then $\ell\nmid r$, as $\ell\mid m$. If $\ell\mid g$, then
$v_\ell(m)>v_\ell(g)=\min(v_\ell(r),v_\ell(m))$, so $v_\ell(r)=v_\ell(g)$ and $\ell\nmid r/g$. For the second statement,
a prime of $g$ dividing $\ell_a(g_a)$ divides $m$, hence $h$, hence $r-1$; but it divides $r$.
\end{proof}

\section{The counterexamples}\label{sec:counter}

\begin{proof}[Proof of Theorem~\ref{thm:counter}]
\emph{The conditions.} The following table gives $g$, $g_a$, $\ell_a(g_a)$, $h$ and a witness $k$ for (iii).
\begin{center}
\begin{tabular}{@{}cccccccl@{}}
\toprule
$a$ & class & $g$ & $g_a$ & $\ell_a(g_a)$ & $h$ & $g/g_a$ & witness $k$, with $k_{2a}$\\
\midrule
$3$ & $26\bmod104$ & $26$ & $26$ & $3$ & $1$ & $1$ & $26$, $k_6=13$, $\jac3{13}=1$\\
$5$ & $8\bmod20$ & $4$ & $4$ & $1$ & $1$ & $1$ & $8$, $k_{10}=1$\\
$5$ & $12\bmod20$ & $4$ & $4$ & $1$ & $1$ & $1$ & $32$, $k_{10}=1$\\
$13$ & $8\bmod52$ & $4$ & $4$ & $1$ & $1$ & $1$ & $8$, $k_{26}=1$\\
\bottomrule
\end{tabular}
\end{center}
Here $\ell_3(26)=3$ as $3^3=27\equiv1\pmod{26}$; $\ell_5(4)=\ell_{13}(4)=1$; and $\jac3{13}=\jac{13}3=\jac13=1$. So
$h=1$ divides $r-1$, $g/g_a=1$ divides $a$, and (iii) holds with the witness shown. Three of these witnesses have
$k_{2a}=1$; witnesses with $k_{2a}$ an odd prime are $26$, $88$, $152$ and $424$, with $k_{2a}=13$, $11$, $19$ and $53$:
$\jac5{11}=\jac{11}5=1$, $\jac5{19}=\jac{19}5=1$ and $\jac{13}{53}=\jac{53}{13}=1$.

\emph{(a) $a=3$, $26\bmod104$.} Let $n>0$, $n\equiv26\pmod{104}$, with $3^n\equiv3\pmod n$. As $13\mid n$ and $\ell_3(13)=3$,
Lemma~\ref{lem:local} gives $3\mid n-1$; so $3\nmid n$. Write $n=2M$; then $M\equiv13\pmod{52}$, so $M$ is odd,
$M\equiv1\pmod4$ and $3\nmid M$. By Corollary~\ref{cor:key} every prime $p\mid M$ has $\jac3p=1$, that is,
$p\equiv\pm1\pmod{12}$ (by reciprocity, $\jac3p=\jac p3(-1)^{(p-1)/2}$). So $M\equiv\pm1\pmod{12}$, and as
$M\equiv1\pmod4$, $M\equiv1\pmod{12}$. Then $n=2M\equiv2\pmod3$, against $n\equiv1\pmod3$.

\emph{(b) $a=5$, $8\bmod20$ and $12\bmod20$.} Let $n>0$ be in one of these classes, with $5^n\equiv5\pmod n$. Then
$n\equiv3$, respectively $2\pmod5$, so $5\nmid n$, and $4\mid n$. If $8\mid n$, Lemma~\ref{lem:local} gives
$\ell_5(8)=2\mid n-1$, which is odd; so $n=4K$ with $K$ odd and prime to $5$. By Corollary~\ref{cor:key} every prime
$p\mid K$ has $\jac p5=\jac5p=1$; so $K\equiv\pm1\pmod5$ and $n\equiv\pm4\pmod5$, which is neither $3$ nor $2$.

\emph{(c) $a=13$, $8\bmod52$.} Let $n>0$, $n\equiv8\pmod{52}$, with $13^n\equiv13\pmod n$. Then $n\equiv8\pmod{13}$, so
$13\nmid n$, and $4\mid n$. As $13\equiv5\pmod8$, $\ell_{13}(8)=2$, so $8\nmid n$ as in (b), and $n=4K$ with $K$ odd and
prime to $13$. Every prime $p\mid K$ has $\jac p{13}=\jac{13}p=1$, so $K$, and with it $n=4K$, is a quadratic residue
modulo $13$. But $\jac8{13}=\jac2{13}=-1$, as $13\equiv5\pmod8$.

So no positive integer in these classes satisfies $a^n\equiv a\pmod n$. As (i)--(iii) hold for them, the conjecture fails in
both forms.
\end{proof}

The neighbouring classes behave as the conjecture predicts: $286=2\cdot11\cdot13$ is a base-$3$ pseudoprime in
$26\bmod52$ (it lies in $78\bmod104$), and $4$ and $124=4\cdot31$ are base-$5$ pseudoprimes in $4\bmod20$
(Section~\ref{sec:checks}).

\begin{remark}[Formal verification]\label{rem:lean}
The formalisation consists of a statement file \tn{PWStatement.lean} and a proof file \tn{PWDisproof.lean}, which begins
with a verbatim copy of the statement file (namespace \tn{PW}). In the statement file a base-$a$ pseudoprime is a natural number $n$ with $1<n$, $n$ not prime and $a^n\equiv
a\pmod n$; $n_a$ is the largest divisor of $n$ coprime to $a$; $\ell_a(n)$ is the order of $a$ in $\Z/n\Z$; condition (i)
is read in $\Z$; and (iii) asks for a positive $k$. The theorem \tn{propositionC} states that each of the four classes
satisfies (i)--(iii) and contains no base-$a$ pseudoprime, and \tn{headline} that the three forms of the conjecture
(infinitely many, at least one, and at least $x^{1-\eps}$ up to $x$ for large $x$) are false. The proofs of the
non-existence statements prove more, that no $n$ in the classes has $a^n\equiv a\pmod n$, by the argument above:
$a\equiv(a^{n/2})^2\pmod n$ for even $n$, and reciprocity for the Jacobi symbol. Controls in the same file prove
that $286$ is a base-$3$ pseudoprime, that $161038$ and $341$ are base-$2$ pseudoprimes, that $4$ is a base-$5$
pseudoprime, that $26\bmod52$ satisfies (i)--(iii) and contains $286$, and that (i) fails for $15\bmod20$ and $a=2$
(Pomerance and Wagstaff's example \cite[p.~55]{PW}).

Eight statements of this formalisation, with the same definitions in a namespace of another name, form the mission
``PomeranceWagstaff'' of the Prove2Me platform,
\url{https://prove2.me/missions/b8b202b6-323e-429e-9b9d-f869b2cf0faa}, together with a file of the definitions: one
theorem for each of the four classes (\tn{class\_3\_26\_104}, \tn{class\_5\_8\_20}, \tn{class\_5\_12\_20},
\tn{class\_13\_8\_52}), the statement that a class with these properties refutes the conjecture in the form
``infinitely many'' (\tn{counterexample\_refutes}), the statement that this form, the printed one, is false
(\tn{pw\_conjecture\_false}), Lemma~\ref{lem:N} (\tn{lemma\_n}), and the statement that $286$ and $161038$ are
pseudoprimes to the bases $3$ and $2$ (\tn{pseudoprime\_examples}). All eight were proved on the platform, that is,
accepted by its verifier. The forms ``at least one'' and ``at least $x^{1-\eps}$'', the theorem \tn{headline} and the
other controls are in the local files only.
\end{remark}

\begin{remark}[Refinement]\label{rem:refine}
Lemma~4.1 of \cite{PW} applies to every class, hence to the classes $r+jm\bmod tm$ ($0\le j<t$) that make up $r\bmod m$.
For $a=5$, the class $8\bmod20$ is the union of $8\bmod40$, which violates (i) ($g=8$, $\ell_5(8)=2$, $h=2\nmid7$), and
$28\bmod40$, which violates (iii) (every $k$ in it is $4K$ with $K\equiv7\pmod{10}$, and $\jac5K=\jac K5=-1$); likewise
$12\bmod20$ is the union of $12\bmod40$, which violates (iii) ($K\equiv3\pmod{10}$), and $32\bmod40$, which violates (i)
($h=2\nmid31$). For $a=13$, $8\bmod52$ is the union of $8\bmod104$, which violates (i) ($h=2\nmid7$), and $60\bmod104$,
which violates (iii) ($K\equiv15\pmod{26}$, $\jac{13}K=\jac2{13}=-1$). For $a=3$, $26\bmod104$ is the union of $26$,
$130$ and $234\bmod312$; the first and the last violate (i) ($g=26$, resp.\ $78$, and $h=3$, which divides neither $25$
nor $233$), and $130\bmod312$ violates (iii) ($K\equiv5\pmod{12}$, $\jac3{13K}=\jac3K=-1$). For the class $174\bmod232$
of Remark~\ref{rem:mech} ($a=7$) each of its seven refinements modulo $7m$ violates (i) or (iii). So
Theorem~\ref{thm:counter} also follows from Lemma~4.1 of \cite{PW} itself: conditions (i)--(iii) are necessary for every
refinement, but a class may satisfy them while none of its refinements to a suitable multiple of the modulus does. By
Theorem~\ref{thm:stable} this happens exactly for the classes that satisfy (i)--(iii) but not \iiis{} (for $g$ even), and
by Proposition~\ref{prop:kill} the least such multiple is $3m$, $2m$, $2m$ and $2m$ for the four classes and $7m$ for
$174\bmod232$, and the others are its multiples.
\end{remark}

\section{The condition for classes with \texorpdfstring{$g$}{g} even}\label{sec:iiis}

\begin{definition}\label{def:iiis}
Let $r\bmod m$ be a class with $g=\gcd(r,m)$ even. A \emph{$2a$-cofactor} of $r\bmod m$ is an integer $u\ge1$, all of
whose prime factors divide $2a$, with $\gcd(u,m/g)=1$, such that $G:=gu$ satisfies
\begin{enumerate}[label=(G\arabic*)]
\item $v_p(G)\le v_p(a)$ for every prime $p\mid a$;
\item $\ell:=\ell_a(G_a)$ is odd;
\item $\gcd(G,\ell)=1$.
\end{enumerate}
Condition \iiis{} asks that there be a $2a$-cofactor $u$ and an integer $\beta\ge1$ prime to $2a$ with
\[
\beta u\equiv r/g\pmod{m/g},\qquad \beta\,gu\equiv1\pmod{\ell_a((gu)_a)},\qquad \jac a\beta=1 .
\]
\end{definition}

The conditions on $\beta$ depend only on $\beta\bmod\lcm(m/g,\ell,4a)$ (Lemma~\ref{lem:chi}), and the $2a$-cofactors form
a finite set: by (G1), $v_p(u)\le v_p(a)$ for $p\mid a$, and if $a$ is odd, $\ell_a(2^{v_2(G)})$ is a power of $2$, so
(G2) forces $a\equiv1\pmod{2^{v_2(G)}}$. So \iiis{} is a finite check. It also follows that $\ell=\ell_a(g_a)$ for every
$2a$-cofactor: the primes of $u$ divide $2a$, so $G_a=g_a$ if $a$ is even, and $G_a=g_a2^{v_2(u)}$ with
$\ell_a(2^{v_2(G)})=1$ if $a$ is odd. By (G3), $\gcd(m/g,\ell)=\gcd(m,\ell)=h$. Hence, if (i) holds, the two congruences
$N\equiv(r/g)u^{-1}\pmod{m/g}$ and $N\equiv G^{-1}\pmod\ell$ agree modulo $h$ (they ask $r\equiv1\pmod h$) and define a
reduced class $\alpha_u$ modulo $q_u:=\lcm(m/g,\ell)$ (Lemma~\ref{lem:unit}); and \iiis{} says that some $\alpha_u$ has a
lift $\beta$ to a unit modulo $\lcm(q_u,4a)$ with $\chi_a(\beta)=1$. Conversely, \iiis{} implies (i): modulo $h$, which
divides $m/g$ and $\ell$, the congruences for $\beta$ give $r/g\equiv\beta u\equiv g^{-1}$, so $r\equiv1\pmod h$. So for $g$
even, ``(i) and \iiis'' is equivalent to \iiis; we keep (i) in the statements to make the comparison with (i)--(iii)
visible. The formal statement \tn{CondIIIstar} of Remark~\ref{rem:lean} is Definition~\ref{def:iiis} as written.

\begin{lemma}[Theorem~\ref{thm:necessity}(a)]\label{lem:N}
If a class $r\bmod m$ with $g$ even contains a base-$a$ pseudoprime $n$, then \textup{(i)} and \iiis{} hold.
\end{lemma}

\begin{proof}
Condition (i) is \cite[Lemma~4.1]{PW}. Put $K:=n/g$; then $K\equiv r/g\pmod{m/g}$, a unit by Lemma~\ref{lem:unit}. Let
$u$ be the largest divisor of $K$ whose prime factors divide $2a$, and $N':=K/u$; so $\gcd(u,m/g)=1$, and $N'$ is odd
and prime to $a$. As $G:=gu$ divides $n$, Lemma~\ref{lem:local} gives (G1), and $\ell_a(G_a)\mid\ell_a(n_a)\mid n-1$, which
is odd, gives (G2); a prime dividing $G$ and $\ell_a(G_a)$ would divide $n$ and $n-1$, so (G3) holds. Now $N'u=K\equiv
r/g\pmod{m/g}$, and $GN'=n\equiv1\pmod{\ell_a(G_a)}$. Finally $\jac a{N'}=1$ by Corollary~\ref{cor:key}. So $\beta:=N'$
works.
\end{proof}

The formal counterpart is the theorem \tn{lemmaN} of the Lean files of Remark~\ref{rem:lean}.

\begin{lemma}[Theorem~\ref{thm:necessity}(b)]\label{lem:Nprime}
Let $r\bmod m$ be a class with $g$ even that satisfies \textup{(i)} and \iiis. Then it satisfies \textup{(ii)} and
\textup{(iii)}.
\end{lemma}

\begin{proof}
Let $u$ and $\beta$ be as in \iiis, $G=gu$ and $\ell=\ell_a(G_a)$. (ii): for $p\mid a$, $v_p(g)\le v_p(G)\le v_p(a)$ by
(G1), and $g/g_a=\prod_{p\mid a}p^{v_p(g)}$. (iii): by Dirichlet's theorem there is a prime $N\equiv\beta\pmod{\lcm(m/g,
\ell,4a)}$, $N>2a$. Put $k:=GN$. Then $k=g\cdot uN$ with $uN\equiv r/g\pmod{m/g}$, so $k\equiv r\pmod m$, and $k_{2a}=
g_{2a}N$, since the primes of $u$ divide $2a$. Every prime $p\mid g_{2a}$ divides $G_a$, so $\ell_a(p)\mid\ell$ is odd and
$\jac ap=1$ (Lemma~\ref{lem:oddorder}(a)). Hence $\jac a{k_{2a}}=\jac aN=\chi_a(\beta)=1$.
\end{proof}

\begin{lemma}[Theorem~\ref{thm:necessity}(c)]\label{lem:N2}
Let $a=2$, and let $r\bmod m$ be a class with $g$ even that satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}. Then
$u=1$ is a $4$-cofactor, and \iiis{} holds with it.
\end{lemma}

\begin{proof}
By (ii), $v_2(g)=1$; a $4$-cofactor is a power of $2$, and (G1) forces $u=1$. Then $G=g$ and $\ell=\ell_2(g_2)$, where $g_2$ is
the odd part of $g$. If $\ell$ were even, then $2\mid\gcd(\ell,m)=h\mid r-1$, while $r$ is even; so (G2) holds. A prime of
$g$ dividing $\ell$ would divide $h$, hence $r-1$ and $r$; so (G3) holds. It remains to find $\beta$ with $\beta\equiv
r/g\pmod{m/g}$, $\beta g\equiv1\pmod\ell$ and $\jac2\beta=1$. As $\ell$ is odd and $\jac2\beta$ depends on $\beta\bmod8$,
such a $\beta$ exists (with the residue $1$ or $7$ modulo $8$, according to the residue of $r/g$ modulo $\gcd(m/g,8)\mid4$)
unless $8\mid m/g$ and $\jac2{r/g}=-1$. In that case every $k\equiv r\pmod m$ is $k=gK$ with $K\equiv r/g\pmod8$, so $K$
is odd, $k_4=g_2K$, and $\jac2{k_4}=\jac2{g_2}\jac2K=\jac2{r/g}=-1$, because every prime $p\mid g_2$ has $\ell_2(p)\mid\ell$
odd and so $\jac2p=1$; then (iii) fails.
\end{proof}

The class $6\bmod16$ of Pomerance and Wagstaff's example \cite[p.~55]{PW} is of the last kind. Lemma~\ref{lem:N2} is
also the case $a=2$ of Theorem~\ref{thm:bases}, as $2\in\cB$.

\begin{remark}[Where \textup{(iii)} and \iiis{} differ]\label{rem:mech}
For the classes of Theorem~\ref{thm:counter}, \iiis{} fails as follows. For $26\bmod104$ and $a=3$, the $6$-cofactors
prime to $m/g=4$ are $1$ and $3$; $u=3$ violates (G3), as $\ell_3(13)=3$; for $u=1$, $\beta\equiv1\pmod4$ and
$26\beta\equiv1\pmod3$ give $\beta\equiv5\pmod{12}$, and $\jac35=-1$. For $8$ and $12\bmod20$ and $a=5$, $u=2^e$, and
$e\ge1$ violates (G2), as $v_2(G)\ge3$ and $\ell_5(8)=2$; for $u=1$, $\beta\equiv2$, respectively $3\pmod5$, and
$\jac5\beta=\jac\beta5=-1$. For $8\bmod52$ and $a=13$, likewise $\beta\equiv2\pmod{13}$ and $\jac2{13}=-1$. Three
mechanisms make (iii) weaker than \iiis: (M1) the condition $n\equiv1\pmod{\ell_a(g_a)}$ fixes $n$ modulo a prime that
divides the conductor of $\chi_a$ but not $m$ (the prime $3$ for $a=3$); (M2) the witness $k$ may contain a power of $2$
that no pseudoprime in the class contains ($8\nmid n$ when $a\equiv5\pmod8$); (M3) it may contain a prime of $a$ to a
higher power than $a$ does.

The same happens for other bases. For $a=7$ and $174\bmod232$ (mechanism (M1)): $g=58$, $\ell_7(58)=\ell_7(29)=7$, $h=1$,
and $k=174$ has $k_{14}=87$ and $\jac7{87}=\jac73\jac7{29}=1$, so (i)--(iii) hold. But a base-$7$ pseudoprime $n=58K$ in
the class has $K\equiv3\pmod4$ and $7\mid n-1$, so $K\equiv4\pmod7$, while $\chi_7(K)=\jac K7\chi_{-4}(K)=1$
(Corollary~\ref{cor:key}) forces $\jac K7=-1$; and $\jac47=1$. A computation of \iiis{} for all even classes modulo $m\le
M$ (Section~\ref{sec:checks}) gives the following counts of classes that satisfy (i)--(iii) (with the witness $k$ searched
among $r+jm$, $0\le j<4096$) but not \iiis, and so contain no base-$a$ pseudoprime by Lemma~\ref{lem:N}:
\begin{center}
\small
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$a$ & $M$ & even classes & (i)--(iii) & (i)--(iii), not \iiis & first such classes\\
\midrule
$2$ & $300$ & $11{,}325$ & $6{,}724$ & $0$ & \\
$3$ & $300$ & $11{,}325$ & $7{,}588$ & $3$ & $26\bmod104$, $26\bmod208$, $130\bmod208$\\
$5$ & $200$ & $5{,}050$ & $3{,}896$ & $51$ & $8\bmod20$, $12\bmod20$, $22\bmod44$, $8\bmod60$\\
$6$ & $200$ & $5{,}050$ & $3{,}507$ & $0$ & \\
$7$ & $300$ & $11{,}325$ & $7{,}756$ & $1$ & $174\bmod232$\\
$10$ & $150$ & $2{,}850$ & $2{,}042$ & $0$ & \\
$11$ & $150$ & $2{,}850$ & $1{,}844$ & $0$ & \\
$13$ & $150$ & $2{,}850$ & $2{,}412$ & $6$ & $8\bmod52$, $20\bmod52$, $24\bmod52$\\
$15$ & $150$ & $2{,}850$ & $2{,}065$ & $0$ & \\
$18$ & $200$ & $5{,}050$ & $3{,}472$ & $4$ & $42\bmod112$, $70\bmod112$, $54\bmod144$, $90\bmod144$\\
$21$ & $200$ & $5{,}050$ & $4{,}497$ & $6$ & $8\bmod84$, $32\bmod84$\\
$29$ & $150$ & $2{,}850$ & $2{,}218$ & $14$ & $8\bmod116$, $12\bmod116$\\
$45$ & $150$ & $2{,}850$ & $2{,}561$ & $5$ & $8\bmod60$, $28\bmod60$\\
\bottomrule
\end{tabular}
\end{center}
In every row, no class satisfies (i) and \iiis{} without satisfying (i)--(iii), as Lemma~\ref{lem:Nprime} requires. For
$a=18$ the classes modulo $144$ are of kind (M3) (the witness $k=54$ for $54\bmod144$ has $v_3(54)>v_3(18)$), and those
modulo $112$ fail (G3) for every cofactor divisible by $3$, as $\ell_{18}(7)=3$.

Section~\ref{sec:bases} explains these mechanisms (Proposition~\ref{prop:crit}). In (M1), the conductor $f$ of $\chi_a$
does not divide $m/g$ but divides $\lcm(m/g,\ell_a(g_a))$; (M2), (M3) and the classes modulo $112$ for $a=18$ use a prime
$p\mid2a$ with $p\nmid f$ and $\chip(p)=-1$ that (iii) may use and \iiis{} may not, because the exponent of $p$ allowed
by (ii) or by the order of $a$ is used up, or because $p\mid\ell_a(g_a)$. The table does not reach the bases $6$, $10$,
$11$ and $15$, whose least classes of this kind have larger moduli (Remark~\ref{rem:least}).
\end{remark}

\section{The conditions at every multiple of the modulus}\label{sec:stable}

For a class $\rho\bmod M$ ($M\ge1$) we put $g':=\gcd(\rho,M)$, with $\gcd(0,M)=M$, and we say that $\rho\bmod M$
satisfies (i), (ii) or (iii) if it does with $\rho$, $M$ and $g'$ in place of $r$, $m$ and $g$. A \emph{refinement} of
$r\bmod m$ to a positive multiple $M$ of $m$ is a class $r'\bmod M$ with $r'\equiv r\pmod m$. For odd $a$ we put
$t:=v_2(a-1)$; for $e\ge1$, $\ell_a(2^e)$ is a power of $2$, and it is $1$ if and only if $2^e\mid a-1$, that is,
$e\le t$.

\begin{lemma}[coarsening]\label{lem:coarsen}
Let $M_1\mid M_2$ and $\rho\in\Z$. If $\rho\bmod M_2$ satisfies \textup{(i)}, \textup{(ii)} or \textup{(iii)}, then
$\rho\bmod M_1$ satisfies the same condition.
\end{lemma}

\begin{proof}
Let $g_j:=\gcd(\rho,M_j)$; then $g_1\mid g_2$, so $(g_1)_a\mid(g_2)_a$ and $\ell_a((g_1)_a)\mid\ell_a((g_2)_a)$. (i):
$\gcd(\ell_a((g_1)_a),M_1)$ divides $\gcd(\ell_a((g_2)_a),M_2)$, which divides $\rho-1$. (ii): $g_1/(g_1)_a=\prod_{p\mid
a}p^{v_p(g_1)}$ divides $g_2/(g_2)_a$, which divides $a$. (iii): if $g_1$ is even, so is $g_2$, and a witness
$k\equiv\rho\pmod{M_2}$ is $\equiv\rho\pmod{M_1}$.
\end{proof}

We say that a positive multiple $M$ of $m$ \emph{kills} $r\bmod m$ if no refinement of $r\bmod m$ to $M$ satisfies
(i)--(iii). By Lemma~\ref{lem:coarsen}, every multiple of a modulus that kills $r\bmod m$ kills it too; and the
refinement of $r\bmod m$ to $M=m$ is $r\bmod m$ itself.

\begin{lemma}[pinning]\label{lem:pin}
Let $\rho\bmod M$ be a class, $g'=\gcd(\rho,M)$, and $p$ a prime with $v_p(g')<v_p(M)$. Then every $k\equiv\rho\pmod
M$ has $v_p(k)=v_p(g')$.
\end{lemma}

\begin{proof}
$g'$ divides $\rho$ and $M$, hence $k$. If $p^{v+1}\mid k$ with $v:=v_p(g')$, then, as $p^{v+1}\mid M$, also
$p^{v+1}\mid\rho$, so $p^{v+1}\mid\gcd(\rho,M)=g'$, which is false.
\end{proof}

\begin{proposition}\label{prop:C}
Let $r\bmod m$ be a class with $g$ even that satisfies \iiis, with $u$ and $\beta$ as in Definition~\ref{def:iiis},
$G:=gu$ and $\ell:=\ell_a(G_a)$, and let $M$ be a positive multiple of $m$. There are integers $N\ge1$ with
$N\equiv\beta\pmod{\lcm(m/g,\ell,4a)}$ and $\gcd(N,M)=1$. For each of them, $n_0:=GN$ is $\equiv r\pmod m$, and the
class $n_0\bmod M$ satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}, with the witness $k=n_0$.
\end{proposition}

\begin{proof}
The integer $\beta$ is prime to $2a$, to $\ell$ (as $\beta G\equiv1\pmod\ell$) and to $m/g$ (as $\beta u\equiv
r/g\pmod{m/g}$, and $r/g$ is a unit modulo $m/g$ by Lemma~\ref{lem:unit}); so it is a unit modulo $L:=\lcm(m/g,\ell,4a)$.
By the Chinese remainder theorem there are $N\ge1$ with $N\equiv\beta\pmod L$ and $N\equiv1$ modulo every prime of $M$
that does not divide $L$, and they are prime to $M$. Let $N$ be such an integer. Then $n_0=g\cdot uN$ with $uN\equiv
u\beta\equiv r/g\pmod{m/g}$, so $n_0\equiv r\pmod m$; and $g':=\gcd(n_0,M)=\gcd(G,M)$, so $g\mid g'\mid G$. (ii): for
$p\mid a$, $v_p(g')\le v_p(G)\le v_p(a)$ by (G1). (i): $g'_a\mid G_a$, so $\ell_a(g'_a)\mid\ell$, and $n_0=GN\equiv
G\beta\equiv1\pmod\ell$; so $\gcd(\ell_a(g'_a),M)$ divides $n_0-1$. (iii): as $N$ is prime to $2a$ and the primes of $u$
divide $2a$, $(n_0)_{2a}=g_{2a}N$. Every prime $q\mid g_{2a}$ divides $G_a$, so $\ell_a(q)\mid\ell$ is odd by (G2), and
$\jac aq=1$ (Lemma~\ref{lem:oddorder}(a)); and $\jac aN=\chi_a(N)=\chi_a(\beta)=1$, as $N\equiv\beta\pmod{4a}$
(Lemma~\ref{lem:chi}). So $\jac a{(n_0)_{2a}}=1$.
\end{proof}

\begin{proposition}\label{prop:D}
Let $r\bmod m$ be a class with $g$ odd that satisfies \textup{(i)} and \textup{(ii)}, and let $M$ be a positive multiple
of $m$. There is an integer $r'\equiv r\pmod m$ with $\gcd(r',M)=g$ such that $r'\bmod M$ satisfies \textup{(i)},
\textup{(ii)} and \textup{(iii)}.
\end{proposition}

\begin{proof}
Let $\ell:=\ell_a(g_a)$. By Lemma~\ref{lem:unit} no prime of $g$ divides $\ell$, so $\gcd(m/g,\ell)=\gcd(m,\ell)=h$. The
congruences $N\equiv r/g\pmod{m/g}$ and $N\equiv g^{-1}\pmod\ell$ agree modulo $h$, as $r\equiv1\pmod h$ by (i), and
they define a reduced class modulo $\lcm(m/g,\ell)$ (Lemma~\ref{lem:unit}). Choose $N\ge1$ in it with $\gcd(N,M)=1$, as
in the proof of Proposition~\ref{prop:C}, and put $r':=gN$. Then $r'\equiv r\pmod m$, and $\gcd(r',M)=g\gcd(N,M/g)=g$ is
odd, so (iii) is empty for $r'\bmod M$; (ii) for $r'\bmod M$ is (ii) for $r\bmod m$; and $\gcd(\ell,M)$ divides $\ell$,
which divides $gN-1$, so (i) holds.
\end{proof}

\begin{proposition}\label{prop:B}
Let $r\bmod m$ be a class with $g$ even, and let $M$ be a positive multiple of $M_0=\lcm(m,2a^2(a-1))$. If some
refinement of $r\bmod m$ to $M$ satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}, then $r\bmod m$ satisfies
\iiis.
\end{proposition}

\begin{proof}
Let $r'\bmod M$ be such a refinement, $g':=\gcd(r',M)$, which is even as $g\mid g'$, and $k\ge1$ a witness of (iii) for
$r'\bmod M$.

\emph{Step 1.} By Lemma~\ref{lem:coarsen} with $M_1=m$, the class $r\bmod m$ satisfies (i)--(iii). So
$\ell:=\ell_a(g_a)$ is odd (otherwise $2\mid\gcd(\ell,m)=h\mid r-1$, while $r$ is even), and no prime of $g$ divides
$\ell$ (Lemma~\ref{lem:unit}). For $r'\bmod M$ let $\ell':=\ell_a(g'_a)$; then $\ell\mid\ell'$, as $g_a\mid g'_a$; no prime of
$g'$ divides $\ell'$ (Lemma~\ref{lem:unit}); by (ii), $v_p(g')\le v_p(a)$ for every prime $p\mid a$; and, if $a$ is odd,
$v_2(g')\le t$, since otherwise $\ell_a(2^{v_2(g')})$ is even and divides $\ell'$, so that $2$ divides $\gcd(\ell',M)$,
which divides $r'-1$, while $r'$ is even.

\emph{Step 2 (pinning).} For every prime $p\mid2a$, $v_p(g')<v_p(M)$: for $p\mid a$, $v_p(g')\le v_p(a)<2v_p(a)\le
v_p(M)$, as $a^2\mid M$; for $p=2\nmid a$, $v_2(g')\le t<t+1=v_2(2(a-1))\le v_2(M)$. By Lemma~\ref{lem:pin},
$v_p(k)=v_p(g')$ for every prime $p\mid2a$.

\emph{Step 3 (the cofactor).} Put $u:=\prod_{p\mid2a}p^{v_p(g')-v_p(g)}$, $G:=gu$ and $\beta_0:=k/G$. For $p\mid2a$,
$v_p(G)=v_p(g')=v_p(k)$, and for $p\nmid2a$, $v_p(G)=v_p(g)\le v_p(g')\le v_p(k)$; so $G\mid g'$, $G\mid k$, and
$\beta_0$ is a positive integer prime to $2a$. As $k\equiv r'\equiv r\pmod m$, $u\beta_0=k/g\equiv r/g\pmod{m/g}$, and
as $r/g$ is a unit modulo $m/g$, $\gcd(u,m/g)=1$. Now $u$ is a $2a$-cofactor: its primes divide $2a$; (G1) holds, as
$v_p(G)=v_p(g')\le v_p(a)$ for $p\mid a$; $\ell_a(G_a)=\ell$, because $G_a=g_a$ if $a$ is even, and if $a$ is odd,
$G_a=2^{v_2(g')}g_{2a}$ and $g_a=2^{v_2(g)}g_{2a}$ with $v_2(g)\le v_2(g')\le t$, so that both orders are
$\ell_a(g_{2a})$; so (G2) holds; and (G3) holds, since a prime dividing $G$ and $\ell$ would divide $g'$ and $\ell'$.

\emph{Step 4 (what the witness gives).} As $\beta_0$ is prime to $2a$ and the primes of $u$ divide $2a$,
$k_{2a}=g_{2a}\beta_0$. Every prime $q\mid g_{2a}$ has $\ell_a(q)\mid\ell$ odd, so $\jac a{g_{2a}}=1$
(Lemma~\ref{lem:oddorder}(a)), and (iii) gives $\jac a{\beta_0}=\jac a{k_{2a}}=1$. The integer $D:=\gcd(\ell,M)$ divides
$\gcd(\ell',M)$, which divides $r'-1$; as $D\mid M$ and $k\equiv r'\pmod M$, $G\beta_0=k\equiv1\pmod D$.

\emph{Step 5 (the part of $\ell$ that $M$ does not see).} As $G$ is a unit modulo $\ell$, we look for $\beta\ge1$ with
$\beta\equiv\beta_0\pmod{\lcm(m/g,4a)}$ and $\beta\equiv G^{-1}\pmod\ell$. This system is solvable if and only if
$\beta_0G\equiv1$ modulo $\gcd(\lcm(m/g,4a),\ell)=\lcm(\gcd(m/g,\ell),\gcd(4a,\ell))$; both $m/g$ and $4a$ divide $M$
(as $4a\mid2a^2(a-1)$), so this modulus divides $D$, and the system is solvable by Step~4. Then $\beta$ is prime to $2a$,
$\jac a\beta=\jac a{\beta_0}=1$ (Lemma~\ref{lem:chi}), $\beta u\equiv\beta_0u\equiv r/g\pmod{m/g}$ and $\beta gu=\beta
G\equiv1\pmod{\ell_a(G_a)}$. So $u$ and $\beta$ satisfy \iiis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
(c)$\Rightarrow$(a): Proposition~\ref{prop:C} if $g$ is even (the class $n_0\bmod M$ is a refinement of $r\bmod m$), and
Proposition~\ref{prop:D} if $g$ is odd. (a)$\Rightarrow$(b): $M_0$ is a positive multiple of $m$. (b)$\Rightarrow$(c): if
$g$ is odd, Lemma~\ref{lem:coarsen} with $M_1=m$ and $M_2=M_0$ gives (i)--(iii) for $r\bmod m$, in particular (i) and
(ii); if $g$ is even, Proposition~\ref{prop:B} with $M=M_0$ applies. If $g$ is odd, (iii) is empty for $r\bmod m$, so (c)
is then (i)--(iii) for $r\bmod m$.
\end{proof}

No Dirichlet theorem is used: the integers $N$ of Propositions~\ref{prop:C} and~\ref{prop:D} come from the Chinese
remainder theorem. The modulus $M_0$ is not the least one that works for a given class; Proposition~\ref{prop:kill}
gives, for a class that satisfies (i)--(iii) but not \iiis, the multiples of $m$ modulo which no refinement satisfies
(i)--(iii).

\begin{remark}[No condition can be left out]\label{rem:dropped}
None of (i), (ii) and (iii) can be omitted from (a) of Theorem~\ref{thm:stable}. For $a=2$, the refinements $2N\bmod M$
of $6\bmod16$ with $N\equiv3\pmod8$ and $\gcd(N,M)=1$ have $g'=2$ and $h'=1$, so they satisfy (i) and (ii) for every $M$,
while the class contains no base-$2$ pseudoprime \cite[p.~55]{PW}. For $a=3$, the refinements $26N\bmod M$ of $26\bmod104$
with $N\equiv1\pmod{12}$ and $\gcd(N,M)=1$ satisfy (ii), and (iii) with the witness $26N$, for every $M$
(Theorem~\ref{thm:counter}). For $a=2$, the refinements $4N\bmod M$ of $0\bmod4$ with $N\equiv1\pmod8$ and $\gcd(N,M)=1$
satisfy (i), and (iii) with the witness $4N$, for every $M$, while $0\bmod4$ contains no base-$2$ pseudoprime
\cite[p.~55]{PW}.
\end{remark}

\begin{remark}[Formal verification]\label{rem:lean2}
Theorem~\ref{thm:stable} is the theorem \tn{theoremA} of a second pair of Lean files, and its last sentence the theorem
\tn{theoremA\_odd}; the statement file copies the definitions of Remark~\ref{rem:lean} verbatim and defines the
refinements, (a), $M_0$ and (c). The formal proof follows Propositions~\ref{prop:C}, \ref{prop:D} and~\ref{prop:B},
with the Chinese remainder theorem in place of Dirichlet's theorem. Controls in the same files prove that $26\bmod52$
($a=3$) and $0\bmod2$ and $1\bmod2$ ($a=2$) satisfy (a), and that $26\bmod104$ ($a=3$), $0\bmod4$ and $15\bmod20$
($a=2$) do not, while $26\bmod104$ satisfies (i)--(iii).
\end{remark}

\section{The bases}\label{sec:bases}

Throughout this section $a\ge2$, $a=sb^2$ with $s$ squarefree, and $f:=1$ if $s=1$, $f:=s$ if $s\equiv1\pmod4$ and
$s\ne1$, and $f:=4s$ otherwise. For $s\ne1$, $f$ is the absolute value of the discriminant of $\Q(\sqrt a)$.

\begin{lemma}\label{lem:prim}
There is a real character $\chip$ modulo $f$ with conductor $f$, such that $\jac an=\chip(n)$ for every odd $n>0$ prime
to $a$. It is principal if and only if $a$ is a square; $\chip(p)=\jac sp$ for every odd prime $p\nmid s$; and if $f$ is
odd, then $\chip(2)=1$ if and only if $s\equiv1\pmod8$.
\end{lemma}

So the character $\chi_a$ modulo $4a$ of Lemma~\ref{lem:chi} is induced by $\chip$, and $f$ is its conductor; unlike
$\chi_a$, $\chip$ can take the value $\pm1$ at a prime of $2a$.

\begin{proof}
By Lemma~\ref{lem:chi}, $\jac an=\jac sn$, and $\jac sn=\jac fn$, as $\jac4n=1$. If $s=1$, take $\chip:=1$. Otherwise
$f$ is a product of pairwise coprime factors: $p^*:=(-1)^{(p-1)/2}p$
for each odd prime $p\mid s$, and, if $s\not\equiv1\pmod4$, one more factor, which is $-4$ if $s\equiv3\pmod4$ and $8$ or
$-8$ if $s$ is even (the sign is the one that makes the product equal to $4s$). By the reciprocity law for the Jacobi
symbol, for odd $n>0$: $\jac{p^*}n=\jac np$, $\jac{-4}n=\jac{-1}n=\chi_{-4}(n)$ and $\jac{\pm8}n=\jac{\pm2}n=\chi_{\pm8}(n)$,
where $\chi_{-4}$ is the non-principal character modulo $4$ and $\chi_8$, $\chi_{-8}$ are the real characters modulo $8$
with kernels $\{\pm1\}$ and $\{1,3\}$. So $\jac fn$ is, for odd $n>0$ prime to $f$, the product of these characters at
$n$; let $\chip$ be this product, a character modulo $f$. Each factor is primitive: $\jac\cdot p$ is a non-principal
character modulo a prime, $\chi_{-4}$ is the non-principal character modulo $4$, and $\chi_{\pm8}(5)=-1$ while
$5\equiv1\pmod4$. So $\chip$ has conductor $f$: if it were periodic modulo $f/p$ on the units for a prime $p\mid f$, then,
evaluating it at units that are $\equiv1$ modulo the other factors, the factor at $p$ would be periodic modulo its modulus
divided by $p$. It is principal only if $s=1$. For an odd prime $p\nmid s$, $\chip(p)=\jac fp=\jac sp$ (the product
formula holds for every odd $n>0$ prime to $f$, also for the primes of $b$). If $f$ is odd and $s\ne1$, then
$s\equiv1\pmod4$, and $\chip(2)=\chip(s+2)=\jac s{s+2}=\jac{s+2}s=\jac2s$ by reciprocity, which is $1$ if and only if
$s\equiv\pm1\pmod8$, that is, $s\equiv1\pmod8$; if $s=1$, $\chip(2)=1$.
\end{proof}

\begin{lemma}\label{lem:S}
Let $N\ge1$, let $\rho$ be a unit modulo $N$, and $C:=\{n\ge1:\gcd(n,2a)=1,\ n\equiv\rho\pmod N\}$. If $f\mid N$, then
$\chip(n)=\chip(\rho)$ for every $n\in C$. If $f\nmid N$, then $\chip$ takes both values $1$ and $-1$ on $C$.
\end{lemma}

\begin{proof}
If $f\mid N$, every $n\in C$ is $\equiv\rho\pmod f$. Let $f\nmid N$ and $d:=\gcd(N,f)$, a proper divisor of $f$. The units
$x$ modulo $f$ with $x\equiv\rho\pmod d$ form a coset of the kernel of the reduction $(\Z/f\Z)^\times\to(\Z/d\Z)^\times$,
and $\chip$ is not trivial on that kernel, since otherwise it would be periodic modulo $d$ on the units, against
Lemma~\ref{lem:prim}; so it takes both values on the coset. For such an $x$, the congruences $n\equiv\rho\pmod N$ and
$n\equiv x\pmod f$, which agree modulo $d$, and $n\equiv1$ modulo each prime of $2a$ that divides neither $N$ nor $f$, have
a solution $n\ge1$, and $n\in C$, as $\rho$ and $x$ are units.
\end{proof}

\emph{Notation.} Let $r\bmod m$ be a class with $g$ even that satisfies (i). Put $Q:=m/g$ and $R:=r/g$, a unit modulo $Q$
(Lemma~\ref{lem:unit}), and $\ell:=\ell_a(g_a)$, which is prime to $g$ (Lemma~\ref{lem:unit}) and odd (if $\ell$ were
even, then $2\mid\gcd(\ell,m)=h\mid r-1$, while $r$ is even). Let $L:=\lcm(Q,\ell)$, and let $\alpha_1$ be the class modulo $L$ with $\alpha_1\equiv
R\pmod Q$ and $\alpha_1\equiv g^{-1}\pmod\ell$; it exists, as $\gcd(Q,\ell)=h$ and $R\equiv g^{-1}\pmod h$ by (i), and it
is the class $\alpha_u$ of Section~\ref{sec:iiis} for $u=1$. For a prime $p\mid2a$ the \emph{room} at $p$ is
$\rho_p:=v_p(a)-v_p(g)$ if $p\mid a$, and $\rho_2:=v_2(a-1)-v_2(g)$ if $p=2\nmid a$. Finally
\[
S_-:=\{p\text{ prime}:\ p\mid2a,\ p\nmid f,\ \chip(p)=-1\}.
\]

\begin{proposition}[A criterion]\label{prop:crit}
Let $r\bmod m$ be a class with $g$ even that satisfies \textup{(i)} and \textup{(ii)}. Then
\begin{enumerate}[label=(\alph*)]
\item \textup{(iii)} holds if and only if $f\nmid Q$, or $\chip(R)=1$, or some $p\in S_-$ has $p\nmid Q$;
\item \iiis{} holds if and only if $f\nmid L$, or $\chip(\alpha_1)=1$, or some $p\in S_-$ has $p\nmid L$ and
$\rho_p\ge1$.
\end{enumerate}
\end{proposition}

(The value $\chip(R)$ is used only when $f\mid Q$, and $\chip(\alpha_1)$ only when $f\mid L$; then $R$, resp.\
$\alpha_1$, is a unit modulo $f$.)

\begin{proof}
(a) The integers $k\ge1$ with $k\equiv r\pmod m$ are the $k=gK$ with $K\ge1$, $K\equiv R\pmod Q$. Write $K=wK'$ with $w$
the largest divisor of $K$ whose prime factors divide $2a$. As $R$ is a unit modulo $Q$, $w$ is prime to $Q$ and
$K'\equiv Rw^{-1}\pmod Q$; and $k_{2a}=g_{2a}K'$, so $\jac a{k_{2a}}=\jac a{g_{2a}}\jac a{K'}=\chip(K')$, since every prime
$q\mid g_{2a}$ has $\ell_a(q)\mid\ell$ odd and so $\jac aq=1$ (Lemma~\ref{lem:oddorder}(a)). Conversely, every $w\ge1$
composed of primes of $2a$ and prime to $Q$, and every $K'\ge1$ prime to $2a$ with $K'\equiv Rw^{-1}\pmod Q$, give an
integer $k=gwK'$ of the class. So (iii) holds if and only if $\chip(K')=1$ for some such $w$ and $K'$. If $f\nmid Q$,
Lemma~\ref{lem:S} (with $N=Q$ and $w=1$) gives such a $K'$. If $f\mid Q$, then $\chip(K')=\chip(R)\chip(w)$ for all such
$w$, $K'$ (Lemma~\ref{lem:S}; $w$ is a unit modulo $f$), and $\chip(w)=\prod_{p\mid w}\chip(p)^{v_p(w)}$; so (iii) holds
if and only if $\chip(R)=1$ or some prime $p\mid2a$ with $p\nmid Q$ has $\chip(p)=-1$ (take $w=p$), and such a $p$ does
not divide $f$, so it lies in $S_-$.

(b) The $2a$-cofactors of $r\bmod m$ are the integers $u\ge1$ composed of primes $p\mid2a$ with $p\nmid L$, with
$v_p(u)\le\rho_p$ for $p\mid a$, and $v_2(u)\le\rho_2$ if $a$ is odd; and $\ell_a((gu)_a)=\ell$ for each of them. Indeed
(G1) says $v_p(u)\le\rho_p$ for $p\mid a$. If $a$ is odd, $(gu)_a$ contains $2^{v_2(gu)}$, and $\ell_a(2^e)$ is a power
of $2$, equal to $1$ if and only if $e\le v_2(a-1)$; so (G2) forces $v_2(u)\le\rho_2$. Under these bounds
$\ell_a((gu)_a)=\ell$ (for $a$ even, $(gu)_a=g_a$; for $a$ odd, $(gu)_a$ and $g_a$ differ only in their powers of $2$,
at which $a$ has order $1$), so (G2) holds, and (G3) says $\gcd(u,\ell)=1$, as $\gcd(g,\ell)=1$; with $\gcd(u,Q)=1$, $u$ is
prime to $L$. Call this set of cofactors $U$; it contains $1$ by (i) and (ii). For $u\in U$ the conditions on $\beta$ in
Definition~\ref{def:iiis} say that $\beta\ge1$ is prime to $2a$, $\beta\equiv\alpha_1u^{-1}\pmod L$ and $\chip(\beta)=1$.
If $f\nmid L$, Lemma~\ref{lem:S} with $N=L$ and $u=1$ gives such a $\beta$. If $f\mid L$, then $\chip(\beta)=
\chip(\alpha_1)\chip(u)$ for all such $\beta$ (Lemma~\ref{lem:S}), and $\chip(u)=\prod_{p\mid u}\chip(p)^{v_p(u)}$. Some
$u\in U$ has $\chip(u)=-1$ if and only if some prime $p\mid2a$ with $p\nmid L$, $\chip(p)=-1$ and $\rho_p\ge1$ exists
(then $u=p\in U$); such a $p$ does not divide $f$, so it lies in $S_-$.
\end{proof}

\begin{lemma}[Bang, Zsigmondy]\label{lem:Z}
Let $A\ge2$ be an integer and $p$ an odd prime. There is a prime $q$ with $\ell_A(q)=p$.
\end{lemma}

\begin{proof}
Let $\Phi:=(A^p-1)/(A-1)=1+A+\dots+A^{p-1}\ge2^p-1>p$. Let $q$ be a prime factor of $\Phi$; then $A^p\equiv1\pmod q$, so
$\ell_A(q)\in\{1,p\}$, and if $\ell_A(q)=1$ then $\Phi\equiv p\pmod q$, so $q=p$. If $p\mid\Phi$, then $A\equiv A^p\equiv1
\pmod p$; with $A=1+pk$, $A^i\equiv1+ipk\pmod{p^2}$, so $\Phi\equiv p+p^2k(p-1)/2\equiv p\pmod{p^2}$ and $p\parallel\Phi$.
So $\Phi/p^{v_p(\Phi)}\ge\Phi/p>1$ has a prime factor $q\ne p$, and $\ell_A(q)=p$.
\end{proof}

This is the case of odd prime exponent of the theorem of Bang \cite{Bang} (for $B=1$) and Zsigmondy \cite{Zs} that $A^n-B^n$
has a prime factor that divides no $A^j-B^j$ with $j<n$, apart from listed exceptions (the statement and the references
as in \cite[p.~1]{FW}); the proof above is self-contained.

\begin{proposition}\label{prop:Bcond}
Let $a\ge2$. Then $a\in\cB$ if and only if $f$ is $1$ or a prime power and $\chip(p)=1$ for every prime $p\mid2a$ with
$p\nmid f$, that is, if and only if $S_-$ is empty and $f$ is $1$ or a prime power.
\end{proposition}

\begin{proof}
$f=1$ if and only if $s=1$; for $s\equiv1\pmod4$ and $s\ne1$, $f=s$ is a prime power if and only if $s$ is prime; and
otherwise $f=4s$ is a prime power if and only if $s=2$, as $s$ is squarefree. So $f$ is $1$ or a prime power if and only
if $s=1$, $s=2$, or $s$ is a prime $\equiv1\pmod4$. In these cases the primes $p\mid2a$ with $p\nmid f$ are the odd primes
$q\mid a$ with $q\nmid s$, where $\chip(q)=\jac sq$, and, if $f$ is odd (that is, $s=1$ or $s$ a prime $\equiv1\pmod4$),
the prime $2$, where $\chip(2)=1$ if and only if $s\equiv1\pmod8$ (Lemma~\ref{lem:prim}); for $s=2$, $2\mid f=8$. So the
condition of the proposition is \eqref{eq:B}.
\end{proof}

\begin{proposition}\label{prop:classes}
\textup{(B)} Suppose that $S_-$ is not empty, and let $p\in S_-$. Put $g:=2p^{v_p(a)}$ if $p$ is odd, $g:=2^{v_2(a)}$ if
$p=2\mid a$, and $g:=4$ if $p=2\nmid a$; put $Q:=\lcm(f,\rad(2a)/p)$, and let $R$ be a unit modulo $Q$ with
$\chip(R)=-1$. Then the class $gR\bmod gQ$ satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}, and not \iiis.

\textup{(A)} Suppose that $S_-$ is empty and that $f$ is neither $1$ nor a prime power. Let $p$ be an odd prime dividing
$s$, and $q$ a prime with $q\nmid2a$ such that $\ell_a(q)$ is odd, divisible by $p$ and not divisible by $f$; by
Lemma~\ref{lem:Z} a prime $q$ with $\ell_a(q)=p$ is one. Put $g:=2q$, $\ell:=\ell_a(q)$ and $Q:=f/p$. There is a unit $R$
modulo $Q$ with $R\equiv g^{-1}\pmod{\gcd(\ell,Q)}$ such that the class $\alpha_1$ modulo $\lcm(Q,\ell)$ with
$\alpha_1\equiv R\pmod Q$ and $\alpha_1\equiv g^{-1}\pmod\ell$ has $\chip(\alpha_1)=-1$; for such an $R$ the class
$gR\bmod gQ$ satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}, and not \iiis.
\end{proposition}

\begin{proof}
In both cases $\gcd(gR,gQ)=g\gcd(R,Q)=g$, which is even.

(B) Here $\chip(p)=-1$, so $\chip$ is not principal and $f\ne1$; as $f\mid Q$, $R$ exists. And $p\nmid Q$, as $p\nmid f$
and $p\nmid\rad(2a)/p$. (ii): $g/g_a$ is $p^{v_p(a)}$ or $2p^{v_p(a)}$ (as $a$ is odd or even) if $p$ is odd, $2^{v_2(a)}$ if $p=2\mid a$, and
$1$ if $p=2\nmid a$; it divides $a$. (i): $g_a$ is $1$ or $2$ if $p$ is odd, $1$ if $p=2\mid a$; if $p=2\nmid a$, then
$f$ is odd, so $s\equiv1\pmod4$, and $\chip(2)=-1$ gives $s\equiv5\pmod8$, so $a\equiv5\pmod8$ ($b$ is odd) and
$\ell_a(4)=1$. So $\ell_a(g_a)=1$, $h=1$, and (i) holds. (iii): $f\mid Q$, and $p\in S_-$ does not divide $Q$, so
Proposition~\ref{prop:crit}(a) applies. Not \iiis: here $L=Q$, $\alpha_1=R$, $f\mid L$ and $\chip(\alpha_1)=-1$; the only
prime of $2a$ that does not divide $L$ is $p$, and $\rho_p=0$ (for $p\mid a$, $v_p(g)=v_p(a)$; for $p=2\nmid a$,
$v_2(a-1)=2=v_2(g)$); so Proposition~\ref{prop:crit}(b) shows that \iiis{} fails.

(A) As $\ell\mid q-1$ is odd and $q\nmid2a$, $\gcd(g,\ell)=1$, and $\ell_a(g_a)=\ell$ ($g_a$ is $2q$ or $q$, and
$\ell_a(2)=1$). (ii): $g/g_a\in\{1,2\}$, and it is $2$ only if $a$ is even. Since $p$ divides $s$ once, $v_p(f)=1$, so $p\nmid
Q$, and $Q>1$ as $f\ne p$. The class $\alpha_1$ modulo $\lcm(Q,\ell)$ is a unit, and $f\mid\lcm(Q,\ell)$, as $p\mid\ell$; as
$R$ runs over the units modulo $Q$ with $R\equiv g^{-1}\pmod{\gcd(\ell,Q)}$, the residue of $\alpha_1$ modulo $f$ runs
over the units $x$ modulo $f$ with $x\equiv g^{-1}\pmod{\gcd(\ell,f)}$, a coset of the kernel of the reduction modulo
$\gcd(\ell,f)$, which is a proper divisor of $f$ as $f\nmid\ell$; so, as in the proof of Lemma~\ref{lem:S}, $\chip$ takes
the value $-1$ on it, and $R$ exists. (i): $h=\gcd(\ell,gQ)=\gcd(\ell,Q)$ divides $gR-1$. (iii): $f\nmid Q$, so
Proposition~\ref{prop:crit}(a) applies. Not \iiis: $L=\lcm(Q,\ell)$, $f\mid L$, $\chip(\alpha_1)=-1$ and $S_-$ is empty,
so Proposition~\ref{prop:crit}(b) shows that \iiis{} fails.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bases}]
Let $a\in\cB$, so that $S_-$ is empty and $f$ is $1$ or a prime power (Proposition~\ref{prop:Bcond}), and let $r\bmod m$,
with $g$ even, satisfy (i)--(iii). Suppose that \iiis{} fails. By Proposition~\ref{prop:crit}(b), $f\mid L$ and
$\chip(\alpha_1)=-1$. If $f\mid Q$, then $\chip(\alpha_1)=\chip(R)$, and Proposition~\ref{prop:crit}(a), with $S_-$
empty, gives $\chip(R)=1$, a contradiction. If $f\nmid Q$, then $f\ne1$, and as $f\mid\lcm(Q,\ell)$ with $\ell$ odd, some
odd prime $p\mid f$ divides $\ell$ and not $Q$ (if $f=8$, then $8\mid Q$). As $f$ is a prime power, $f=p$. Then
$\alpha_1\equiv g^{-1}\pmod p$, so $\chip(\alpha_1)=\chip(g)$ ($g$ is prime to $p$, as $\gcd(g,\ell)=1$). A prime $q\mid g$
with $q\nmid2a$ divides $g_a$, so $\ell_a(q)\mid\ell$ is odd and $\chip(q)=\jac aq=1$ (Lemma~\ref{lem:oddorder}(a)); a prime
$q\mid g$ with $q\mid2a$ is not $p$, so $q\nmid f$, and $\chip(q)=1$ as $S_-$ is empty. So $\chip(\alpha_1)=1$, a
contradiction.

Let $a\notin\cB$. By Proposition~\ref{prop:Bcond}, either $S_-$ is not empty, or $S_-$ is empty and $f$ is neither $1$ nor
a prime power; in the second case $s\ne1,2$, so $s$ has an odd prime factor. Proposition~\ref{prop:classes}, (B) or (A),
gives a class with $g$ even that satisfies (i)--(iii) and not \iiis.
\end{proof}

For $a=5$ the classes (B) (with $p=2$) are $8$ and $12\bmod20$, for $a=13$ they include $8\bmod52$, and for $a=18$
(with $p=3$) they are $54$ and $90\bmod144$ (Remark~\ref{rem:mech}). The classes (A) include $26\bmod104$ for $a=3$ ($q=13$),
$174\bmod232$ for $a=7$ ($q=29$), $22\bmod264$ for $a=15$ ($p=5$, $q=11$), all with $\ell_a(q)=p$, and $38\bmod304$ for
$a=6$ ($p=3$, $q=19$, $\ell_6(19)=9$).

\begin{remark}[Formal verification]\label{rem:lean3}
Theorem~\ref{thm:bases} is the theorem \tn{theorem2} of a third pair of Lean files, in which $s$ is the product of the
primes that divide $a$ to an odd power and $\cB$ is defined by~\eqref{eq:B}; Theorem~\ref{thm:main}(b), in the form of
Section~\ref{ss:notproved}~(2), is the theorem \tn{printedFails}, and the statement that both forms of the conjecture fail
for every $a\ge2$ not in $\cB$ is the theorem \tn{printedFailsBothForms}. The formal proof of the ``only if'' part
constructs other classes than those of Proposition~\ref{prop:classes}, of the same two kinds, and uses Jacobi symbols and
the reciprocity laws in place of $\chip$ and Lemmas~\ref{lem:prim} and~\ref{lem:S}; Lemma~\ref{lem:Z} is a lemma of the
proof file. Controls prove that $38\bmod304$ ($a=6$) and $22\bmod264$ ($a=15$) satisfy (i)--(iii) and not \iiis, and
that $2$, $4$, $8$, $9$, $17$, $98$ and $657$ lie in $\cB$ and $3$, $5$, $6$, $11$, $15$, $18$, $33$, $65$ and $153$
do not.
\end{remark}

\begin{proposition}[The least killing modulus]\label{prop:kill}
Let $r\bmod m$ be a class with $g$ even that satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)} but not \iiis,
and put
\[
t_0:=\prod_{p\mid f,\ p\nmid Q}p\cdot\prod_{p\in S_-,\ p\nmid Q}p .
\]
For a positive multiple $M$ of $m$, no refinement of $r\bmod m$ to $M$ satisfies \textup{(i)}--\textup{(iii)} if and
only if $mt_0\mid M$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:crit}(b), $f\mid L$ and $\chip(\alpha_1)=-1$, and $\rho_p=0$ for every $p\in S_-$ with $p\nmid
L$. A prime $p\mid f$ with $p\nmid Q$ divides $\ell$, so it is odd; and for $p\mid f$ with $p\mid Q$, $v_p(f)\le v_p(Q)$
($\ell$ is odd, and odd primes divide $f$ once). Let $M=tm$ and $r'\equiv r\pmod m$, and $g':=\gcd(r',M)$. For $p\mid Q$,
$v_p(r)=v_p(g)<v_p(m)$, so $v_p(r')=v_p(g)$; hence $g'=gu'$ with $u'$ prime to $Q$. Put $Q':=M/g'=tQ/u'$ and
$R':=r'/g'$; then $u'R'\equiv R\pmod Q$.

Let $mt_0\mid M$, and suppose that $r'\bmod M$ satisfies (i) and (ii). Then $\ell':=\ell_a(g'_a)$ is odd (as in the
Notation: otherwise $2\mid\gcd(\ell',M)\mid r'-1$, while $r'$ is even), $\ell\mid\ell'$,
and no prime of $g'$ divides $\ell'$ (Lemma~\ref{lem:unit}); by Proposition~\ref{prop:crit}(a), applied to $r'\bmod M$,
it suffices to show that $f\mid Q'$, $\chip(R')=-1$ and every $p\in S_-$ divides $Q'$. A prime $p\mid f$ with $p\mid Q$
has $v_p(Q')\ge v_p(Q)\ge v_p(f)$; a prime $p\mid f$ with $p\nmid Q$ divides $\ell\mid\ell'$, so $p\nmid u'$ and
$v_p(Q')=v_p(t)\ge1$; so $f\mid Q'$. Next, modulo the prime powers of $f$ that divide $Q$, $R'\equiv Ru'^{-1}\equiv
\alpha_1u'^{-1}$; at a prime $p\mid f$ with $p\nmid Q$, $p$ divides $\ell'$ and $M$, so (i) gives $g'R'\equiv1\pmod p$,
and $R'\equiv g^{-1}u'^{-1}\equiv\alpha_1u'^{-1}\pmod p$. So $\chip(R')=\chip(\alpha_1)\chip(u')=-\chip(u')$. A prime
$p\mid u'$ with $p\nmid2a$ divides $g'_a$, so $\ell_a(p)\mid\ell'$ is odd and $\chip(p)=\jac ap=1$; a prime $p\mid u'$ with $p\mid2a$ divides neither $Q$
nor $\ell'$, so $p\nmid L$, and $v_p(g')>v_p(g)$ requires $\rho_p\ge1$ (by (ii) for $r'\bmod M$ if $p\mid a$, and, if
$p=2\nmid a$, because $\ell'$ is odd, so that $v_2(g')\le v_2(a-1)$); so $p\notin S_-$, $p\nmid f$ and $\chip(p)=1$.
Hence $\chip(u')=1$ and $\chip(R')=-1$. Finally let $p\in S_-$. If $p\mid Q$, then $p\mid Q'$. If $p\nmid Q$, then $p\mid
t_0\mid t$, and $p\nmid u'$ (if $p\mid\ell$, because $p\mid\ell'$; otherwise $p\nmid L$, $\rho_p=0$, and $p\mid u'$ would
need $\rho_p\ge1$), so $v_p(Q')=v_p(t)\ge1$.

Let $mt_0\nmid M$, so that some prime $p_0\mid t_0$ does not divide $t$. Take $R'$ a unit modulo $tQ$ with $R'\equiv
R\pmod Q$ and $R'\equiv g^{-1}\pmod{\gcd(\ell,tQ)}$ (the two agree modulo $\gcd(\ell,Q)=h$), and $r':=gR'$. Then
$r'\equiv r\pmod m$, $\gcd(r',M)=g$, $\gcd(\ell,M)$ divides $gR'-1$, (ii) is that of $r\bmod m$, and (iii) holds by
Proposition~\ref{prop:crit}(a) for $r'\bmod M$, whose $Q'=tQ$: if $p_0\mid f$, then $p_0\nmid Q$ and $f\nmid tQ$; if
$p_0\in S_-$, then $p_0\nmid tQ$.
\end{proof}

Proposition~\ref{prop:kill} gives $t_0=3$ for $26\bmod104$ ($a=3$), $t_0=2$ for $8$ and $12\bmod20$ ($a=5$) and for
$8\bmod52$ ($a=13$), and $t_0=7$ for $174\bmod232$ ($a=7$) (Remark~\ref{rem:refine}). It need not be a prime: for $a=45$
the class $72\bmod180$ has $f=5$, $S_-=\{2,3\}$ and $t_0=6$, and its refinements modulo $2m$ and modulo $3m$ include
classes that satisfy (i)--(iii).

\begin{remark}[Least classes]\label{rem:least}
For each $a\le100$ not in $\cB$ (there are $80$ of them) the least class (least modulus, and least residue for it) that
satisfies (i)--(iii) but not \iiis, and so contains no base-$a$ pseudoprime by Lemma~\ref{lem:N}, was found by two
programs (Section~\ref{sec:checks}). For $a=6$, $10$, $11$ and $15$ it is $38\bmod304$, $62\bmod496$, $794\bmod3176$
and $22\bmod264$; the largest modulus for $a\le100$ is $21256$ ($5314\bmod21256$, $a=83$). We do not have a formula for
the least modulus.
\end{remark}

\begin{remark}[The number of bases in $\cB$]\label{rem:count}
The number of $a\le x$ in $\cB$ is of order $x/\log x$. It is at least the number of primes $p\le x$ with
$p\equiv1\pmod8$, which lie in $\cB$. An element $a=sb^2$ of $\cB$ has $s\le2$ or $s$ prime, so there are at most
$2\sqrt x+\sum_{b\le x^{1/4}}\pi(x/b^2)+\sum_{b>x^{1/4}}x/b^2\ll x/\log x$ of them up to $x$.
\end{remark}

\begin{remark}[The stronger reading of \textup{(iii)}]\label{rem:stronger}
Theorems~\ref{thm:stable} and~\ref{thm:bases} also hold when (iii) is read in the stronger form ``$a$ is a square
modulo $k_{2a}$ for some $k\ge1$ in the class''. Propositions~\ref{prop:B} and~\ref{prop:crit}(a) use (iii) only in the
weaker form. In Proposition~\ref{prop:C} one may take $N$ prime, by Dirichlet's theorem; then $a$ is a square modulo $N$,
as $\jac aN=1$, and modulo every prime power $q^e\parallel g_{2a}$, where $a$ has odd order, so the witness $n_0$ has the
stronger property. The classes of Proposition~\ref{prop:classes} have witnesses $k=gwK'$ as in the proof of
Proposition~\ref{prop:crit}(a), and one may take $K'$ prime.
\end{remark}

\section{Inputs from the earlier paper, and their extensions}\label{sec:inputs}

\subsection{The statements we use}
We use the following results of \cite{Mel}; there $(a,b)$ denotes a pair of integers, and we need only $(a,b)=(1,1)$.

\begin{theorem}[{\cite[Theorems~1.5 and~1.7]{Mel}}]\label{thm:B}
Let $m_0$ be a positive odd squarefree integer, $\ell_0$ a positive integer, $q_0$ a positive even integer and $a_0$ an
integer prime to $q_0$ with $(a_0-1,q_0)=2$. For every $\eps>0$ and every $x\ge x_0(\eps,m_0,\ell_0,a_0,q_0)$
(ineffectively) there are more than $x^{1/108-\eps}$ squarefree $\Pi\le x$, prime to $2m_0$, with
$\omega(\Pi)\equiv2\pmod{\ell_0}$, such that every prime $p\mid\Pi$ satisfies $p\equiv a_0\pmod{q_0}$ and $p-1\mid
m_0\Pi-1$.
\end{theorem}

The case $4\nmid\ell_0$ is \cite[Theorem~1.5]{Mel}, Larsen's Proposition~1 \cite[p.~6]{L} with the exponent $1/108$ in
place of $1/168$; \cite[Theorem~1.7]{Mel} removes the condition on $\ell_0$. Theorem~\ref{thm:B} is also
\cite[Proposition~4.1]{Mel} for $(a,b)=(1,1)$ and $m=m_0$, with the second pair of parameters of \cite[(2.1)]{Mel}.

\begin{lemma}[{\cite[Lemma~9.5]{Mel}, the case $\sigma=1$}]\label{lem:split}
Let $v\ne1$ be a squarefree integer, $F:=\Q(\sqrt v)$ and $\chi_F$ its quadratic character (so $\chi_F(n)=\jac vn$ for odd
$n>0$), and let $W$ be a positive integer divisible by $8v$. Let $c$ be an integer with $(c,W)=1$, $c\equiv3\pmod4$,
$(\frac{c-1}2,\frac W2)=1$ and $\chi_F(\frac{c-1}2)=1$. Then there are primes $p\equiv c\pmod W$, as large as we please,
such that $\chi_F(\ell)=1$ for every prime $\ell\mid\frac{p-1}2$.
\end{lemma}

\cite[Lemma~9.5]{Mel} gives more than $\eta_0x/(\log x)^{3/2}$ such primes up to $x$; we use only their existence.

\begin{lemma}[{\cite[Lemma~9.6]{Mel}}]\label{lem:18plus}
Let $\alpha\bmod q$ be a reduced residue class containing integers $\equiv1$ or $11\pmod{12}$, and let $G$ be a positive
odd squarefree integer. There is a squarefree odd $P$ with at least two prime factors, all $\equiv3\pmod4$ and none
dividing $G$, such that $\lambda(P)/2$ is odd and prime to $q$ and to $GP$, $\alpha^{-1}P\equiv1\pmod q$, and $GP$ is a
square modulo $\lambda(P)/2$.
\end{lemma}

These statements are proved in \cite{Mel}, on the basis of Larsen's paper \cite{L}, an arXiv preprint, and, for
Lemmas~\ref{lem:split} and~\ref{lem:18plus}, of Iwaniec's half-dimensional sieve \cite[Section~1.4]{Mel}. Their formal
counterparts \tn{thm\_1\_5}, \tn{thm\_1\_7}, \tn{lemma\_9\_5\_split} and \tn{lemma\_9\_6\_square\_multiplier}, and
\tn{p246f\_general} for \cite[Proposition~4.1]{Mel} with $m$ odd and squarefree, are accepted by the verifier of the
Prove2Me platform \cite[Appendix~A, Tables~2 and~3]{Mel}.

\subsection{Seeds for every modulus}

\begin{proposition}\label{prop:seedsstar}
Let $m$ be a positive integer and $e_m:=\gcd(m,2)$. Let $q_0$ be a positive even integer, $a_0$ an integer prime to $q_0$
with $(a_0-1,q_0)=2$, and $\ell_0$ a positive integer. For every $\eps>0$ and every $x\ge x_0(\eps,m,q_0,a_0,\ell_0)$
(ineffectively) there are more than $x^{1/108-\eps}$ squarefree $\Pi\le x$, prime to $2mq_0$, with
$\omega(\Pi)\equiv2\pmod{\ell_0}$, such that every prime $p\mid\Pi$ satisfies
\[
p\equiv a_0\pmod{q_0}\qquad\text{and}\qquad\frac{p-1}{e_m}\ \Big|\ m\Pi-1 .
\]
\end{proposition}

For odd squarefree $m$ this is Theorem~\ref{thm:B}. What is new is $m$ even, where only $\frac{p-1}2\mid m\Pi-1$ is
possible because $m\Pi-1$ is odd, and $m$ not squarefree. The proof is that of \cite[Proposition~4.1]{Mel} at
$(a,b)=(1,1)$, with the changes listed below. There $\tau:=bm^{-1}$ is the target, read as a residue modulo any integer
prime to $m$; for even $m$ it must be read modulo even integers as well, and we use the following residue.

\begin{lemma}\label{lem:tau}
Write $m=2^jm'$ with $m'$ odd. Call a positive integer $N$ \emph{$m$-admissible} if $\gcd(N,m')=1$ and, when $j\ge1$,
$4\nmid N$. For such $N$ let $\tau_N:=m^{-1}\bmod N$ if $N$ or $m$ is odd, and, if $N=2N'$ and $m$ are even, let $\tau_N$ be
the odd residue modulo $N$ with $\tau_N\equiv m^{-1}\pmod{N'}$. Then:
\begin{enumerate}[label=($\tau$\arabic*)]
\item $\tau_N$ is a unit modulo $N$;
\item if $N_1\mid N_2$ are $m$-admissible, then $\tau_{N_2}\equiv\tau_{N_1}\pmod{N_1}$;
\item if $N_1,N_2$ are coprime and $m$-admissible, then so is $N_1N_2$, and $\tau_{N_1N_2}\equiv\tau_{N_i}\pmod{N_i}$
for $i=1,2$;
\item for odd $Y$, $Y\equiv\tau_N\pmod N$ if and only if $mY\equiv1\pmod{N/\gcd(N,m,2)}$;
\item for a prime $q\equiv3\pmod4$ not dividing $m$, $\tau_q$ has odd order modulo $q$ if and only if $\jac mq=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $N$ is odd, or $m$ is odd, then $\gcd(N,m)=1$ and $\tau_N=m^{-1}$, and ($\tau$1)--($\tau$4) are clear. Let $N=2N'$
and $m$ be even. Then $\tau_N$ is odd and a unit modulo $N'$, which is ($\tau$1); and for odd $Y$, $Y\equiv\tau_N\pmod N$
if and only if $Y\equiv m^{-1}\pmod{N'}$, which is ($\tau$4). For ($\tau$2), if $N_1$ is odd, both residues are
$\equiv m^{-1}$ modulo $N_1$; if $N_1$ is even, both are odd and $\equiv m^{-1}$ modulo $N_1/2$. For ($\tau$3), at most one
of $N_1,N_2$ is even, so $N_1N_2$ is $m$-admissible, and ($\tau$2) applies. For ($\tau$5), $(\Z/q\Z)^{\times}$ is cyclic
of order $2\cdot\frac{q-1}2$ with $\frac{q-1}2$ odd, so a unit has odd order if and only if it is a quadratic residue, and
$\jac{m^{-1}}q=\jac mq$.
\end{proof}

\begin{lemma}\label{lem:moduli}
Let $m\ge1$. For large $y$ there are $\gg_my/\log^3y$ primes $q\le y$ with $q\equiv-1\pmod{8m}$ such that $(q-1)/2$ is
odd, squarefree, with two or more prime factors, each at least $y^{1/6-\iota}$. Every such $q$ satisfies $q\nmid m$ and
$\jac mq=1$, so $\tau_q$ has odd order modulo $q$.
\end{lemma}

\begin{proof}
This is the proof of \cite[Lemma~3.2]{Mel}, with $r:=4m$ and $\beta\equiv-\bar p\pmod{4m}$, where $p\bar p\equiv1\pmod{4m}$,
in place of $r=2K$ and $\beta\equiv\bar p\frac{c-1}2$; the choices of $d=2p$, $x_p=y/(2p)$, $\delta$ and $\eps$ are those
of \cite{Mel}. The hypotheses of \cite[Fact~F1]{Mel} (Larsen's Lemma~2 \cite[p.~10]{L}) hold: $(\beta,r)=1$, and as
$p\bar p\equiv1\pmod{4m}$ gives $2p\bar p\equiv2\pmod{8m}$, $\beta d+1=2p\beta+1\equiv1-2p\bar p\equiv-1\pmod{8m}$, so
$(\beta d+1,r)=1$. Every $k\equiv\beta\pmod{4m}$ is odd, so $(q-1)/2=pk$ is odd, and $q=2pk+1\equiv2p\beta+1\equiv-1\pmod
{8m}$; this replaces the sentence of \cite{Mel} that derives $q\equiv c\pmod{4K}$. The rest of that proof (the
Bombieri--Vinogradov theorem on average over $p$, the discarded $k$, and the bound of six pairs $(p,k)$ for each $q$)
does not involve $r$ or $c$. For large $y$, $q>y^{1/6-\iota}>m$. Write $m=2^jm'$ with $m'$ odd. Then $\jac2q=1$ as
$q\equiv7\pmod8$, and by reciprocity $\jac{m'}q=\jac q{m'}(-1)^{\frac{m'-1}2\cdot\frac{q-1}2}=\jac{-1}{m'}
(-1)^{\frac{m'-1}2}=1$, because $q\equiv-1\pmod{m'}$ and $\frac{q-1}2$ is odd. The last assertion is ($\tau$5).
\end{proof}

The class $q\equiv-1\pmod{8m}$ is Larsen's own \cite[Lemma~7, p.~19]{L}, with $8m$ for his $4m_0$; \cite{Mel} replaces
Larsen's lemma because of the shift $b$, and at $b=1$ the class $-1$ is available again.

\begin{proof}[Proof of Proposition~\ref{prop:seedsstar}]
We run the proof of \cite[Proposition~4.1]{Mel} for $(a,b)=(1,1)$, with the second pair of parameters, for every
$\ell_0$ as in \cite[Section~9.1]{Mel}, and with the following changes; every modulus to which that proof applies $\tau$
is $m$-admissible (the moduli $q\in\cQ$, $L_j$ and $L_2(p)$ are odd with prime factors above $y^{1/2}>m$; the cofactors
$k_j$ are $\equiv2\pmod4$ with the prime factors of $k_j/2$ above $x^{\iota}>m$; and $k_jL_j$, $L$ are products of
these), and there we read $\tau$ as $\tau_N$. For odd $m$ we have $\tau_N=m^{-1}$, items (3)--(6) change nothing, and
the changes are item~(1) and that $m$ need not be squarefree.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{The moduli} \cite[Section~4.1]{Mel}. Run \cite[Fact~F5]{Mel} (Larsen's Proposition~3) with the primes of
Lemma~\ref{lem:moduli} in step (P1), in place of \cite[Lemma~3.2]{Mel} for $t_0=bm$. Property~(2$'$) there becomes
(2$^\star$): $\jac mq=1$, equivalently $\tau_q$ has odd order, for every $q\in\cQ$. As recorded in \cite[Section~4.1]{Mel},
in Larsen's Section~4 the number $m_0$ enters only through his Lemma~7 and his Property~2; Lemma~\ref{lem:moduli} has the
same conclusion as \cite[Lemma~3.2]{Mel} apart from the class of $q$, so Facts~F6 and~F7 and Property~$7^*$ of \cite{Mel}
hold as stated there, and (2$^\star$) passes to $\cQ_1,\cQ_2\subset\cQ$. The same holds in \cite[Sections~7 and~8]{Mel},
which use the moduli through Properties~(2$'$), (3)--(6) and~8, through the factorisation of $(q-1)/2$ and through the
number of primes of step~(P1), which Lemma~\ref{lem:moduli} supplies as \cite[Lemma~3.2]{Mel} does.
\item \emph{The pools} \cite[Section~4.2]{Mel}. For $a=1$ the pools are Larsen's, of primes $dk+1$; Lemma~4.5 of
\cite{Mel} is not used, and Lemma~4.4 there (at $\sigma=1$) does not involve $\tau$.
\item \emph{The pieces} \cite[Section~4.3]{Mel}. Apply \cite[Fact~F10]{Mel} with $\square=\tau_{L_2}$, which is a square
modulo $L_2$ by (2$^\star$), and with the indices exchanged with $\tau_{L_1}$. The pieces $B_\Pi$ do not involve $\tau$.
\item \emph{Lemma~4.6 of \cite{Mel}} \cite[Section~4.4]{Mel}. Its statement reads: $\tau_{k_2}^{-1}AB_{\Pi_1}\cdots
B_{\Pi_s}$ has odd order modulo $k_2$. In its proof, ``$k_2$ is prime to $bm$ and $\tau$ is a unit modulo $k_2$'' becomes
``$k_2$ is $m$-admissible, so $\tau_{k_2}$ is a unit'' (($\tau$1)); the rest of the proof uses $\tau$ only through its
component in the $2$-Sylow subgroup of $(\Z/k_2\Z)^{\times}$ and is unchanged. As $(\Z/k_2\Z)^{\times}\to(\Z/\frac{k_2}2
\Z)^{\times}$ is an isomorphism, the statement says that $mAB_{\Pi_1}\cdots B_{\Pi_s}$ has odd order modulo $k_2/2$:
Larsen's ``$m_0A$ has odd order'' read modulo $k_2/2$.
\item \emph{The assembly} \cite[Section~4.5]{Mel}. The target is $(1\bmod L,\ \tau_{k_2}(A^{(1)})^{-1}\bmod k_2,\ w_0)$
(with $0$ for $w_0$ in \cite[Section~9.1]{Mel}), trivial in $G_1$ and $H$ by (4). For the residues: modulo $k_1$,
$A^{(1)}\Pi^{(1)}\equiv1$ and $A^{(2)}\Pi^{(2)}\equiv\tau_{k_1}$; modulo $L_1$, $A^{(2)}\equiv\tau_{L_1}$ and the other
factors are $\equiv1$. So $\Pi_0\equiv\tau_{k_1L_1}\pmod{k_1L_1}$ by ($\tau$3), and as $\Pi_0$ is odd, ($\tau$4) gives
$m\Pi_0\equiv1\pmod{k_1L_1/e_m}$ ($k_1L_1$ is even); likewise for the index $2$. For the divisibility: a prime $p\mid\Pi_0$
of the pool of index $j$ has $p-1=dk_j$ with $d\mid L_j$ and $(k_j,L_j)=1$, so $\frac{p-1}{e_m}=d\cdot\frac{k_j}{e_m}$
divides $\frac{k_jL_j}{e_m}$, which divides $m\Pi_0-1$. The pool primes exceed the parameter $x$ of \cite[(2.2)]{Mel}
(by \cite[(4.1)]{Mel}), hence $m$, and are $\equiv a_0\pmod{q_0}$; so they are prime to $2mq_0$. The
count \cite[Sections~4.5--4.7 and~8]{Mel} does not involve the target.
\item \emph{Every $\ell_0$} \cite[Section~9.1]{Mel}. In the proof of \cite[Theorem~1.7]{Mel} and the paragraph
``Proposition~4.1 for every $\ell_0$'' after it, step~(i) uses that $\tau\bmod L_2$ is a quadratic residue, which is
(2$^\star$); steps~(ii) and~(iii) use $\tau$ only as a unit modulo $L$ and $k_2$, which is ($\tau$1); step~(iv) is (5).
\end{enumerate}
We have read the rest of \cite[Sections~4, 6--8 and~9.1]{Mel} for other occurrences of $m$, $\tau$ and the target, and
found none. In Larsen's own text the same holds: $m_0$ occurs in his Proposition~1, in Property~2 of his
Proposition~3, in his Lemma~7, in the odd-order claim of his Section~7 (which \cite{Mel} replaces by its Lemma~4.6) and
in his assembly, which ends with ``$\Pi_0\equiv\frac1{m_0}\pmod{k_1L_1}$'' \cite[p.~48]{L}; for even $m_0$, $1/m_0$ is not
a residue modulo the even number $k_1$, and the line becomes $\Pi_0\equiv\tau_{k_1L_1}\pmod{k_1L_1}$ with $\frac{p-1}2
\mid\frac{k_1L_1}2\mid m_0\Pi_0-1$, the divisibility $\frac{p-1}2\mid m_0\Pi-1$ that his Proposition~1 states.
\end{proof}

\subsection{Multipliers with a character}

For a multiple $q$ of $4a$, $\chi_a$ is a character modulo $q$, and by the Chinese remainder theorem it is a product of
real characters $\chi^{(\ell)}$ of the groups $(\Z/\ell^f\Z)^{\times}$, $\ell^f\parallel q$. For odd $\ell$,
$\chi^{(\ell)}$ is trivial or $u\mapsto\jac u\ell$; for $\ell=2$ it is one of $1,\chi_{-4},\chi_8,\chi_{-8}$, the real
characters modulo $8$. Call a prime $\ell$ \emph{free} if $\ell\ge5$ and $\chi^{(\ell)}\ne1$, or $\ell=2$ and
$\chi^{(2)}\in\{\chi_8,\chi_{-8}\}$, and let $\mathcal F$ be the set of free primes. Put $\eps_2:=-1$ if
$\chi^{(2)}=\chi_{-4}$ and $\eps_2:=1$ otherwise, $\eps_3:=-1$ if $3\mid q$ and $\chi^{(3)}\ne1$ and $\eps_3:=1$ otherwise,
and $\eps:=\eps_2\eps_3$. A unit $u$ modulo $q$ is \emph{admissible} if $u\equiv3\pmod4$ and $u\not\equiv1$ modulo every
odd prime of $q$. Then $u\equiv2\pmod3$ if $3\mid q$, so $\chi^{(3)}(u)=\eps_3$, and $\chi^{(2)}(u)=\eps_2$ if
$2\notin\mathcal F$; hence
\begin{equation}\label{eq:chiadm}
\chi_a(u)=\eps\prod_{\ell\in\mathcal F}\chi^{(\ell)}(u)\qquad\text{for every admissible }u.
\end{equation}
As $-1$ is admissible and $\chi_a(-1)=1$, two cases are special.
\begin{enumerate}[label=(F\arabic*),start=0]
\item If $\mathcal F=\emptyset$, then $\eps=1$ and every admissible $u$ has $\chi_a(u)=1$. This happens if and only if
$\chi_a\in\{1,\chi_{-4}\jac{\cdot}3\}$ (the characters with $\chi(-1)=1$ and no free component), that is, if and only if
$\sqf(a)\in\{1,3\}$, as $\jac3n=\chi_{-4}(n)\jac n3$.
\item If $\mathcal F=\{5\}$, then $1=\chi_a(-1)=\eps\jac{-1}5=\eps$, and an admissible $u$ (so $u\not\equiv0,1\pmod5$)
has $\chi_a(u)=1$ if and only if $u\equiv4\pmod5$. This happens if and only if $\chi_a\in\{\jac{\cdot}5,\chi_{-4}\jac
{\cdot}3\jac{\cdot}5\}$, that is, if and only if $\sqf(a)\in\{5,15\}$.
\end{enumerate}

\begin{lemma}\label{lem:residuesstar}
Let $a\ge1$ (with $\chi_1:=1$), let $q$ be a multiple of $4a$, and let $\alpha$ be a unit modulo $q$ with $\chi_a(\alpha)=1$.
Suppose that
\begin{enumerate}[label=(R\arabic*)]
\item if $3\mid q$, then $\alpha\equiv1\pmod3$ if and only if $\alpha\equiv1\pmod4$;
\item if $\sqf(a)\in\{5,15\}$, then $\alpha\equiv1\pmod5$ if and only if $\alpha\equiv1\pmod4$.
\end{enumerate}
Let $k:=2$ if $\alpha\equiv1\pmod4$ and $k:=3$ otherwise. Then there are admissible units $a_1,\dots,a_k$ modulo $q$ with
$\chi_a(a_i)=1$ for every $i$ and $a_1\cdots a_k\equiv\alpha\pmod q$. Conversely, if \textup{(R1)} or \textup{(R2)}
fails, then there are no $k'\ge2$ and admissible $a_1,\dots,a_{k'}$ with $\chi_a(a_i)=1$ and product $\alpha$.
\end{lemma}

\begin{proof}
We choose the components $a_{i,\ell}$ modulo each $\ell^f\parallel q$ and combine them by the Chinese remainder theorem.
\emph{Primes $\ell\notin\mathcal F$.} At $\ell=2$: $a_{i,2}\equiv-1$ for $i<k$ and $a_{k,2}\equiv(-1)^{k-1}\alpha$, which is
$\equiv3\pmod4$ by the choice of $k$. At $\ell=3\mid q$: the same, and $a_{k,3}\equiv(-1)^{k-1}\alpha\equiv2\pmod3$ by
(R1). At $\ell\ge5$: as in \cite[Lemma~9.4]{Mel}: for $k=3$ take $a_{3,\ell}\equiv2$ and $\alpha':=\alpha a_{3,\ell}^{-1}$,
for $k=2$ take $\alpha':=\alpha$; choose $a_{1,\ell}\not\equiv0,1,\alpha'\pmod\ell$ and $a_{2,\ell}:=\alpha'a_{1,\ell}^{-1}$.
All these are $\not\equiv0,1\pmod\ell$.

\emph{$\mathcal F=\emptyset$.} Nothing more is needed: $\chi_a(a_i)=1$ by (F0).

\emph{$\mathcal F=\{5\}$.} By $\chi_a(\alpha)=1$ and (R1) (if $\sqf(a)=15$, then $3\mid q$ and (R1) gives
$\chi_{-4}(\alpha)\jac\alpha3=1$), $\jac\alpha5=1$, so $\alpha\equiv\pm1\pmod5$, and by (R2) $\alpha\equiv(-1)^k\pmod5$.
Take $a_{i,5}\equiv4\pmod5$ for $i<k$ and $a_{k,5}:=\alpha\prod_{i<k}a_{i,5}^{-1}\equiv(-1)^{k-1}\alpha\equiv4\pmod5$. By
(F1), $\chi_a(a_i)=1$ for every $i$.

\emph{Otherwise} $\mathcal F$ contains $p^*=2$ or a prime $p^*\ge7$. At the primes of $\mathcal F\setminus\{p^*\}$ choose the
components as for $\ell\notin\mathcal F$. For $i<k$ the value $o_i:=\eps\prod_{\ell\in\mathcal F\setminus\{p^*\}}
\chi^{(\ell)}(a_{i,\ell})$ is then fixed, and we choose $a_{i,p^*}$ with $\chi^{(p^*)}(a_{i,p^*})=o_i$, so that
$\chi_a(a_i)=1$ by \eqref{eq:chiadm}. If $p^*=2$ (so $8\mid q$): $a_{i,2}\equiv3$ or $7\pmod8$ as needed ($\chi_8$ and
$\chi_{-8}$ take both values on $\{3,7\}$), and $a_{k,2}:=\alpha\prod_{i<k}a_{i,2}^{-1}\equiv3\pmod4$ by the choice of $k$.
If $p^*\ge7$: choose $a_{1,p^*},\dots,a_{k-1,p^*}$ in turn among the residues $\not\equiv0,1$ with the prescribed symbol,
the last also $\not\equiv\alpha\prod_{i<k-1}a_{i,p^*}^{-1}$; there are $\frac{p^*-3}2\ge2$ quadratic residues and
$\frac{p^*-1}2\ge3$ non-residues other than $0,1$, so this is possible, and $a_{k,p^*}:=\alpha\prod_{i<k}a_{i,p^*}^{-1}
\not\equiv0,1$. Finally $\chi_a(a_k)=\chi_a(\alpha)\prod_{i<k}\chi_a(a_i)^{-1}=1$.

Each $a_i$ is admissible, with $\chi_a(a_i)=1$ and $\prod a_i\equiv\alpha$. Conversely, admissible $a_i$ give
$\prod_{i\le k'}a_i\equiv(-1)^{k'}$ modulo $4$ and (if $3\mid q$) modulo $3$, which is (R1); and if $\sqf(a)\in\{5,15\}$,
(F1) gives $a_i\equiv4\pmod5$, so $\prod a_i\equiv(-1)^{k'}\pmod5$, which is (R2).
\end{proof}

For $\chi=1$ and a class containing integers $\equiv\pm1\pmod{12}$, Lemma~\ref{lem:residuesstar} with $a=1$ is
\cite[Lemma~9.4]{Mel}. Condition (R2) is new: for $a=5s^2$ the primes $r\equiv3\pmod4$ with $\chi_a(r)=1$ and
$r\not\equiv1\pmod5$ are those with $r\equiv19\pmod{20}$, and their products stay in $\pm1\pmod{20}$.

\begin{lemma}\label{lem:18star}
Let $q$ be a positive integer with $4\mid q$, $\chi$ a real character modulo $q$, $\alpha$ a reduced class modulo $q$ and
$G$ a positive integer. Suppose that
\begin{enumerate}[label=(R$^\star$)]
\item there are $k\ge2$ and units $a_1,\dots,a_k$ modulo $q$ with $a_i\equiv3\pmod4$, $a_i\not\equiv1$ modulo every odd
prime of $q$, $\chi(a_i)=1$ and $a_1\cdots a_k\equiv\alpha\pmod q$.
\end{enumerate}
Then there is a squarefree odd $P$, prime to $q$, with at least two prime factors, all $\equiv3\pmod4$, none dividing
$G$, and with $\chi(r)=1$ for every prime $r\mid P$, such that $\lambda(P)/2$ is odd and prime to $q$ and to $GP$,
$\alpha^{-1}P\equiv1\pmod q$, and $GP$ is a square modulo $\lambda(P)/2$. Conversely, the existence of such a $P$
implies \textup{(R$^\star$)}.
\end{lemma}

\begin{proof}
This is the proof of \cite[Lemma~9.6]{Mel} (Lemma~\ref{lem:18plus}), Steps~1--5, with $g$ replaced by $G$ and these
changes.
\emph{Step 1.} Take the $a_i$ of (R$^\star$), and $Q:=q$. (\cite{Mel} takes them from its Lemma~9.4, with $k\in\{2,3\}$;
nothing later uses $k\le3$.)
\emph{Step 2.} The primes satisfy $p_i>\max(3,q,G,p_{i-1})$, $p_i\equiv a_i\pmod q$, and the conditions at the primes of
$g$ are imposed at the odd primes of $G$. Then $M_i=\frac{p_i-1}2$ is odd and prime to $q$, to $3$ and to the odd primes
of $G$, hence to $G$, as there; and $\chi(p_i)=\chi(a_i)=1$, as $\chi$ is a character modulo $q$.
\emph{Step 3.} Put $v:=\sqf(G)\,p_1\cdots p_{k-1}$, which is squarefree (no $p_i$ divides $G$) and $\ne1$ (as $k\ge2$), and
may be even, and $W:=\lcm(48,q,8v,\prod_{p\mid G}p,\prod_{\ell\in\cL}\ell)$, so that $8v\mid W$, $16\mid W$ and every
prime of $G$ divides $W$ (a prime of even exponent in $G$ need not divide $v$). In (c1), ask $c\equiv a_k
\pmod q$ and fix $c\bmod16$ (any residue compatible with $a_k$ modulo $\gcd(q,16)$); in (c3) read ``odd primes $\ell\mid
G$''. The class $c$ is prime to $W$, $\equiv3\pmod4$ and $\not\equiv1$ modulo every odd prime of $W$, as there (at the odd
primes of $G$ by (c1)--(c3)). For the
choice of $c_1$: with $n:=\frac{c-1}2$ (odd, and prime to $v$) and $v=2^iv'$, $v'$ odd,
$\chi_F(n)=\jac2n^i(-1)^{\frac{v'-1}2\cdot\frac{n-1}2}\prod_{\ell\mid v'}\jac n\ell$; here $n\bmod8$ is fixed by $c\bmod16$
and $n\bmod\ell$ for the primes $\ell\ne p_1$ of $v'$ by (c1)--(c3), while $n\bmod p_1$ runs over all residues except $0$
and $-\frac12$; as $p_1\ge5$, $c_1$ can be chosen with $\chi_F(n)=1$.
\emph{Step 4.} Lemma~\ref{lem:split} applies to $(v,W,c)$: it is stated for every squarefree $v\ne1$ with $8v\mid W$,
even $v$ included. It gives $p_k\equiv c\pmod W$, $p_k>W$, with $\jac v\ell=1$ for every prime $\ell\mid M_k$.
\emph{Step 5.} Put $P:=p_1\cdots p_k$; $\chi(p_k)=\chi(a_k)=1$ as $c\equiv a_k\pmod q$. As there, $\lambda(P)/2=\lcm(M_1,
\dots,M_k)$ is odd and prime to $q$, $G$ and $P$ (for $M_k$: $p_k\equiv c\not\equiv1$ modulo every odd prime of $G$ and every
$p_i$, $i<k$), and $\alpha^{-1}P\equiv1\pmod q$. For a prime $\ell\mid\lambda(P)/2$, write $G=s^2\sqf(G)$; then $\ell\nmid
GP$ and $\jac{GP}\ell=\jac{vp_k}\ell$, which is $1$ in both cases of \cite{Mel} ($\ell\mid M_k$, or $\ell\in\cL$). So $GP$ is
a square modulo $\lambda(P)/2$. Also $P$ is prime to $q$, as $p_i>q$ and $p_k>W$; and no $p_i$ divides $G$, as every
prime of $G$ divides $W$ and $p_k\equiv c$ is prime to $W$.

\emph{Converse.} Let $r_1,\dots,r_k$ ($k\ge2$) be the primes of such a $P$. Each is a unit modulo $q$ and $\equiv3\pmod4$; for
an odd prime $\ell\mid q$, $\ell\nmid\frac{r_i-1}2$ because $\frac{r_i-1}2$ divides $\lambda(P)/2$, which is prime to $q$, so
$r_i\not\equiv1\pmod\ell$; $\chi(r_i)=1$; and $\prod r_i=P\equiv\alpha$. That is (R$^\star$).
\end{proof}

For $\chi=1$, $G$ odd squarefree and (R$^\star$) from \cite[Lemma~9.4]{Mel}, Lemma~\ref{lem:18star} is
Lemma~\ref{lem:18plus}. With $\chi=\chi_a$, $4a\mid q$, a prime $r\mid P$ has $r\nmid2a$ and, as $r\equiv3\pmod4$ and
$\chi_a(r)=1$, $\ell_a(r)\mid\frac{r-1}2$ (Lemma~\ref{lem:oddorder}(b)).

\subsection{Auxiliary primes}

\begin{lemma}\label{lem:aux}
Let $a\ge2$, let $\ell$ be an odd prime, let $W$ be a multiple of $4a\ell^2$, and let $c$ be a unit modulo $W$ with
$c\equiv1\pmod\ell$ and $c\not\equiv1\pmod{\ell^2}$. Then there are infinitely many primes $p\equiv c\pmod W$ such that
$a$ is an $\ell$-th power modulo $p$; for them $v_\ell(p-1)=1$ and $\ell\nmid\ell_a(p)$. If moreover $c\equiv3\pmod4$ and
$\chi_a(c)=1$, then $\ell_a(p)$ is odd and divides $\frac{p-1}2$.
\end{lemma}

\begin{proof}
If $a=s^\ell$ for an integer $s$, every prime $p\equiv c\pmod W$ works, and Dirichlet's theorem applies. Otherwise let
$\alpha:=a^{1/\ell}>0$, $\zeta$ a primitive $\ell$-th root of unity and $K:=\Q(\zeta,\alpha)$. The polynomial $X^\ell-a$
is irreducible over $\Q$: if $f$ is a monic factor of degree $d$ with $0<d<\ell$, its constant term is $\pm\zeta^s\alpha^d$
for some $s$, and its $\ell$-th power $\pm a^d$ is the $\ell$-th power of a rational number; as $\ell$ is odd, $a^d$ is
then an $\ell$-th power in $\Q$, and with $ud+v\ell=1$ so is $a=(a^d)^u(a^v)^\ell$; as a positive integer that is an
$\ell$-th power in $\Q$ is the $\ell$-th power of an integer, this is a contradiction. So
$[\Q(\alpha):\Q]=\ell$, and as $[\Q(\zeta):\Q]=\ell-1$ is prime to $\ell$, $[K:\Q]=\ell(\ell-1)$. An automorphism
$\sigma$ of $K$ has $\sigma(\zeta)=\zeta^{u_\sigma}$ and $\sigma(\alpha)=\zeta^{b_\sigma}\alpha$, and $\sigma\mapsto(x\mapsto
u_\sigma x+b_\sigma)$ is an injective homomorphism into the affine group of $\F_\ell$, which has order $\ell(\ell-1)$; so it is
an isomorphism. The translations form a normal subgroup with abelian quotient, and they are commutators (for $u\ne1$, the commutator $\sigma\tau\sigma^{-1}\tau^{-1}$ of
$\sigma:x\mapsto ux$ and $\tau:x\mapsto x+b$ is the translation by $(u-1)b$), so they form the commutator subgroup. Hence the
largest abelian subextension of $K/\Q$ has degree $\ell-1$, and it is $\Q(\zeta)$. As $K\cap\Q(\zeta_W)$ is abelian and
contains $\Q(\zeta)$ ($\ell\mid W$), it equals $\Q(\zeta)$.

Let $\sigma_c$ be the automorphism $\zeta_W\mapsto\zeta_W^c$ of $\Q(\zeta_W)$; it is trivial on $\Q(\zeta)$, since
$c\equiv1\pmod\ell$. So there is an automorphism $\rho$ of the compositum $K\Q(\zeta_W)$ that is trivial on $K$ and equal
to $\sigma_c$ on $\Q(\zeta_W)$, and $\rho$ is central (its restrictions to the normal subfields $K$ and the abelian
$\Q(\zeta_W)$ are unchanged by conjugation). By Chebotarev's density theorem \cite[Chapter~VII, Theorem~(13.4)]{Neu} the
primes $p$ unramified in $K\Q(\zeta_W)$ with Frobenius $\rho$ have positive density. Such a $p$ satisfies $p\equiv c
\pmod W$ and splits completely in $K$; for a prime $\mathfrak P$ of $K$ above $p$ the residue field is $\F_p$, and the
reduction of the algebraic integer $\alpha$ is an $\ell$-th root of $a$ modulo $p$.

For such $p$ (and also when $a=s^\ell$), $p\nmid a$ as $c$ is a unit modulo $W$; $p\equiv c$ gives $v_\ell(p-1)=1$; and
$a^{(p-1)/\ell}\equiv1\pmod p$, so $\ell_a(p)\mid\frac{p-1}\ell$, which is prime to $\ell$. If $c\equiv3\pmod4$ and
$\chi_a(c)=1$, then $p\equiv3\pmod4$ and $\jac ap=\chi_a(c)=1$ (as $4a\mid W$), and Lemma~\ref{lem:oddorder}(b) applies.
\end{proof}

Chebotarev's theorem is used only here, with $\ell=3$ and $\ell=5$. The proof uses $W$ only through $\lcm(4a,\ell^2)\mid W$
($4a\mid W$ for $p\nmid a$, $p\equiv3\pmod4$ and $\jac ap=\chi_a(c)$; $\ell^2\mid W$ for $\ell\mid W$ and
$v_\ell(p-1)=1$); the moduli $W$ of
Sections~\ref{sec:odd} and~\ref{sec:even} are multiples of $4a\ell^2$.

The proofs of Theorems~\ref{thm:oddsqf} and~\ref{thm:evenproof} use Lemma~\ref{lem:aux} only through a weaker form, in
which the class of $p$ is known only up to a generator of the group generated by $c$: \emph{let $a\ge2$, let $\ell$ be
an odd prime, $W$ a positive multiple of $\ell$, $c$ a unit modulo $W$ with $c\equiv1\pmod\ell$, and $f$ the order of
$c$ modulo $W$; then there are infinitely many primes $p$ such that $p\equiv c^j\pmod W$ for some $j$ prime to $f$ and
$a$ is an $\ell$-th power modulo $p$.} The first two paragraphs of the proof above use only $\ell\mid W$ and
$c\equiv1\pmod\ell$, and give this with $j=1$. It suffices for the uses: in each, $3\mid W$, $4a\ell^2\mid W$ and
$c\equiv3\pmod4$, so $f$ is even and $j$ is odd; then $c^j\equiv c\pmod4$, $\chi_a(c^j)=\chi_a(c)^j=\chi_a(c)$, and, for
every prime power $t\mid W$, $c^j\equiv1\pmod t$ if and only if $c\equiv1\pmod t$, as the order of $c$ modulo $t$
divides $f$ and so is prime to $j$. So $p\equiv c\pmod{12}$, $\chi_a(p)=\chi_a(c)$, and $p\equiv1$ modulo a prime power
$t\mid W$ exactly when $c\equiv1\pmod t$; with $t=\ell$ and $t=\ell^2$ this gives, when $c\not\equiv1\pmod{\ell^2}$, the
conclusions of Lemma~\ref{lem:aux} other than $p\equiv c\pmod W$, and these properties, with $p\nmid a$ and $p$ large, are all that Steps~1 of those proofs
use of $p$. The formal proofs use this form (Section~\ref{ss:notproved}~(4) and Remark~\ref{rem:lean4}).

For most bases the auxiliary primes can be found without Chebotarev's theorem, among the prime factors of $b^k-1$ and
$b^k+1$ for a root $b$ of $a$, by the argument of Lemma~\ref{lem:Z} (after Bang \cite{Bang} and Zsigmondy \cite{Zs}).
For $n\ge1$ let $\Phi_n$ be the $n$-th cyclotomic polynomial; for a prime $k$, $\Phi_k(X)=1+X+\dots+X^{k-1}$, and for an
odd prime $k$, $\Phi_{2k}(X)=\Phi_k(-X)$.

\begin{lemma}\label{lem:Zplus}
Let $b\ge2$ be an integer and $k\ge5$ a prime.
\begin{enumerate}[label=(\alph*)]
\item If $k\nmid b-1$, every prime $p\mid\Phi_k(b)=(b^k-1)/(b-1)$ has $\ell_b(p)=k$ and $p\equiv1\pmod k$; so
$p\ge2k+1\ge11$ and $p\nmid6b$.
\item If $k\nmid b+1$, every prime $p\mid\Phi_{2k}(b)=\Phi_k(-b)=(b^k+1)/(b+1)$ has $\ell_b(p)=2k$ and
$p\equiv1\pmod{2k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $p\mid b^k-1$, $p\nmid b$ and $\ell_b(p)\in\{1,k\}$. If $\ell_b(p)=1$, then $b\equiv1\pmod p$ and
$\Phi_k(b)\equiv k\pmod p$, so $p=k\mid b-1$, which is excluded. So $\ell_b(p)=k\mid p-1$; as $k+1$ is even and $p$ is
prime, $p\ge2k+1$.
(b) $\Phi_k(-b)=\sum_{i<k}(-b)^i$ is odd (for $b$ even its terms after the first are even; for $b$ odd it is a sum of
$k$ odd terms, and $k$ is odd), so $p$ is odd. As $p\mid(-b)^k-1$, $b^k\equiv-1\not\equiv1\pmod p$, so $\ell_b(p)\mid2k$
and $\ell_b(p)\nmid k$, that is, $\ell_b(p)\in\{2,2k\}$. If $\ell_b(p)=2$, then $b\equiv-1\pmod p$ and
$\Phi_k(-b)\equiv\Phi_k(1)=k\pmod p$, so $p=k\mid b+1$, which is excluded. So $\ell_b(p)=2k\mid p-1$.
\end{proof}

\begin{lemma}\label{lem:C}
Let $k\ge5$ be a prime and $b$ an integer. Then $\Phi_k(b)\equiv1$, $k$, $3$, $1\pmod4$ for $b\equiv0$, $1$, $2$,
$3\pmod4$, and $\Phi_k(b)\equiv1$, $k$, $1\pmod3$ for $b\equiv0$, $1$, $2\pmod3$. If $b\equiv0$, $3$, $8$ or
$11\pmod{12}$, then $\Phi_d(b)\equiv1\pmod{12}$ for every odd $d\ge3$.
\end{lemma}

\begin{proof}
$\Phi_k(b)=1+b+\dots+b^{k-1}$: for $b\equiv0$ it is $\equiv1$; for $b\equiv1$ it is $\equiv k$; for $b\equiv-1$ it is an
alternating sum of $k$ terms, $\equiv1$; and for $b\equiv2\pmod4$ it is $\equiv1+2+0=3\pmod4$. For the last sentence,
$\Phi_d(b)$ modulo $4$ and modulo $3$ depends only on $b$ modulo $4$, respectively $3$, and $b\equiv0$ or $-1$ modulo
each; $\Phi_d(0)=1$ for $d\ge2$, and $\Phi_d(-1)=\Phi_{2d}(1)=1$ for odd $d\ge3$, as $2d$ is not a prime power.
\end{proof}

Let $\chi_{12}$ be the real character modulo $12$ with kernel $\{1,11\}$, so that $\chi_{12}(n)=-1$ if and only if
$n\equiv5$ or $7\pmod{12}$. By Lemma~\ref{lem:C}, $\chi_{12}(\Phi_k(b))=-1$ exactly when one and only one of
$\Phi_k(b)\equiv3\pmod4$ and $\Phi_k(b)\equiv2\pmod3$ holds. Call an integer $b$ \emph{good} if $b\not\equiv0,3,8,11
\pmod{12}$; so $-b$ is good if and only if $b\not\equiv0,1,4,9\pmod{12}$. For good $b$, the primes $k\ge5$ in the
following classes have $\chi_{12}(\Phi_k(b))=-1$:
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$b\bmod4$ & $b\bmod3$ & $k$ & $\Phi_k(b)\bmod12$\\
\midrule
$2$ & $0$, $2$ & any & $7$\\
$2$ & $1$ & $k\equiv1\pmod3$ & $7$\\
$1$ & $0$, $2$ & $k\equiv3\pmod4$ & $7$\\
$1$ & $1$ & $k\equiv5$ or $7\pmod{12}$ & $k$\\
$0$, $3$ & $1$ & $k\equiv2\pmod3$ & $5$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:auxelem}
Let $a=b^e$ with $b\ge2$, $e\ge1$ and $b\not\equiv0\pmod{12}$, and let $F$ be a finite set of primes. There are primes
$k\ge5$ and $p$, both larger than every element of $F$, with $p\equiv5$ or $7\pmod{12}$, $p\equiv1\pmod k$, $p\nmid6a$
and $\ell_a(p)\in\{k,2k\}$. If $b$ is good, or if $e$ is even and $-b$ is good, then $\ell_a(p)=k$.
\end{lemma}

\begin{proof}
As $\{0,3,8,11\}\cap\{0,1,4,9\}=\{0\}$, $b$ or $-b$ is good; put $s:=1$ if $b$ is good and $s:=2$ otherwise. By
Dirichlet's theorem take a prime $k>\max(F\cup\{b+1,e\})$ in the class of the table for $b$ if $s=1$, and for $-b$ if $s=2$. Then
$k\nmid b-1$, $k\nmid b+1$ and $k\nmid e$. The integer $V:=\Phi_{sk}(b)$, which is $\Phi_k(b)$ or $\Phi_k(-b)$, has
$\chi_{12}(V)=-1$ by the table, so some prime $p\mid V$ has $\chi_{12}(p)=-1$. By Lemma~\ref{lem:Zplus}, $\ell_b(p)=sk$
and $p\equiv1\pmod k$, so $p>k$; and $p\nmid6b$, as $p\mid b^{sk}-1$ and $\chi_{12}(p)=-1$; hence $p\nmid6a$. Finally $\ell_a(p)=\ell_{b^e}(p)=sk/\gcd(sk,e)$, which
is $k$ if $s=1$ (as $k\nmid e$), $2k$ if $s=2$ and $e$ is odd, and $k$ if $s=2$ and $e$ is even; and $s=1$ if $b$ is
good.
\end{proof}

\begin{remark}[Auxiliary primes without Chebotarev's theorem]\label{rem:elem}
Call $a$ \emph{(R1)-good} if $a=b^e$ ($b\ge2$, $e\ge1$) with $b$ good, or with $e$ even and $-b$ good; equivalently, $a$
has a good root, since for $b\equiv3$, $8$ or $11\pmod{12}$ the square $b^2$ is good. Lemma~\ref{lem:auxelem} can replace
Lemma~\ref{lem:aux} in Step~1 of the proofs of Theorems~\ref{thm:oddsqf} and~\ref{thm:oddgen} when $a$ has a root
$b\not\equiv0\pmod{12}$, and in Step~1 of the proof of Theorem~\ref{thm:evenproof} when $\sqf(a)\notin\{3,5,15\}$ and $a$
is (R1)-good.

\emph{Classes with $g$ odd.} Apply Lemma~\ref{lem:auxelem} to a root $b\not\equiv0\pmod{12}$ of $a$, with $F$ the set of
the primes $\le mg\ell$ and of the primes of $6mga$. The prime $p_0:=p$ has $\ell_a(p_0)\in\{k,2k\}$ with $k\nmid6mg$, so
$\gcd(\ell_a(p_0),mg)\mid2$ and $3\nmid\ell_a(p_0)$; and $p_0>mg\ell$, $p_0\nmid a$ and $p_0\equiv5$ or $7\pmod{12}$. Let
$D:=p_0$ if $p_0\equiv\alpha\pmod{12}$, and $D:=p_0p_0'$ otherwise, with $p_0'\equiv11\pmod{12}$ from Dirichlet's theorem
as in Step~1 ($5\cdot11\equiv7$ and $7\cdot11\equiv5\pmod{12}$). The rest of Step~1 is unchanged: $\ell^*$ is prime to
$g^*=gD$ ($k\nmid g$, $k\notin\{p_0,p_0'\}$, $p_0>\ell$), $h^*\mid\lcm(h,2)\mid r^*-1$, $\gcd(\ell_a(D),12)\mid2$, and
$\alpha^*\equiv\alpha D^{-1}\equiv1\pmod{12}$. What changes is that $v_2(p_0-1)=1$ (used there for $v_2(\ell_a(p_0))\le1$)
and $p_0\not\equiv1$ modulo every $\ell'\in S$ (used for $\gcd(\ell_a(p_0),mg)\mid2$) are replaced by
$\ell_a(p_0)\in\{k,2k\}$ with $k\nmid6mg$, and that $D=p_0$ may now also occur for $\alpha\equiv5\pmod{12}$. In the example
after the proof of Theorem~\ref{thm:oddsqf} ($a=2$, $15\bmod36$, $\alpha\equiv5\pmod{12}$, $mg\ell=216$), $b=2$ and $k=13$
give $V=2^{13}-1=8191$, a prime $\equiv7\pmod{12}$ with $\ell_2(8191)=13$, and $D=8191p_0'$ (Step~1 needs only $k\nmid6mg$
and $p_0>mg\ell$, not $k>\max F$: here $13\nmid648$ and $8191>216$).

\emph{Classes with $g$ even.} Let $\sqf(a)\notin\{3,5,15\}$, and let $a=b^e$ be (R1)-good as in the definition. Apply
Lemma~\ref{lem:auxelem} with $F$ the set of the primes $\le mG\ell$ and of the primes of $30amG\prod_{\ell'\in S}\ell'$.
Then $p_0:=p$ has $\ell_a(p_0)=k$, which is odd and prime to $30$ and to $S$, so $\chi_a(p_0)=1$
(Lemma~\ref{lem:oddorder}(a)); and $p_0\nmid amG$ and $p_0>mG\ell$. As $p_0\equiv5$ or $7\pmod{12}$, multiplying $\alpha$
by $p_0^{-1}$ changes exactly one of $\alpha\bmod3$ and $\alpha\bmod4$, so it changes whether (R1) holds; (R2) is void.
So one such prime replaces the primes of type T7, and the data change as in Step~1 ($G\mapsto Gp_0$, $\ell\mapsto\ell k$,
$q\mapsto qk$; (G1)--(G3) hold, as $\lcm(\ell,k)$ is odd, $k\nmid G$, $p_0\nmid\ell$ and $p_0\ne k$). In Step~1,
$p_0\equiv3\pmod4$ is used only to obtain that $\ell_a(p_0)$ is odd from $\chi_a(p_0)=1$ (Lemma~\ref{lem:oddorder}(b));
here $\ell_a(p_0)=k$ directly, so $p_0\equiv5\pmod{12}$ is allowed. For $\sqf(a)=3$ no auxiliary prime is needed.

\emph{The bases reached.} An (R1)-good base has a root $\not\equiv0\pmod{12}$, and no element of $\cB$ has
$\sqf(a)\in\{3,5,15\}$; so for the (R1)-good elements of $\cB$ both Steps~1 are elementary. Of the $99{,}999$ bases
$2\le a\le10^5$ (Section~\ref{sec:checks}, item~(10)): for classes with $g$ odd, $91{,}699$ have a root
$\not\equiv0\pmod{12}$ (among them every $a$ with $12\nmid a$), and the other $8{,}300$ begin with $12$, $24$, $48$ and
$60$; for classes with $g$ even, the $182$ bases with $\sqf(a)=3$ need no auxiliary prime and $66{,}638$ others are
(R1)-good with $\sqf(a)\notin\{5,15\}$, while the $222$ bases with $\sqf(a)\in\{5,15\}$ and the $32{,}957$ bases with
$\sqf(a)\notin\{3,5,15\}$ that are not (R1)-good (the first are $11$, $23$, $24$, $35$, $39$ and $44$) are not reached; $66{,}729$ bases are reached for both
parities of $g$; and of the $4{,}115$ elements of $\cB$ up to $10^5$, $3{,}477$ are (R1)-good (the first of the other
$638$ are $68$, $144$ and $164$). These are lower bounds for the bases on which Chebotarev's theorem is not needed: for a
perfect cube, Lemma~\ref{lem:aux} with $\ell=3$ needs only Dirichlet's theorem (its first sentence), which adds $1728$ and $13824$ for $g$
odd, and six of the bases that are not (R1)-good, for $g$ even. The second sentence of Lemma~\ref{lem:C} shows where the
construction stops. For classes with $g$ even and $\sqf(a)\notin\{3,5,15\}$ it needs primes $p\equiv5$ or $7\pmod{12}$
with $\ell_a(p)$ odd. If $a$ is not (R1)-good, as for $a=11$, every root $b$ of $a$ is $\equiv0$, $3$, $8$ or
$11\pmod{12}$. Then every $\Phi_d(b)$ with $d\ge3$ odd is $\equiv1\pmod{12}$; its prime factors $p\nmid d$ have
$\ell_b(p)=d$, as $X^d-1$ has no repeated root modulo a prime $p\nmid d$. If moreover $a=b^e$ with $e$ even, then
$b\equiv0\pmod{12}$, as neither $b$ nor $-b$ is good, and every $\Phi_n(b)$ with $n\ge2$ is $\equiv1\pmod{12}$. So is
every product of such values. For classes with $g$ odd it needs only $\ell_a(p)\in\{k,2k\}$, and it uses
$\Phi_{2k}(b)=\Phi_k(-b)$ as well (for $a=11$, for instance, $\Phi_{10}(11)=13421$ is a prime $\equiv5\pmod{12}$). So it
stops only when every root of $a$ is $\equiv0\pmod{12}$, as for $a=12$; then $\Phi_n(b)\equiv\Phi_n(0)=1\pmod{12}$ for
every $n\ge2$. This is a limit of the method, not of the theorems.

Lemma~\ref{lem:Zplus}, the first sentence of Lemma~\ref{lem:C} and Lemma~\ref{lem:auxelem} are formal theorems, and
earlier formal proofs of Theorems~\ref{thm:odd} and~\ref{thm:even}, for the bases that this remark reaches, use its
construction. The formal proofs for every base take the auxiliary primes from the weaker form of Lemma~\ref{lem:aux}
instead, so the bases that the formal results cover no longer depend on this remark (Section~\ref{ss:notproved}~(4),
Remark~\ref{rem:lean4}).
\end{remark}

\section{Classes with \texorpdfstring{$g$}{g} odd}\label{sec:odd}

\begin{theorem}\label{thm:oddsqf}
Let $a\ge2$ and let $r\bmod m$ be a class with $g$ odd and squarefree and $h\mid r-1$. Then for every $\eps>0$ and every
$x\ge x_0(\eps,a,r,m)$ there are more than $x^{1/108-\eps}$ base-$a$ pseudoprimes $n\le x$ with $n\equiv r\pmod m$, all
odd and squarefree. The proof uses Theorem~\ref{thm:B}, Lemma~\ref{lem:18plus} and Lemma~\ref{lem:aux}, and no other
result of Section~\ref{sec:inputs}.
\end{theorem}

For squarefree $g$, (ii) holds automatically, so Theorem~\ref{thm:oddsqf} covers every class with $g$ odd and squarefree
that satisfies (i)--(iii).

\begin{proof}
\emph{Step~0 (the data).} If $m$ is odd, replace $r\bmod m$ by the class $r'\bmod2m$ with $r'\equiv r\pmod m$ and $r'$
odd; it has the same $g$, and its $h'=\gcd(\ell_a(g_a),2m)$ divides $\lcm(h,2)$, which divides $r'-1$. So we may assume
that $m$ is even; then $m/g$ is even and $r$ is odd. Put $\ell:=\ell_a(g_a)$; by Lemma~\ref{lem:unit}, $\gcd(g,\ell)=1$.
Let $q:=\lcm(m/g,\ell)$ and let $\alpha\bmod q$ be the class with
\[
\alpha\equiv r/g\pmod{m/g},\qquad\alpha\equiv g^{-1}\pmod\ell ;
\]
the two conditions agree modulo $\gcd(m/g,\ell)$, which divides $h$, because $r\equiv1\pmod h$; and $\alpha$ is a unit by
Lemma~\ref{lem:unit}.

\emph{Step~1 (an auxiliary prime).} Let $d:=\gcd(q,12)$, which is even. The class $\alpha\bmod q$ contains an integer
$\equiv t\pmod{12}$ if and only if $t\equiv\alpha\pmod d$; so it contains integers $\equiv1$ or $11\pmod{12}$ unless
$d=12$ and $\alpha\equiv5$ or $7\pmod{12}$. In that case let $S$ be the set of primes $\ge5$ dividing $mg$, and take by
Lemma~\ref{lem:aux} (with $\ell=3$, $W:=\lcm(36a,\prod_{\ell'\in S}\ell')$, and $c$ a unit modulo $W$ with $c\equiv7\pmod{36}$ and
$c\equiv2$ modulo every $\ell'\in S$) a prime $p_0\equiv c\pmod W$ with $p_0>mg\ell$ and $3\nmid\ell_a(p_0)$. Then $p_0\nmid a$,
$p_0\equiv7\pmod{12}$, $v_2(p_0-1)=1$ and $p_0\not\equiv1$ modulo every $\ell'\in S$, so $\gcd(\ell_a(p_0),mg)\mid2$. If
$\alpha\equiv5\pmod{12}$, take also, by Dirichlet's theorem, a prime $p_0'\equiv11\pmod{12}$ with $p_0'>p_0$, $p_0'\nmid a$,
and $p_0'\not\equiv1$ modulo $p_0$ and modulo every $\ell'\in S$; then $\gcd(\ell_a(p_0'),mgp_0)\mid2$. Let $D:=p_0$ if
$\alpha\equiv7$ and $D:=p_0p_0'$ if $\alpha\equiv5\pmod{12}$, so that $D\equiv\alpha\pmod{12}$, and replace $r\bmod m$ by the
class $r^*\bmod mD$ with $r^*\equiv r\pmod m$ and $D\mid r^*$. Its pseudoprimes lie in $r\bmod m$. For it,
$g^*=gD$ is odd and squarefree, $m^*/g^*=m/g$, and $\ell^*:=\ell_a(g^*_a)=\lcm(\ell,\ell_a(D))$ is prime to $g^*$
(the primes of $D$ exceed $\ell$ and $\ell_a(D)$ is prime to $g$ and to $D$). Its $h^*=\gcd(\ell^*,mD)=\gcd(\ell^*,m)$
divides $\lcm(h,\gcd(\ell_a(D),m))$, hence $\lcm(h,2)$, hence $r^*-1$, as $r^*$ is odd. Its class $\alpha^*$ is
$\equiv(r/g)D^{-1}\pmod{m/g}$ and $\equiv g^{-1}D^{-1}\pmod\ell$, that is, $\equiv\alpha D^{-1}$ modulo $q$; and
$\gcd(\ell_a(D),12)\mid2$, so $\gcd(q^*,12)=12$ and $\alpha^*\equiv\alpha D^{-1}\equiv1\pmod{12}$. So we may assume that
$\alpha\bmod q$ contains integers $\equiv1$ or $11\pmod{12}$. (When $a$ has a root $\not\equiv0\pmod{12}$,
Lemma~\ref{lem:auxelem} can replace Lemma~\ref{lem:aux} here; Remark~\ref{rem:elem}.)

\emph{Step~2 (the multiplier).} Lemma~\ref{lem:18plus}, applied to $\alpha\bmod q$ and $G:=g$, gives $P$: odd, squarefree,
with all prime factors $\equiv3\pmod4$ and prime to $g$, such that $\lambda(P)/2$ is odd and prime to $q$ and to $gP$,
$P\equiv\alpha\pmod q$, and $gP$ is a square modulo $\lambda(P)/2$.

\emph{Step~3 (the seeds).} As $\lambda(P)/2$ is prime to $q$, there is $a''$ with $a''\equiv\alpha P^{-1}\equiv1\pmod q$ and
$a''\equiv(gP)^{-1}\pmod{\lambda(P)/2}$, and $a''$ is a square modulo $q':=\lcm(q,\lambda(P)/2)$. Let $q_0:=\lcm(q',4)$, and
let $a_0\bmod q_0$ be $\equiv-1$ modulo the odd part of $q$ and modulo $2^{\max(2,v_2(q))}$, and, modulo each prime power
$\ell'^f\parallel\lambda(P)/2$, a square root of $a''$ that is $\not\equiv1\pmod{\ell'}$ (of two roots $\pm s$, at most one is
$\equiv1$). Then $a_0^2\equiv a''\pmod{q'}$, $a_0\equiv3\pmod4$ and $(a_0-1,q_0)=2$. Let $\ell_0:=\ord_{q_0}(a_0)$.
Theorem~\ref{thm:B} with $m_0:=gP$, which is positive, odd and squarefree, and with $a_0\bmod q_0$ and $\ell_0$, applied at
$x/(gP)$, gives more than $(x/gP)^{1/108-\eps}$ squarefree $\Pi\le x/(gP)$, prime to $2gP$, with $\omega(\Pi)\equiv2
\pmod{\ell_0}$, such that every prime $p\mid\Pi$ has $p\equiv a_0\pmod{q_0}$ and $p-1\mid gP\Pi-1$. Discard $\Pi=1$. Then
$\Pi\equiv a_0^{\omega(\Pi)}\equiv a_0^2\equiv a''\pmod{q'}$.

\emph{Step~4 (the pseudoprimes).} Put $n:=gP\Pi\le x$; it is odd, squarefree and composite. As $P\Pi\equiv\alpha\pmod q$,
$n\equiv g\cdot r/g=r\pmod m$ and $n\equiv gg^{-1}=1\pmod\ell$; and $n\equiv gP(gP)^{-1}=1\pmod{\lambda(P)/2}$. We check
Lemma~\ref{lem:local} at every prime $p\mid n$ with $p\nmid a$ (the primes of $n$ that divide $a$ occur once, and
$1\le v_p(a)$). For $p\mid g$, $\ell_a(p)\mid\ell\mid n-1$. For $p\mid P$, $\frac{p-1}2$ is odd and divides
$\lambda(P)/2$, hence $n-1$, which is even; so $\ell_a(p)\mid p-1\mid n-1$. For $p\mid\Pi$, $\ell_a(p)\mid p-1\mid n-1$. So
$n$ is a base-$a$ pseudoprime. Distinct $\Pi$ give distinct $n$, and $(x/gP)^{1/108-\eps}-1>x^{1/108-2\eps}$ for large $x$.
\end{proof}

In the Carmichael case the auxiliary primes would have to satisfy $p_0-1\mid n-1$, and as $3\mid n$ is possible this
excludes $p_0\equiv1\pmod3$; the products of the admissible primes then stay in $\{\pm1\}\pmod{12}$, which is the source of
Larsen's third condition ($36\mid m$, $r\equiv3\pmod{12}$, $r/g\equiv5$ or $7\pmod{12}$) and of the reductions of
\cite[Lemmas~16 and~17]{L} and \cite[Lemma~9.7]{Mel}. A pseudoprime needs only $3\nmid\ell_a(p_0)$, which a prime
$p_0\equiv7\pmod{12}$ can have although $3\mid p_0-1$. For instance, for $a=2$ the class $15\bmod36$ satisfies (i)
($g=3$, $\ell_2(3)=2$, $h=2$) and is Carmichael incompatible, and its class $\alpha$ is $\equiv5\pmod{12}$. Here $S$ is
empty and $W=72$, and the primes $p_0=223\equiv7\pmod{72}$ and $p_0'=227\equiv11\pmod{12}$, with $\ell_2(223)=37$ and
$\ell_2(227)=226$, meet every condition of Step~1: $223>mg\ell=216$, $3\nmid37$, $227\not\equiv1\pmod{223}$ and
$\gcd(226,mg\cdot223)=2$. For $g^*=3\cdot223\cdot227=151863$ the new class is $\equiv1\pmod{12}$, and
$h^*=\gcd(8362,36)=2$. As a Korselt prime, $223$ could not be used, since $3\mid n$ and $223-1\mid n-1$ are
incompatible.

\begin{theorem}\label{thm:oddgen}
Let $a\ge2$ and let $r\bmod m$ be a class with $g$ odd that satisfies \textup{(i)} and \textup{(ii)}. Then the conclusion
of Theorem~\ref{thm:oddsqf} holds, with all the pseudoprimes odd. The proof uses Proposition~\ref{prop:seedsstar} for an
odd modulus and Lemma~\ref{lem:18star} with $\chi=1$.
\end{theorem}

\begin{proof}
We follow the proof of Theorem~\ref{thm:oddsqf}. In Step~0, $g$ need not be squarefree; $\gcd(g,\ell)=1$ still follows
from (i) (Lemma~\ref{lem:unit}). Step~1 is unchanged, with ``$g^*$ odd'' for ``$g^*$ odd and squarefree''. In Step~2, let
$\tilde q:=\lcm(q,4)$ and let $\tilde\alpha\bmod\tilde q$ be the class of an integer $t\equiv\pm1\pmod{12}$ in $\alpha\bmod
q$. Then $\tilde\alpha\equiv\pm1$ modulo $4$ and (if $3\mid\tilde q$) modulo $3$ with the same sign, which is (R1) for $a=1$,
so Lemma~\ref{lem:residuesstar} with $a=1$ gives (R$^\star$) with $\chi=1$, and Lemma~\ref{lem:18star}, with $G:=g$, gives
$P$ with $P\equiv\tilde\alpha\pmod{\tilde q}$, hence $P\equiv\alpha\pmod q$, and the other properties of Step~2. In
Step~3, Proposition~\ref{prop:seedsstar} with the odd $m:=gP$ ($e_m=1$) and every $\ell_0$ replaces Theorem~\ref{thm:B}, and
gives $p-1\mid gP\Pi-1$. In Step~4, for $p^f\parallel g$ with $p\nmid a$, $\ell_a(p^f)\mid\ell_a(g_a)\mid n-1$; for $p\mid
g$ with $p\mid a$, $v_p(n)=v_p(g)\le v_p(a)$ by (ii), as $P$ and $\Pi$ are prime to $g$ and the auxiliary primes do not
divide $a$; the primes of $P$ and $\Pi$ that divide $a$ occur once. The rest is unchanged.
\end{proof}

For $a=2$, a class with $g$ odd and not squarefree can satisfy (i) only if every prime whose square divides $g$ is a
Wieferich prime ($1093$ or $3511$, for example): if $p^2\mid g$ and $p$ is not a Wieferich prime, then
$p\mid\ell_2(p^2)\mid\ell_2(g_2)$, so $p\mid h$ and (i) fails. So for base~$2$ the classes that
Theorem~\ref{thm:oddgen} covers and Theorem~\ref{thm:oddsqf} does not all have $g$ divisible by the square of a Wieferich
prime.

\section{Classes with \texorpdfstring{$g$}{g} even}\label{sec:even}

\begin{theorem}\label{thm:evenproof}
Theorem~\ref{thm:even} holds.
\end{theorem}

\begin{proof}
\emph{Step~0 (the data).} Let $u$ and $\beta$ be as in \iiis, $G:=gu$, $\ell:=\ell_a(G_a)$ (odd and prime to $G$),
$q:=\lcm(m/g,\ell,4a)$, and let $\alpha$ be the class of $\beta$ modulo $q$: a unit with $\alpha\equiv(r/g)u^{-1}\pmod{m/g}$,
$\alpha\equiv G^{-1}\pmod\ell$ and $\chi_a(\alpha)=1$. For an integer $N$ in $\alpha$, $GN=g\cdot uN\equiv r\pmod m$ and
$GN\equiv1\pmod\ell$.

\emph{Step~1 (auxiliary primes).} We make (R1) and (R2) of Lemma~\ref{lem:residuesstar} hold for $\alpha\bmod q$ by
multiplying $G$ by at most two primes $p_0$, each with $p_0\nmid amG$, $p_0>mG\ell$, $\ell_a(p_0)$ odd and prime to $30$
and to the set $S$ of primes $\ge7$ dividing $qG$ (computed from the current data), and $\chi_a(p_0)=1$. Such a prime changes the data to $G\mapsto Gp_0$,
$\ell\mapsto\ell\,\ell_a(p_0)$, $q\mapsto q\,\ell_a(p_0)$, and $\alpha\mapsto$ the class $\equiv\alpha p_0^{-1}\pmod q$ and
$\equiv(Gp_0)^{-1}\pmod{\ell_a(p_0)}$. Then (G1)--(G3) hold with $Gp_0$ in place of $G$: $p_0\nmid a$, and $\ell_a((Gp_0)_a)=\ell\,\ell_a(p_0)$ is odd and
prime to $Gp_0$, because $\ell_a(p_0)$ is prime to $30$ and to $S$, which contains the primes $\ge7$ of $\ell$ and $G$,
and $p_0$ exceeds $\ell$ and $\ell_a(p_0)$. Also $\chi_a$ of the new class is
$\chi_a(\alpha)\chi_a(p_0)=1$, $\gcd(q,60)$ does not change, and for $N$ in the new class, $Gp_0N\equiv r\pmod m$ and
$Gp_0N\equiv1\pmod{\ell\,\ell_a(p_0)}$. Modulo $3$, $4$ and $5$ the class is multiplied by $p_0^{-1}$. We use two kinds of
primes, given by Lemma~\ref{lem:aux} (with $W:=\lcm(900a,\prod_{\ell'\in S}\ell')$, $c\not\equiv0,1$ modulo every $\ell'\in S$,
and the conditions below; the class $c$ exists by the Chinese remainder theorem, its components at the primes of $4a$
being chosen so that $\chi_a(c)=1$ where this is possible):
\begin{itemize}[leftmargin=*]
\item \emph{T7}: $p_0\equiv7\pmod{12}$, $p_0\not\equiv1\pmod9$, $p_0\not\equiv0,1\pmod5$, $\chi_a(p_0)=1$, by
Lemma~\ref{lem:aux} with $\ell=3$. A class $c$ with these properties and $\chi_a(c)=1$ exists unless $\sqf(a)=3$: at $2$ the
component of $\chi_a$ is $\chi_{-4}$ (value $-1$) or $1$, or $\chi_{\pm8}$, which takes both values on $c\equiv3,7\pmod8$; at
$3$ it is trivial or $\jac\cdot3$, which is $1$ at $c\equiv1\pmod3$; at a prime $\ell'\ge5$ of $a$ the residues
$\not\equiv0,1\pmod{\ell'}$ include residues and non-residues; so $\chi_a(c)=-1$ is forced only if $\chi_a=\chi_{-4}\jac\cdot3$,
that is, $\sqf(a)=3$. A T7 prime flips the residue modulo $4$ and not modulo $3$; if $\sqf(a)=5$ it has $p_0\equiv4\pmod5$
(as $\chi_a=\jac\cdot5$), and if $\sqf(a)=15$ it has $\jac{p_0}5=-1$.
\item \emph{T11}: only for $\sqf(a)\in\{5,15\}$; $p_0\equiv11\pmod{12}$, $p_0\equiv1\pmod5$, $p_0\not\equiv1\pmod{25}$, by
Lemma~\ref{lem:aux} with $\ell=5$. Here $\chi_a(c)=\jac c5=1$, respectively $\chi_{-4}(c)\jac c3\jac c5=(-1)(-1)\cdot1=1$,
automatically. A T11 prime flips the residues modulo $4$ and modulo $3$, and not modulo $5$.
\end{itemize}
In both cases $p_0\equiv3\pmod4$ and $\chi_a(p_0)=1$, so $\ell_a(p_0)$ is odd (Lemma~\ref{lem:oddorder}(b)); it is prime
to $3$ and $5$ by Lemma~\ref{lem:aux} or by $p_0\not\equiv1\pmod3$, respectively $\pmod5$; and it is prime to $S$. The cases:
\begin{itemize}[leftmargin=*]
\item $\sqf(a)=3$: then $3\mid q$, $\chi_a=\chi_{-4}\jac\cdot3$, and $\chi_a(\alpha)=1$ says $\alpha\equiv\pm1\pmod{12}$,
which is (R1); (R2) is void. Nothing is needed.
\item $\sqf(a)\notin\{3,5,15\}$: (R2) is void. If $3\mid q$ and (R1) fails, one T7 prime flips $\alpha\bmod4$ and not
$\alpha\bmod3$, and (R1) holds.
\item $\sqf(a)=5$: if $3\mid q$ and (R1) fails, a T7 prime flips $\alpha$ modulo $4$ and modulo $5$, which gives (R1) and
does not change whether (R2) holds. Then, if (R2) fails, a T11 prime flips $\alpha$ modulo $4$ and $3$, not modulo $5$; this
gives (R2) and keeps (R1).
\item $\sqf(a)=15$: here $3\mid a\mid q$ and $\chi_a(\alpha)=\chi_{12}(\alpha)\jac\alpha5=1$, with
$\chi_{12}:=\chi_{-4}\jac\cdot3$; and (R1) says $\chi_{12}(\alpha)=1$. If (R1) fails, then $\jac\alpha5=-1$; a T7 prime has
$\chi_{12}(p_0)=-1$ and $\jac{p_0}5=-1$, so afterwards $\chi_{12}(\alpha)=\jac\alpha5=1$ and (R1) holds. Then, if (R2) fails,
a T11 prime ($\chi_{12}(p_0)=1$) gives (R2) and keeps (R1).
\end{itemize}
We keep the names $G$, $\ell$, $q$, $\alpha$ for the data after Step~1. (When $\sqf(a)\notin\{3,5,15\}$ and $a$ is
(R1)-good, one prime from Lemma~\ref{lem:auxelem} can replace the prime of type T7; Remark~\ref{rem:elem}.)

\emph{Step~2 (the multiplier).} By Lemma~\ref{lem:residuesstar}, (R$^\star$) holds for $\alpha\bmod q$ with $\chi=\chi_a$
($4a\mid q$). Lemma~\ref{lem:18star}, with this $G$, gives $P$: odd, squarefree, prime to $qG$, with all prime factors
$r\equiv3\pmod4$ and $\chi_a(r)=1$, such that $\lambda(P)/2$ is odd and prime to $qGP$, $P\equiv\alpha\pmod q$, and $GP$ is a
square modulo $\lambda(P)/2$.

\emph{Step~3 (the seeds).} Let $a''\equiv\alpha P^{-1}\equiv1\pmod q$ and $a''\equiv(GP)^{-1}\pmod{\lambda(P)/2}$, a square
modulo $q_0:=\lcm(q,\lambda(P)/2)$. Let $a_0\equiv-1\pmod q$ and, modulo each $\ell'^f\parallel\lambda(P)/2$, a square root of
$a''$ that is $\not\equiv1\pmod{\ell'}$. Then $a_0^2\equiv a''\pmod{q_0}$, $a_0\equiv3\pmod4$, $(a_0-1,q_0)=2$ (as $4\mid q$),
and $\chi_a(a_0)=\chi_a(-1)=1$. Let $\ell_0:=\ord_{q_0}(a_0)$. Proposition~\ref{prop:seedsstar} with the even $m:=GP$, with
$a_0\bmod q_0$ and $\ell_0$, at $x/(GP)$, gives more than $(x/GP)^{1/108-\eps}$ squarefree $\Pi\le x/(GP)$, prime to
$2GPq_0$, with $\omega(\Pi)\equiv2\pmod{\ell_0}$, every prime $p\mid\Pi$ having $p\equiv a_0\pmod{q_0}$ and $\frac{p-1}2\mid
GP\Pi-1$. Discard $\Pi=1$; then $\Pi\equiv a_0^2\equiv a''\pmod{q_0}$.

\emph{Step~4 (the pseudoprimes).} Put $n:=GP\Pi\le x$. As $P\Pi\equiv\alpha\pmod q$, $n\equiv r\pmod m$ and $n\equiv1
\pmod\ell$ (Step~0, and Step~1 for the auxiliary primes); and $n\equiv GP(GP)^{-1}=1\pmod{\lambda(P)/2}$. The factors $G$,
$P$, $\Pi$ are pairwise coprime, and $P$, $\Pi$ are odd and squarefree. We check Lemma~\ref{lem:local}. For $p^f\parallel G$
with $p\nmid a$: $\ell_a(p^f)\mid\ell\mid n-1$. For $p\mid G$ with $p\mid a$: $v_p(n)=v_p(G)\le v_p(a)$ by (G1) (the
auxiliary primes do not divide $a$). For $r\mid P$: $r\nmid2a$ and $\ell_a(r)\mid\frac{r-1}2\mid\frac{\lambda(P)}2\mid n-1$.
For $p\mid\Pi$: $p\equiv-1\pmod{4a}$, as $4a\mid q$, so $p\nmid2a$, $\chi_a(p)=\chi_a(-1)=1$ and $\ell_a(p)\mid\frac{p-1}2
\mid n-1$ (Lemma~\ref{lem:oddorder}(b)). So $n$ is a base-$a$ pseudoprime, even and composite. Distinct $\Pi$ give distinct
$n$, and the count is as before.
\end{proof}

\section{One pseudoprime gives many, and the proofs of the main results}\label{sec:proofs}

\begin{proposition}\label{prop:onemany}
Let $a\ge2$ and let $n_1\equiv r\pmod m$ be a base-$a$ pseudoprime. For every $\eps>0$ and every $x\ge
x_0(\eps,a,m,n_1)$ there are more than $x^{1/108-\eps}$ base-$a$ pseudoprimes $n\le x$ with $n\equiv r\pmod m$ and $n_1\mid
n$. If $n_1$ is odd and squarefree, the proof uses Theorem~\ref{thm:B} with $\ell_0=2$, that is, \cite[Theorem~1.5]{Mel}
alone; otherwise it uses Proposition~\ref{prop:seedsstar}.
\end{proposition}

\begin{proof}
Put $q_0:=\lcm(4a,m,\ell_a((n_1)_a))$, $a_0:=-1$ and $\ell_0:=2$; then $(a_0-1,q_0)=2$. Proposition~\ref{prop:seedsstar} with
$n_1$ in place of its $m$ (for odd squarefree $n_1$, Theorem~\ref{thm:B} with $m_0:=n_1$), at $x/n_1$, gives more than
$(x/n_1)^{1/108-\eps}$ squarefree $\Pi$, prime to $2n_1q_0$, with $\omega(\Pi)$ even, every prime $p\mid\Pi$ having
$p\equiv-1\pmod{q_0}$ and $\frac{p-1}{e}\mid n_1\Pi-1$, where $e=\gcd(n_1,2)$. Discard $\Pi=1$. Then $\Pi\equiv1\pmod{q_0}$,
so $n:=n_1\Pi\equiv n_1\pmod{q_0}$; hence $n\equiv r\pmod m$ and $n-1\equiv n_1-1\pmod{q_0}$. For $p^f\parallel n_1$ with
$p\nmid a$, $\ell_a(p^f)$ divides $\ell_a((n_1)_a)$, which divides $n_1-1$ and $q_0$, so it divides $n-1$; for $p\mid n_1$
with $p\mid a$, $v_p(n)=v_p(n_1)\le v_p(a)$. For $p\mid\Pi$: $p\equiv-1\pmod{4a}$, so $p\nmid2a$, $\chi_a(p)=1$ and
$\ell_a(p)\mid\frac{p-1}2\mid n-1$. By Lemma~\ref{lem:local} $n$ is a base-$a$ pseudoprime; it is composite, and
distinct $\Pi$ give distinct $n$.
\end{proof}

\begin{proof}[Proofs of Theorems~\ref{thm:necessity}, \ref{thm:odd} and~\ref{thm:even} and Corollary~\ref{cor:char}]
Theorem~\ref{thm:necessity} is Lemmas~\ref{lem:N}, \ref{lem:Nprime} and~\ref{lem:N2}. Theorem~\ref{thm:odd} is
Theorem~\ref{thm:oddgen} (and Theorem~\ref{thm:oddsqf} for squarefree $g$), and Theorem~\ref{thm:even} is
Theorem~\ref{thm:evenproof}. In Corollary~\ref{cor:char}, (c)$\Rightarrow$(a) is clear; (a)$\Rightarrow$(b) is
\cite[Lemma~4.1]{PW} for $g$ odd and Lemma~\ref{lem:N} for $g$ even; and (b)$\Rightarrow$(c) is Theorem~\ref{thm:odd},
respectively Theorem~\ref{thm:even}. For $a=2$ and $g$ even, (i)--(iii) imply (i) and \iiis{} by Lemma~\ref{lem:N2}, and
(i) and \iiis{} imply (i)--(iii) by Lemma~\ref{lem:Nprime}. The class $0\bmod2$ satisfies (i)--(iii) for $a=2$ (it contains
$161038$), which gives the last statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stablemain}]
(a)$\Rightarrow$(b): if $n\equiv r\pmod m$ is a base-$a$ pseudoprime and $M$ is a multiple of $m$, then $n\bmod M$ is a
refinement of $r\bmod m$ that contains $n$, so it satisfies (i)--(iii) by Lemma~4.1 of \cite{PW} and its proof, which
gives the witness $k=n\ge1$ for (iii). (b)$\Rightarrow$(c): $M_0$ is a multiple of $m$. (c)$\Rightarrow$(d): by
Theorem~\ref{thm:stable}, (c) gives (i) and (ii) if $g$ is odd and \iiis{} if $g$ is even, and \iiis{} implies (i)
(Section~\ref{sec:iiis}); so (b) of Corollary~\ref{cor:char} holds, and with it (c) of Corollary~\ref{cor:char}.
(d)$\Rightarrow$(a) is clear.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(a) Let $a\in\cB$ and let $r\bmod m$ satisfy (i)--(iii). If $g$ is odd, Theorem~\ref{thm:odd} applies. If $g$ is even,
Theorem~\ref{thm:bases} gives \iiis, and Theorem~\ref{thm:even} applies. (b) Let $a\notin\cB$. By
Theorem~\ref{thm:bases} there is a class with $g$ even that satisfies (i)--(iii) and not \iiis; by Lemma~\ref{lem:N} it
contains no base-$a$ pseudoprime. The last sentence follows from (a) and (b).
\end{proof}

\begin{remark}[Formal verification]\label{rem:lean4}
The sixteen formal theorems of Section~\ref{ss:notproved}~(4) are: \tn{pw\_conjecture\_bases}
(Theorem~\ref{thm:main}, (a) and (b)); \tn{stable\_form} (Theorem~\ref{thm:stablemain}, the four items written out,
with $M_0=\lcm(m,2a^2(a-1))$ and $r'$ a natural number, which loses nothing); \tn{characterization} (items (a), (b) and
(c) of Corollary~\ref{cor:char}, with (b) as printed, so with (i) in the case $g$ even); \tn{odd\_classes\_count} and
\tn{even\_classes\_count} (Theorems~\ref{thm:odd} and~\ref{thm:even}, the latter with (i) among the hypotheses, as
stated); \tn{necessity} (Lemma~4.1 of \cite{PW}); \tn{stable\_conditions} and \tn{bases\_criterion}
(Theorems~\ref{thm:stable} and~\ref{thm:bases} again, proved from the theorems of Remarks~\ref{rem:lean2}
and~\ref{rem:lean3}); \tn{seeds\_every\_modulus}, \tn{residues\_with\_character} and
\tn{multipliers\_with\_character} (Proposition~\ref{prop:seedsstar} and Lemmas~\ref{lem:residuesstar}
and~\ref{lem:18star}; in Lemma~\ref{lem:residuesstar}, $\chi_a(u)$ is the Jacobi symbol $(a/u)$ of a positive
representative $u$); \tn{power\_residue\_primes} (the weaker form of Lemma~\ref{lem:aux});
\tn{kummer\_cyclotomic\_degree} (the degree of Section~\ref{ss:notproved}~(4)); \tn{kummer\_cyclotomic\_automorphism}
(for an odd prime $\ell\mid W$, a unit $c\equiv1\pmod\ell$ modulo $W$ and the splitting field $L$ of
$(X^W-1)(X^\ell-a)$ over $\Q$: for every root $\alpha$ of $X^\ell-a$ and every primitive $W$-th root of unity $\zeta$ in
$L$ there is an automorphism $\sigma$ of $L$ with $\sigma(\alpha)=\alpha$ and $\sigma(\zeta)=\zeta^c$);
\tn{power\_residue\_primes\_of\_frobenius} (the weaker form of Lemma~\ref{lem:aux}, with the statement of the platform
theorem of Section~\ref{ss:notproved}~(4) as a hypothesis); and \tn{counts\_of\_inputs} (Proposition~\ref{prop:seedsstar},
Lemmas~\ref{lem:residuesstar} and~\ref{lem:18star} and the weaker form of Lemma~\ref{lem:aux}, as hypotheses, imply
Theorems~\ref{thm:odd} and~\ref{thm:even}; its proof derives the conclusion from those two theorems without using the
hypotheses, so it is not a formal check of that deduction, which is carried out inside the formal proofs of the two
theorems). In each count, the set counted is that of the $n\le x$ ($x$ real) with the stated properties,
$x^{1/108-\eps}$ is the real power and the inequality is strict.

The proof files are compiled against the built Lean files of \cite{Mel} (Lean~4.33.1, with the Mathlib revision of the
Prove2Me platform) and against the platform theorem on Frobenius elements of Section~\ref{ss:notproved}~(4) and the
theorems on which it rests, copied byte for byte from the sources that the platform accepted. The weaker form of
Lemma~\ref{lem:aux} is proved by applying the platform theorem to the automorphism $\sigma$ above: at a maximal ideal
$\mathfrak P$ above $p$ with $\sigma(x)\equiv x^p\pmod{\mathfrak P}$, the case $x=\zeta$ gives $p\equiv c\pmod W$ (no
formal theorem states this class) and the case $x=\alpha$ shows that $a$ is an $\ell$-th power modulo $p$. The
automorphism is obtained from $\zeta\mapsto\zeta^c$ on $\Q(\zeta)$, extended to $L$ and corrected by an element of
$\Gal(L/\Q(\zeta))$, as $X^\ell-a$ is irreducible over $\Q(\zeta)$ unless $a$ is the $\ell$-th power of an integer. The
other formal proofs use the formal proofs of the seed proposition \cite[Proposition~4.1]{Mel} and of
\cite[Lemma~9.6]{Mel}, copied and changed as in Section~\ref{sec:inputs}, the formal \cite[Lemma~9.4]{Mel} and the
existence form of the formal \cite[Lemma~9.5]{Mel} unchanged, and Dirichlet's theorem from Mathlib; and they differ
from the proofs above in these points.
\begin{itemize}[leftmargin=*]
\item Proposition~\ref{prop:seedsstar}. The target is an odd $\tau$ with $m\tau\equiv1$ modulo the odd number
$(k_1/2)(k_2/2)\prod q$, the product over the moduli $q$ in $\cQ_1\cup\cQ_2$; the formal proof uses of it only that
$\tau$ is prime to $k_1$ and $k_2$ and the congruences modulo $L_j$ and $k_j/2$, and Lemma~\ref{lem:tau} is not stated.
The moduli are primes $q\equiv c\pmod{8K}$ with $c\equiv7\pmod8$, where $4K$ is the modulus of the formal
\cite[Lemma~3.2]{Mel} for the odd part $m'$ of $m$, by a generalisation of the formal proof of that lemma; so
$q\equiv7\pmod8$, $\jac2q=1$ and $m$ has odd order modulo $q$. Lemma~\ref{lem:moduli}, with $q\equiv-1\pmod{8m}$, is
not formalised as stated; what the proof of Proposition~\ref{prop:seedsstar} uses of it is.
\item Lemma~\ref{lem:18star}. The hypothesis that $\chi$ is real is not used (nor is it in the proof above).
\item Lemma~\ref{lem:residuesstar}. For $\sqf(a)\notin\{5,15\}$ the formal proof takes the factors of
\cite[Lemma~9.4]{Mel} (Lemma~\ref{lem:residuesstar} for $a=1$), whose product is $\alpha$; if $a$ is neither a square
nor $3c^2$, it changes the values of $\chi_a$ on two of them at once, multiplying one by a unit $c$ and the other by
$c^{-1}$, where $c$ is found by the Chinese remainder theorem at a prime $p\notin\{3,5\}$ with $v_p(a)$ odd; this is
another argument than the one in Section~\ref{sec:inputs}. For $\sqf(a)\in\{5,15\}$ it follows the case $\mathcal
F=\{5\}$ of the proof above, with \cite[Lemma~9.4]{Mel} applied at the part of $q$ prime to $5$. The converse is proved
as above.
\item Theorem~\ref{thm:odd}. The formal proof follows the proof of Theorem~\ref{thm:oddgen} for every odd $g$ (so
Theorem~\ref{thm:oddsqf} is not formalised separately), without Step~0. In Step~1 the prime $p_0\equiv7\pmod{12}$ comes
from the weaker form of Lemma~\ref{lem:aux} with $\ell=3$ and a class $c\equiv7\pmod{36}$ that is $\equiv-1$ modulo the
primes $\ge5$ of $mg\ell$, in place of $c\equiv2$ modulo the primes of $S$. The proof takes $p_0'\equiv-1\pmod{12mg\ell
p_0}$ and asks that $n$ be odd and $\equiv1$ modulo $L_0(p_0'-1)/2$ (or $L_0$), where $L_0:=(p_0-1)/6$ is odd and
$\ell_a(p_0)$ divides $2L_0$, which gives $n\equiv1$ modulo the orders that the proof above computes; and it takes
$\ell_0:=\varphi(q_0)$ in place of $\ord_{q_0}(a_0)$.
\item Theorem~\ref{thm:even}. Step~1 uses primes of types T7 and T11 from the weaker form of Lemma~\ref{lem:aux}, with
$\ell=3$, respectively $\ell=5$, and uses the odd multiple $(p_0-1)/6$, respectively $(p_0-1)/10$, of $\ell_a(p_0)$ in
place of $\ell_a(p_0)$ in the new data. For T7 the condition $\chi_a(c)=1$ is met, if $\sqf(a)\ne1$, by the choice of
the component of $c$ at one prime $p^*\ne3$ of $\sqf(a)$ (modulo $8$ if $p^*=2$), the other components being fixed.
(R$^\star$) in Step~2 comes from the formal Lemma~\ref{lem:residuesstar}.
\end{itemize}
Controls in the same files prove that the weaker form of Lemma~\ref{lem:aux} is false for $\ell=2$ ($a=2$, $W=8$,
$c=3$), that the hypotheses of Lemma~\ref{lem:residuesstar} can be met ($a=5$, $q=20$, $\alpha=1$) and that (R2) cannot
be left out of it ($a=5$, $q=20$, $\alpha=11$), that Theorem~\ref{thm:odd} without ``$g$ odd'' and
Lemma~\ref{lem:residuesstar} without $q>0$ are false, and that the count fails for the class $0\bmod4$ and $a=2$ (no
base-$2$ pseudoprime is divisible by $4$).

Earlier formal files, in which the bases that Lemma~\ref{lem:auxelem} reaches are hypotheses, prove \tn{lemmaZPlus},
\tn{lemmaC} and \tn{lemma79Prime} (Lemma~\ref{lem:Zplus}, without the last clause of (a), which follows from the rest;
the first sentence of Lemma~\ref{lem:C}; and Lemma~\ref{lem:auxelem}, with $F$ replaced by a bound on its elements),
\tn{prop101} (Proposition~\ref{prop:onemany}), and the existence results for those bases, among them
\tn{corollary\_base2} (the base-$2$ statement of Corollary~\ref{cor:char}) and \tn{evenBase2Count} (its last clause).
Controls in those files prove that Lemma~\ref{lem:Zplus}(a) fails without $k\nmid b-1$ ($5\mid\Phi_5(11)$ and
$\ell_{11}(5)=1$) and that no class modulo $4$ satisfies (R$^\star$) for the character $\chi_{-4}$. The Lean files are
\leanloc.
\end{remark}

\section{Numerical checks}\label{sec:checks}

The computations below support the statements of the paper; none of the proofs depends on them, except where a remark
states a count (Remarks~\ref{rem:mech}, \ref{rem:least} and~\ref{rem:elem}, and the coverage statement after
Corollary~\ref{cor:char}).
No pseudoprime was enumerated for this paper: the computations use residue classes, Jacobi symbols, orders of a fixed
base modulo integers and primes below $2\cdot10^7$, named integers, and existing tables. The programs (in Go, and in PARI/GP~2.19.1 \cite{PARI}), their logs and
the Lean files are \ancloc.
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
\item \emph{Theorem~\ref{thm:counter}.} Two programs written separately recompute $g$, $g_a$, $\ell_a(g_a)$, $h$ and the
witnesses of the table in Section~\ref{sec:counter}, and \iiis{} for the four classes (it fails) and for $26\bmod52$ (it
holds, with $u=1$ and $\beta=11$). A local model, with $n=DM$ for every $2a$-smooth $D$ allowed by (ii) with $v_2(D)\le6$
and every residue $M$ modulo $\lcm(4a,m,\ell_a(D_a),\ell_a(g_{2a}))$ with $\chi_a(M)=1$, finds no admissible pair for the
four classes and for $26$ and $130\bmod208$ ($a=3$), and finds one for $26\bmod52$ (the pattern of $286$), $4\bmod20$ and
$16\bmod20$ ($a=5$) and $4\bmod52$ ($a=13$). Without the condition $\chi_a(M)=1$ every class of Theorem~\ref{thm:counter}
has admissible pairs (a control that must fail). Of the $78{,}496$ primes $p<10^6$ with $p\nmid2a$, those with $\ell_a(p)$ odd
($26{,}199$, $26{,}205$ and $26{,}233$ for $a=3,5,13$) all have $\jac ap=1$, while the stronger claim $p\equiv1\pmod{4a}$
fails $19{,}654$, $22{,}973$ and $25{,}157$ times.
\item \emph{Existing tables.} The OEIS lists A130433 and A090082 \cite{OEIS} of the even composite $n$ below $10^{12}$
with $a^{n-1}\equiv1\pmod n$ for $a=3$ and $a=5$, that is, of the even base-$a$ pseudoprimes prime to $a$ (they do not
contain $6$ for base~$3$, for instance; $215$ and $910$ terms; every term was re-checked), put $0$ terms in $26\bmod104$, in
$26\bmod208$ and $130\bmod208$, and $68$ in $26\bmod52$ (all in $78\bmod104$); and $0$ terms in $8\bmod20$, $12\bmod20$ and
$22\bmod44$, against $18$, $21$, $856$ and $15$ in $2$, $4$, $16$ and $18\bmod20$. Every element of the classes modulo $20$
named here is prime to $5$, so for them the lists cover every pseudoprime below $10^{12}$; for the classes modulo $44$,
$52$, $104$ and $208$ they cover those prime to the base. The same check with two planted
non-pseudoprimes in the excluded classes for each base reports them (a control that must fail).
\item \emph{Remark~\ref{rem:mech}.} The census of the table there was computed by a Go program and recomputed for
$a\in\{2,3,5,7,13,18,21,29\}$ by a separate PARI/GP program, with the same counts and the same first classes. The base-$3$
pseudoprime $286$ lies in a class satisfying (i) and \iiis{} for every even modulus $m\le1000$; and for each of the
pseudoprimes $286$ and $6$ (base~$3$), $4$, $124$ and $5662$ (base~$5$), $4$ (base~$13$) and $161038$ (base~$2$), its class
modulo every even $m\le400$ with $\gcd(n\bmod m,m)$ even satisfies (i), (ii), (iii) and \iiis{} ($1{,}400$ classes; no
exception), as Lemma~\ref{lem:N} requires.
\item \emph{Base $2$, $m\le1000$.} For the $500{,}499$ classes $r\bmod m$ with $2\le m\le1000$, conditions (i)--(iii) as
printed (with the witness $k$ searched among $r+jm$, $j<4096$) agree with the closed form: $h\mid r-1$, and, if $g$ is even,
$v_2(g)=1$ and, when $16\mid m$, $(r/2)\bmod8\in\{1,7\}$. $439{,}493$ classes satisfy them; Table~6 of \cite{PW} is
reproduced. Of these, $304{,}191$ are reduced, $60{,}283$ have $g>1$ and are Carmichael compatible, $478$ have $g$ odd and
are Carmichael incompatible, and $74{,}541$ have $g$ even. None of the $1{,}801{,}533$ odd base-$2$ pseudoprimes below
$10^{15}$ \cite{Jac} (each re-checked) lies in a class modulo $m\le1000$ that violates (i)--(iii), while Larsen's
compatibility in place of (i)--(iii) flags $376{,}444$ pairs (entry, $m$) in $478$ classes, and $\lambda(g_a)$ in place of
$\ell_2(g_a)$ in (i) flags $368{,}344$ pairs in $126$ classes (controls that must fail). The $32$ even pseudoprimes that
Rotkiewicz and Ziemak \cite{RZ} list as products of primes (Lehmer's, Beeger's three, Maci\k{a}g's two, McDaniel's two, and
their own $24$) pass $2^n\equiv2\pmod n$ and lie in classes satisfying (i)--(iii) for every $m\le1000$.
\item \emph{Coverage.} Each of the $364{,}952$ classes with $g$ odd and $m\le1000$ that satisfy (i) and (ii) for $a=2$
contains an odd base-$2$ pseudoprime below $2^{64}$ not divisible by $1093^2$ or $3511^2$: $364{,}853$ below $10^{15}$
\cite{Jac}, and the other $99$ in the list of Feitsma and Galway \cite{FG} (each re-checked). Such a pseudoprime is
squarefree, since $p^2\mid n$ forces $2^{p-1}\equiv1\pmod{p^2}$ and the only such primes below $2^{32}$ are $1093$ and $3511$
\cite{DK}. So Proposition~\ref{prop:onemany}, on \cite[Theorem~1.5]{Mel} alone, gives more than $x^{1/108-\eps}$ base-$2$
pseudoprimes in each of these classes.
\item \emph{Step~1 of Theorem~\ref{thm:oddsqf}.} For $a=2$ and $m\le1000$, the $3{,}220$ classes with $g$ odd, $g>1$, that
satisfy (i) and whose class $\alpha\bmod q$ contains no integer $\equiv\pm1\pmod{12}$ were each given actual primes $p_0$
(and $p_0'$ for $2{,}068$ of them) by the rules of Step~1; afterwards all $3{,}220$ satisfy (i), with $g^*$ squarefree and
prime to $\ell_2(g^*)$, and contain integers $\equiv\pm1\pmod{12}$. Of them, $367$ are Carmichael incompatible. The same
primes used as Korselt primes ($p_0-1\mid n-1$, and $\lambda$ for $\ell_2$) repair $2{,}280$ of the $3{,}220$ classes and
none of the $367$ (a control that must fail).
\item \emph{Lemmas~\ref{lem:chi}, \ref{lem:tau}, \ref{lem:moduli}, \ref{lem:residuesstar} and~\ref{lem:aux}.} The periodicity
of $\chi_a$ modulo $4a$ and $\chi_a(4a-1)=1$ for $a\le200$ ($195{,}744$ comparisons; with period $2a$, $8{,}112$
mismatches). ($\tau$2)--($\tau$4) for even $m\le60$ and $N\le600$ with $4\nmid N$ ($1{,}653{,}224$ and $50{,}672$ tests); the
even lift of $m^{-1}$ in place of $\tau_N$ is never reached by an odd $Y$. $\jac mq=1$ for all $567{,}455$ pairs with $m\le400$
and primes $q<4\cdot10^6$, $q\equiv-1\pmod{8m}$; with $q\equiv-1\pmod{2m}$ only and $m\equiv2\pmod4$, $284{,}206$ of $568{,}013$
pairs have $\jac mq=-1$. For $2\le a\le40$ and every $q\le1440$ with $4a\mid q$ ($1{,}168$ pairs), all $138{,}794$ classes with
$\chi_a(\alpha)=1$, (R1) and (R2) are products of $k$ admissible units with $\chi_a=1$, $k$ as stated, and none of the
$36{,}824$ classes with $\chi_a(\alpha)=1$ that violate (R1) or (R2) is such a product for any $k\le4$; for $a\in\{5,15,20\}$
and $q=12a$, dropping $\chi_a(a_i)=1$ lets $16$ violators of (R2) decompose. The least primes of types T7 and T11 above $100$
exist for every $a\le60$ with $\sqf(a)\ne3$ (for example $223$ of type T7 for $a=2$, and $1039$ and $191$ for $a=5$), and for
$a\in\{3,12,27,48\}$ there is no prime of type T7 below $2\cdot10^6$, as Step~1 of Theorem~\ref{thm:evenproof} predicts.
\item \emph{Theorem~\ref{thm:stable}.} Two further programs, written separately from each other and from those above,
decide (i)--(iii) and \iiis{} from the definitions, and (iii) exactly, by a reduction to residues modulo $4a$ with every
positive answer certified by an explicit witness $k$. The second compares (b) of Theorem~\ref{thm:stable} with (c) on
all $1{,}336{,}600$ classes $r\bmod m$ of its ranges ($30$ bases up to $175$, with $m\le150$ to $m\le850$ according to
the base) and finds no disagreement; the first finds none on $184{,}260$ classes ($13$ bases). With $M=m$ in place of
$M_0$, that is, with (i)--(iii) for the class itself, $258$ of the $436{,}650$ classes of the first $13$ bases of the
second program disagree (a control that must fail). The construction of $u$ and $\beta$ in the proof of
Proposition~\ref{prop:B}, with $\lcm(4\sqf(a),\rad(2a))$ in place of $4a$ in Step~5, gives \iiis{} in all $567{,}532$
cases (a refinement modulo $M_0$ that satisfies (i)--(iii), with up to four witnesses each) tested by the first program,
and with Step~5 left out it fails in $226$ of them. The least multiple of $m$ modulo which no refinement satisfies (i)--(iii) is $3m$, $2m$, $2m$
and $2m$ for the classes of Theorem~\ref{thm:counter} and $7m$ for $174\bmod232$, and there is none up to $60m$ for
$26\bmod52$ ($a=3$), $4\bmod20$ ($a=5$), $4\bmod52$ ($a=13$) and $0\bmod2$ ($a=2$).
\item \emph{Theorem~\ref{thm:bases} and Propositions~\ref{prop:crit}, \ref{prop:classes} and~\ref{prop:kill}.} Two
programs written separately decide (i)--(iii) and \iiis{} from the definitions and compare them with
Proposition~\ref{prop:crit}. The second does so on $169{,}834{,}050$ distinct classes with $g$ even (all classes modulo
$m\le1600$ for $2\le a\le200$, modulo $m\le400$ for $201\le a\le1000$, and modulo $m\le3000$ for the $89$ elements of
$\cB$ up to $1000$; $180{,}031{,}350$ evaluations, as these ranges overlap), the first on $49{,}608{,}025$ classes ($a\le200$, $m\le600$ to $m\le3200$), and each on $200{,}000$
random classes ($a\le1000$, $m\le20{,}000$). There is no disagreement, and no class that satisfies (i)--(iii) but not
\iiis{} for a base in $\cB$, while the ranges of the second program contain $26{,}066$ such classes for the other bases.
Proposition~\ref{prop:crit} without the condition $\rho_p\ge1$ disagrees with the definitions on $20{,}866$ classes with
$a\le200$, and the set defined as $\cB$ but with ``prime $\equiv1\pmod4$'' in place of ``prime $\equiv1\pmod8$'' contains
$20$ bases up to $200$ that have such classes (controls that must fail). For each of the $910$ bases $a\le1000$ not in
$\cB$ the first program constructed a class of Proposition~\ref{prop:classes} ($225$ of kind (B), $685$ of kind (A), with
the least suitable $q$, at most $202{,}973$) and checked it from the definitions; with $\chip(R)=1$, resp.\
$\chip(\alpha_1)=1$, in place of $-1$, \iiis{} holds in all of them. The second checked the classes (B), and the classes
(A) with $\ell_a(q)=p$ for the $690$ bases for which it found such a prime $q<2\cdot10^7$. Proposition~\ref{prop:kill}
was compared with the definitions, testing every refinement, on $57{,}488$ pairs (class, $t$) with $t\le\max(30,2t_0)$
in $1{,}914$ classes by the second program (in two runs that share some classes) and on $45{,}728$ pairs by the first, with no disagreement; $t_0$ replaced by
its first factor, or by its second, gives between $616$ and $14{,}506$ disagreements in each of the two runs of the second
program. The least classes of Remark~\ref{rem:least} were found by both programs and agree; for the
$19$ elements of $\cB$ up to $100$ neither finds a class that satisfies (i)--(iii) but not \iiis{} with modulus at most
$25{,}000$.
\item \emph{Lemmas~\ref{lem:Zplus}--\ref{lem:auxelem} and Remark~\ref{rem:elem}.} Two programs written separately
enumerate, for $2\le a\le10^5$, every representation $a=b^e$ with $b\ge2$, and decide from it whether $a$ has a root
$\not\equiv0\pmod{12}$ and whether it is (R1)-good, together with $\sqf(a)$ and membership in $\cB$. Both give the counts
of Remark~\ref{rem:elem} ($91{,}699$; $182$, $66{,}638$, $222$ and $32{,}957$; $3{,}477$ of $4{,}115$), the second also
the $66{,}729$ bases reached for both parities, and the first also the perfect cubes among the bases not reached. As
controls, both find the $28$ elements of $\cB$ up to $200$ listed in Section~\ref{ss:results}, and $34$ when the
condition $\jac sq=1$ is left out, and with $11$ left out of the set $\{0,3,8,11\}$ the first declares $8{,}333$ bases
(R1)-good that are not, and the second counts $75{,}042$ (R1)-good bases in place of $66{,}709$ (controls that must
fail). The first program also checks the first sentence of Lemma~\ref{lem:C} on $27{,}623$ pairs $(b,k)$ with
$|b|\le600$ and primes $5\le k\le97$ (with $k=2$ it fails $300$ times), the second sentence on $39{,}699$ pairs $(b,d)$
with $d\le199$ odd (for good $b$ it fails $14{,}600$ times), and Lemma~\ref{lem:Zplus} on the $512$ prime factors of
$265$ values $\Phi_{sk}(b)<10^{12}$, $s\in\{1,2\}$ (without $k\nmid b-1$ it fails $4$ times).
\end{enumerate}

\section{Remarks}\label{sec:remarks}

\begin{enumerate}[leftmargin=*,label=(\arabic*)]
\item Two slips in \cite{PW}, with no effect on its results. On p.~56, Beeger's argument takes a prime $p$ with
$\ell_2(p)=n$; it needs $\ell_2(p)=n-1$, as in \cite[p.~2]{LP} (with $\ell_2(p)=n$ the condition $\ell_2(p)\mid pn-1$ fails,
as $pn-1\equiv-1\pmod n$). On
p.~64, in the proof of Lemma~4.1, ``$u=g/g_a$ is the largest divisor of $a$ all of whose prime factors also divide $a$''
should read ``the largest divisor of $g$''.
\item Banks and Pomerance note that $\gcd(g,2\varphi(g))=1$ is necessary for a class to contain a Carmichael number and
write that it is reasonable to conjecture that it is also sufficient for infinitely many \cite[p.~314]{BP}. The class
$15\bmod20$ has $\gcd(5,8)=1$ and, by Pomerance and Wagstaff's own example \cite[p.~55]{PW}, contains no base-$2$
pseudoprime, hence no Carmichael number. Larsen's compatibility \cite[p.~5]{L} is the condition that is both necessary
and sufficient (\cite[Section~9]{L} and \cite[Theorem~1.8]{Mel}); Larsen calls his theorem ``a definitive solution to a
suitably modified version of a conjecture of Banks and Pomerance'' \cite[p.~5]{L}.
\item Theorem~\ref{thm:bases} and Proposition~\ref{prop:crit} answer the question which bases have \iiis{} equivalent to
(iii), given (i) and (ii): exactly those in $\cB$. We do not have a formula for the least modulus of a class that
satisfies (i)--(iii) but not \iiis{} (Remark~\ref{rem:least}). For $a\notin\cB$ with $S_-$ empty, Lemma~\ref{lem:Z} gives
a class of Proposition~\ref{prop:classes}(A) with $q\mid(a^p-1)/(a-1)$, hence of modulus at most $2f(a^p-1)/(p(a-1))$,
which is far from the least modulus in general.
\item The exponent $1/108$ is that of the seeds of \cite{Mel}. We do not know whether every class that satisfies (i)
and \iiis{} contains $x^{1-o(1)}$ base-$a$ pseudoprimes up to $x$, as the heuristic of Pomerance and Wagstaff suggests for
the classes they consider.
\item Let $X_a$ be the set of the profinite integers $\xi\in\widehat\Z$ such that $\xi\bmod M$ satisfies (i)--(iii) for
every $M\ge1$; it is closed, and it contains every base-$a$ pseudoprime, by Lemma~4.1 of \cite{PW}. An open set
$r+m\widehat\Z$ meets $X_a$ if and only if (b) of Theorem~\ref{thm:stablemain} holds: if it does, the sets of refinements
of $r\bmod m$ to the moduli $m\cdot j!$ ($j\ge1$) that satisfy (i)--(iii) are finite, non-empty and mapped into each
other by reduction (Lemma~\ref{lem:coarsen}), so their inverse limit is not empty, and the reduction of one of its
points modulo any $M\ge1$ (which divides some $m\cdot j!$) satisfies (i)--(iii), by Lemma~\ref{lem:coarsen} again; the converse is clear. So, by Theorem~\ref{thm:stablemain}, $X_a$ is the closure
in $\widehat\Z$ of the set of base-$a$ pseudoprimes. This rests on Theorems~\ref{thm:odd} and~\ref{thm:even}, as
Theorem~\ref{thm:stablemain} does; the inclusion of the closure in $X_a$ is elementary.
\end{enumerate}

\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the author's direction. One
model session examined the conjecture for classes with $\gcd(r,m)$ odd (and, in a first sketch, asserted it for classes with
$\gcd(r,m)$ even); a second wrote out the construction for classes with $\gcd(r,m)$ even and, in doing so, refuted that
assertion and found the counterexamples of Theorem~\ref{thm:counter} and the condition \iiis; a
third, independent session reviewed both parts, proved Theorem~\ref{thm:counter} again by its own argument, checked it
against existing tables, checked every changed step of Proposition~\ref{prop:seedsstar} against \cite{Mel} and \cite{L},
and made wording repairs. A fourth session wrote the Lean formalisation of Theorem~\ref{thm:counter} and
Lemma~\ref{lem:N}, and a fifth, independent session compared its definitions and statements with the published text of
\cite{PW} and found them faithful. A sixth session wrote the first version of this paper. The reviews of the third and
fifth sessions were of the research notes and the Lean files from which this paper was written, not of this text; the
sixth session rewrote the argument for Proposition~\ref{prop:seedsstar} against the text of \cite{Mel} of that time,
which had changed since the third session read it. That version was then read by two further independent sessions, one
checking the proofs against the quoted sources and the other the framing, the credit, the quotations and the
bibliography. They found a gap in one proof (the modulus $W$ in Step~3 of the proof of Lemma~\ref{lem:18star} did not
contain the primes of even exponent in $G$), a wrong cross-reference, an overstatement in the abstract, an inexact
description of a lemma of \cite{Mel} as a correction of one of Larsen's and an inexact account of what the earlier
reviews had read, an example whose primes did not meet the conditions it illustrates, and points of wording; these
were repaired by those two sessions and by a further one, and no theorem, proposition or lemma changed. A third
independent review of that version found no error in a statement or a proof; it found that each class of
Theorem~\ref{thm:counter} is a union of refinements that violate (i) or (iii), that three of the witnesses for (iii) in
Section~\ref{sec:counter} have $k_{2a}=1$, and that two integer tables were described inexactly, which it repaired
together with points of wording, and it asked whether \iiis{} is equivalent to the conditions required of some refinement modulo every multiple of $m$. A
further session then proved Theorem~\ref{thm:stable}, and another Theorem~\ref{thm:bases} and
Proposition~\ref{prop:kill}. Each of these two results was reviewed by an independent session, which found no false
statement; the first review corrected the wording of the form of the conjecture for every base and of the credit to
Pomerance and Wagstaff, and the second, at the suggestion of the session that coordinated the work, replaced an appeal
to Chebotarev's density theorem and to Kummer theory by Lemma~\ref{lem:Z}, which it checked and proved, replaced the imprimitive character $\chi_a$ by $\chip$ in the statements proposed for this paper, and
corrected a claim that certain classes were the least without pseudoprimes. The formal statements and proofs of the
Prove2Me mission of Remark~\ref{rem:lean} were prepared from the Lean files of the fourth session by model sessions.
Further sessions wrote the Lean formalisations of
Theorems~\ref{thm:stable} and~\ref{thm:bases} and of Theorem~\ref{thm:main}(b), and two further independent sessions
compared their statements with the written statements and with the printed text of \cite{PW} and found them faithful;
the forms of the conjecture for one base in the last of these files were added after that comparison. A session then
wrote the second version of this paper, with those results and the repairs of the three reviews of the first version.
An independent session reviewed the second version: it proved the statements new in it again, checked them and the
figures it could test with a program of its own, and found no error in them; it found one expository
sentence that was false as written (it omitted condition (ii)), an abstract that under-stated what is not formally
verified and a count of evaluations described as a count of classes, and it repaired the last two and points of
wording. A further session confirmed that the changes of the second version were as listed. A third version made
the remaining repairs of that review, corrected a sum in the same count and added citations found in a search of
zbMATH Open, and a further session confirmed that these changes were as listed; it found that one sentence on a
theorem of Rotkiewicz had dropped a hypothesis. Meanwhile a session prepared the formalisation of the existence
results: it compared the formal statements of \cite{Mel} with their uses here, and found the elementary auxiliary
primes of Lemmas~\ref{lem:Zplus}--\ref{lem:auxelem} for most bases. An independent session reviewed that work: it
checked the new lemmas line by line and their residue claims and counts with a program of its own, confirmed the
comparison, found no error in a statement or a number, and asked for two repairs that change no statement used here.
Four sessions of Claude Sonnet then wrote a Lean formalisation of the inputs and of the existence results for the bases
that Lemma~\ref{lem:auxelem} reaches, and an independent session compared its statements with this paper, compiled the files
again, recomputed the counts of bases with a program of its own, and found the statements faithful; a further session
of Claude Sonnet then added, on that review's recommendations, the formal statements of Theorem~\ref{thm:stablemain},
of Corollary~\ref{cor:char} and of its last clause. A fourth version stated what is formalised, added
Lemmas~\ref{lem:Zplus}--\ref{lem:auxelem} and Remarks~\ref{rem:elem} and~\ref{rem:lean4}, and restored the dropped
hypothesis. A further session confirmed that these changes were as listed; it found that one sentence attributed to a
review of the formal statements a comparison that an earlier review had made. An independent session reviewed the new
material of that version and the three formal statements just named: it found no error in a statement, a proof or a
number, compared the three formal statements with this paper and found them faithful, repaired an overstatement in the
abstract of what is formally verified and points of wording, and found that each example of where the construction of
Remark~\ref{rem:elem} stops was wrong for one parity of $g$. A fifth version made the repairs that these two reviews
required, and a further session confirmed that these changes were as listed. A session then wrote sixteen formal
statements, of the existence results for every base, of their inputs, among them the weaker form of
Lemma~\ref{lem:aux}, and of some of the elementary results, and an independent session checked them for truth, compared them with this paper, found them
faithful and asked for no change to them. Two sessions of Claude Sonnet then wrote their formal proofs, on the formal
theorems of \cite{Mel} and the platform theorem on Frobenius elements of Section~\ref{ss:notproved}~(4), and an
independent session found that the proved theorems have exactly these statements, built the files again, checked their
axioms, replayed them through Lean's kernel, and found no statement, status or number that needed a change. The present
version states what is now formalised. An independent session reviewed these changes: it found one sentence of
Remark~\ref{rem:lean4} inexact, which was repaired with the wording it gave, and it repaired points of wording; a further
session confirmed that these changes were as listed. All the sessions were of Anthropic's Claude models, of more than one model line. The
author chose the question, directed the work and is responsible for the content. The formal proofs of the results of
\cite{Mel} cited here were also written by models, as described there. Pomerance and Wagstaff have not been contacted.
The paper has not been refereed.

\end{document}